\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1.06in,top=1in,bottom=1in,footskip=27pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{newpxtext,newpxmath}
\usepackage[expansion=false]{microtype}
\usepackage{enumitem}
\usepackage{booktabs,array,needspace}
\usepackage[unicode,hidelinks,bookmarksnumbered,bookmarksdepth=3,linktoc=all,
  pdftitle={Faster Exact Algorithms for Makespan Minimization on Unrelated Machines}]{hyperref}
\setlist{leftmargin=1.8em,topsep=.6ex,itemsep=.45ex,parsep=.2ex}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\eps}{\varepsilon}
\newcommand{\cube}{\mathcal B}
\newcommand{\cD}{\mathcal D}
\newcommand{\cP}{\mathcal P}
\newcommand{\cC}{\mathcal C}
\newcommand{\ds}{\operatorname{dist}_{\rm H}}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\Ot}{\widetilde O}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\smallhead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}

\newcommand{\pmax}{p_{\max}}
\newcommand{\psum}{p_{\mathrm{sum}}}
\newcommand{\zmax}{z_{\max}}
\newcommand{\Pm}{Pm\mathbin{\Vert}C_{\max}}
\newcommand{\Qm}{Qm\mathbin{\Vert}C_{\max}}
\newcommand{\Rm}{Rm\mathbin{\Vert}C_{\max}}
\title{Faster Exact Algorithms for Makespan Minimization\\on Unrelated Machines}
\author{Lin Chen, Yuchen Mao, Guochuan Zhang\thanks{\{chenlin198662,maoyc,zgc\}@zju.edu.cn. Zhejiang University.}}
\date{\today}

\begin{document}
\maketitle
\begin{abstract}
We study makespan minimization on a fixed number $m$ of unrelated machines. Let $p_{\max}$ be the largest finite processing time and $z_{\max}$ the maximum number of distinct finite processing times on any one machine. Each of the $n$ jobs takes a positive integer time on each eligible machine. For any fixed $m\ge3$ and $\varepsilon>0$, we give a deterministic algorithm that finds an optimal schedule in time
$\widetilde O_{m,\varepsilon}(n+z_{\max}p_{\max}^{m-1+\varepsilon})$. The dependence on $z_{\max}$ is linear even when all $z_{\max}^m$ processing-time vectors occur. Since $z_{\max}\le p_{\max}$, the exponent of $p_{\max}$ is at most $m+\varepsilon$, compared with the exponents $2.99985(m-1)+\varepsilon$ and $2.96014(m-1)+\varepsilon$ of the deterministic and randomized algorithms of Chen, Huang, Mao, and Zhang, respectively.

For integer job sizes with maximum $p_{\max}$, we give deterministic algorithms running in $\widetilde O_{m,\varepsilon}(n+p_{\max}^{m-1/m+\varepsilon})$ time on uniformly related machines and $\widetilde O_{m,\varepsilon}(n+p_{\max}^{m-1/2+\varepsilon})$ time on identical machines. On identical machines with $\Theta(p_{\max})$ distinct sizes, the running time improves to $\widetilde O_m(n)$.
\end{abstract}

\section*{AI Statement}
The algorithms were discovered by GPT-6.3 Astra, and the draft was written using GPT-6.3 Astra and Claude Opus 5.5. The authors take full responsibility for the results.

\clearpage
\pdfbookmark[1]{\contentsname}{contents}
\begingroup
\small
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{sec:introduction}

We study the problem of scheduling $n$ jobs on $m$ unrelated parallel machines so that the last job finishes as early as possible. For fixed $m$, this is $\Rm$ in the three-field notation of Graham et al.~\cite{graham}.

Let $\mathcal J=\{1,\ldots,n\}$ and $\mathcal M=\{1,\ldots,m\}$ index the jobs and machines. Job $j$ takes time $p_{ij}$ on machine $i$, with $p_{ij}=\infty$ if $i$ is ineligible. All jobs are available at time zero, each job runs without preemption on a single machine, and a machine processes at most one job at a time.

A schedule is specified by an assignment $\sigma:\mathcal J\to\mathcal M$ with $\sigma(j)\in\mathcal M_j=\{i\in\mathcal M:p_{ij}<\infty\}$. The jobs on each machine run consecutively from time zero in index order. Writing $C_j(\sigma)$ for the completion time of job $j$, the machine loads and the makespan are
\[
    L_i(\sigma)=\sum_{j:\,\sigma(j)=i}p_{ij},
    \qquad C_{\max}(\sigma)=\max_{j\in\mathcal J} C_j(\sigma)
             =\max_{i\in\mathcal M} L_i(\sigma).
\]
We seek an assignment attaining $C_{\max}^\star=\min_\sigma C_{\max}(\sigma)$.

The input is an explicit list of jobs with positive integer processing times on their eligible machines. We measure it by the largest processing time and by the number of distinct processing times on each machine,
\[
    \pmax=\max_{j\in\mathcal J}\max_{i\in\mathcal M_j}p_{ij},
    \qquad z_i=\bigl|\{p_{ij}: j\in\mathcal J,\ i\in\mathcal M_j\}\bigr|,
    \qquad \zmax=\max_{i\in\mathcal M}z_i .
\]
Since each machine has at most $n$ eligible jobs and every processing time lies in $\{1,\ldots,\pmax\}$, we have $\zmax\le\min\{n,\pmax\}$.

On uniformly related machines ($\Qm$), machine $i$ has speed $s_i>0$ and job $j$ has processing requirement $p_j$, so $p_{ij}=p_j/s_i$. On identical machines ($\Pm$), all speeds equal one and $p_{ij}=p_j$. In both models every job is eligible on every machine. We measure sizes in units of work, independently of the speeds:
\[
   \pmax=\max_{j\in\mathcal J}p_j,\qquad
   \psum=\sum_{j\in\mathcal J}p_j,\qquad
   z=\bigl|\{p_j:j\in\mathcal J\}\bigr|.
\]
Thus $z_i=z$ on every machine.

\subsection{Previous results}\label{sec:previous}

The classical dynamic programs of Lawler and Moore~\cite{lm}, Sahni~\cite{sahni}, and Horowitz and Sahni~\cite{horowitz} record $m-1$ loads and minimize the last one. Since each recorded load can be as large as $n\pmax$, the table can have $(n\pmax)^{m-1}$ entries, and every job requires another pass over it.
For $\Pm$ and $\Qm$, padding with unit jobs as in Section~\ref{sec:few} makes the last load a function of the others. The $k$-subset sum algorithm of Antonopoulos et al.~\cite{ap} then applies with $k=m-1$. It decides whether $k$ disjoint subsets attain prescribed targets in randomized time $\Ot_k(n+t^k)$, where $t$ is the largest target, but here $t$ can still be of order $n\pmax$.
Bringmann et al.~\cite{bhks} bound the differences between prefix loads in the Lawler--Moore recurrence. Setting all due dates to zero in their algorithm for maximum lateness gives time $O_m(n\pmax^{2m-2})$ for $\Pm$.

Chen, Huang, Mao, and Zhang~\cite[Corollary~11.1]{mcip} also work with $m-1$ load coordinates. Their multi-choice integer program for $\Rm$ minimizes a common padded load, accepts job multiplicities in binary, and returns the number of jobs of each type assigned to each machine. On an input of $L$ bits it uses $\Ot_{m,\eps}(L+\pmax^{2.99985(m-1)+\eps})$ bit operations deterministically, and allowing error probability at most $1/3$ reduces the exponent to $2.96014(m-1)+\eps$.
For $\Pm$ and $\Qm$, forming one group per job size turns their algorithm into a deterministic bound of $\Ot_{m,\eps}(n+z\pmax^{2m-2+\eps})$, which we derive in Section~\ref{sec:prior}.
Hermelin and Shabtay~\cite[Theorem~1]{hs26} state a bound of $\Ot_m(n+\pmax^{2m+2})$ for $\Qm$ via an integer program with $m+1$ constraints.\footnote{The following instance violates the implication in~\cite[Lemma~1]{hs26} for (ILP1) in version~1. Take three unit-speed machines, makespan bound $\bar C=8$, and ordered sizes $(1,4,5,6,7)$. No two of the four largest jobs fit together. Yet (ILP1) permits loads $(7+1,7+1,7)$ with slacks $(0,0,1)$. This uses five job copies and gives objective $2\cdot5+3\cdot5^5-\sum_{j=1}^5 5^j=5480>0$. The example concerns only this reduction.}

For two identical machines, the near-linear subset sum algorithms of Chen, Mao, and Zhang~\cite{cmz} and of Jin and Mao~\cite{jm} compute the optimal makespan deterministically in $\Ot_\eps(n+\pmax^{1+\eps})$ time and recover a schedule in $O(n+\pmax^{1+o(1)})$ time (Section~\ref{sec:prior}). We therefore focus on $m\ge3$.
The SETH lower bound of Bringmann, D\"urr, and W\k{e}grzycki~\cite{bdw} for makespan on a fixed number of machines allows release dates and is stated in terms of the total processing time, so it does not determine the optimal exponent of $\pmax$ in our setting.
Table~\ref{tab:bounds} compares the previous bounds for $m\ge3$ with ours.

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lll@{}}
\toprule
Model & Previous bound & This paper\\
\midrule
$\Rm$ & $\Ot(L+\pmax^{2.99985(m-1)+\eps})$, deterministic~\cite{mcip} & $\Ot(n+\zmax\pmax^{m-1+\eps})$\\
      & $\Ot(L+\pmax^{2.96014(m-1)+\eps})$, error $\le1/3$~\cite{mcip} & $\subseteq\Ot(n+\pmax^{m+\eps})$\\
\addlinespace
$\Qm$ & $\Ot(n+z\pmax^{2m-2+\eps})$, deterministic, from~\cite{mcip} & $\Ot\bigl(n+\pmax^{m-1+\eps}\min\{z,(\pmax/z)^{m-1}\}\bigr)$\\
      & & $\subseteq\Ot(n+\pmax^{m-1/m+\eps})$\\
\addlinespace
$\Pm$ & $\Ot(n+z\pmax^{2m-2+\eps})$, deterministic, from~\cite{mcip} & $\Ot\bigl(n+\pmax^{m-1+\eps}\min\{z,\sqrt{\pmax}\}\bigr)$\\
      & $O(n\pmax^{2m-2})$~\cite{bhks} & $\subseteq\Ot(n+\pmax^{m-1/2+\eps})$\\
      & & $\Ot(n)$ if $z=\Theta(\pmax)$\\
\bottomrule
\end{tabular}
\caption{Running times for fixed $m\ge3$ and $\eps>0$, suppressing constants depending on $m$ and $\eps$ and polylogarithmic factors. $L$ is the input length in bits. All bounds in the last column are deterministic.}
\label{tab:bounds}
\end{table}

\subsection{Our results}\label{sec:results}

In all our bounds, the dependence on $n$ is a single additive, nearly linear term.

\begin{theorem}[Unrelated machines]\label{th:R}
Fix $m\ge3$ and $\eps>0$. For $\Rm$ with arbitrary nonempty eligibility sets $\mathcal M_j$ and positive integer processing times on eligible machines, a deterministic algorithm finds an optimal schedule in time
\[
    \Ot_{m,\eps}\!\left(n+\zmax \pmax^{\,m-1+\eps}\right).
\]
\end{theorem}

Section~\ref{sec:reduction} specifies the computational model. To see what $\zmax$ measures, consider three machines and suppose that the jobs realize all triples in $A_1\times A_2\times A_3$, where each $A_i$ contains $z$ processing times. Although there are $z^3$ job types, $\zmax=z$ and the running time is $\Ot_\eps(n+z\pmax^{2+\eps})$. In the worst case $\zmax\le\min\{n,\pmax\}$ gives $\Ot_{m,\eps}(n+\pmax^{m+\eps})$.

Theorem~\ref{th:R} takes an explicit list of jobs and returns the machine of each job. Its worst-case exponent of $\pmax$ is $m+\eps$. The deterministic and randomized algorithms of Chen et al.~\cite{mcip} for the high-multiplicity input model have exponents $2.99985(m-1)+\eps$ and $2.96014(m-1)+\eps$, respectively.

\smallhead{Related and identical machines}
Because the total work $\psum$ does not depend on the assignment, the method behind Theorem~\ref{th:R} gives a deterministic algorithm running in time $\Ot_{m,\eps}(n+z\pmax^{m-1+\eps})$ in both models. This lowers the exponent in the term linear in $z$ from $2m-2+\eps$ to $m-1+\eps$. When many sizes occur, their subset sums allow a further improvement. In the following statements, $L_p=10+\lceil\log_2(2\pmax)\rceil$.

\begin{theorem}[Related and identical machines]\label{th:special}
Fix $m\ge3$ and $\eps>0$. For positive integer job sizes, the following deterministic algorithms find an optimal schedule.
\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]
\item\label{part:Q} For $\Qm$ with positive rational speeds, the running time is
\[
   \Ot_{m,\eps}\!\left(n+\pmax^{m-1+\eps}
                     \min\left\{z,\left(\frac{\pmax}{z}\right)^{m-1}\right\}\right).
\]
For $z\ge \pmax^{1-1/m}L_p^3$ the bound improves to $\Ot_m(n+(\pmax^2/z)^{m-1})$.
\item\label{part:P} For $\Pm$, the running time is
\[
   \Ot_{m,\eps}\!\left(n+\pmax^{m-1+\eps}\min\{z,\sqrt{\pmax}\}\right).
\]
\end{enumerate}
\end{theorem}

For related machines the two terms in the minimum coincide at $z=\pmax^{1-1/m}$. Beyond this point the bound decreases as $z$ grows, down to $\Ot_m(n+\pmax^{m-1})$ at $z=\Theta(\pmax)$. For identical machines the factor $\min\{z,\sqrt{\pmax}\}$ stops growing once $z$ reaches $\sqrt{\pmax}$. Since all target loads are equal on identical machines, many distinct sizes lead to an even faster algorithm.

\begin{corollary}[Many distinct sizes on identical machines]\label{cor:denseP}
Fix $m\ge3$ and a sufficiently large constant $C_m$. If $z\ge C_m\sqrt{\pmax}\,L_p^9$, a deterministic algorithm finds an optimal schedule for $\Pm$ in time
\[
       \Ot_m\!\left(n+\pmax^{1+o(1)}+(\pmax/z)^m\right).
\]
If $z\ge \pmax^{1-1/m}L_p^3$, a deterministic algorithm takes $\Ot_m(n+\pmax)$ time. In particular, when $z=\Theta(\pmax)$ the deterministic running time is $\Ot_m(n)$.
\end{corollary}

\subsection{Technical overview}\label{sec:overview}

The classical dynamic program records the loads of $m-1$ machines, each as large as $n\pmax$, and makes one pass over its table per job. We keep the $m-1$ load coordinates but change which jobs the program sees, how it extends a state, and which states it keeps. After reducing the instance, we use predictions to process jobs in batches. We first prove a randomized version of Theorem~\ref{th:R} with the same running time (Proposition~\ref{th:random}, proved in Section~\ref{sec:runtime}). Sections~\ref{sec:derand}--\ref{sec:finish} then remove the randomness without changing the geometric recursion.

On unrelated machines, $m-1$ loads do not determine the last one, and it matters which machine we leave out. We test a makespan bound with the fractional assignment problem that maximizes the common slack. Negative slack proves infeasibility, and slack at least $m$ permits rounding. Otherwise the optimal dual prices select a machine $r$, whose load we minimize subject to capacities on the others. The same prices give every schedule that meets the bound a reduced cost of $O_m(1)$, and the later steps use this bound to confine the assignments they must consider. Lemma~\ref{lem:load} states the resulting subproblem (Section~\ref{sec:reduction}).

Dummy jobs turn the capacities into exact targets. A proximity argument in the style of Eisenbrand and Weismantel~\cite{ew} and Chen et al.~\cite{mcip} shows that some optimum differs from a rounded fractional optimum on only $O_m(\pmax^{m-1})$ jobs. Keeping a short list of candidates for each combination of source machine, processing time and destination therefore leaves $O_m(\zmax\pmax^{m-1})$ jobs. To single out one optimum, we perturb the costs by prices built from powers of indices, which we assign to machine--time pairs and to individual job options. The moments of these indices rule out unwanted short integer relations among the prices. Among the minimizers of the perturbed cost we take the lexicographically first assignment $\sigma^\star$, using one job order throughout the dynamic program. For every set $S$ of jobs, $\sigma^\star|_S$ is the canonical minimizer at its own loads, since any better assignment could be substituted into $\sigma^\star$. It therefore suffices to preserve this one entry at each step, even though we do not know its loads in advance (Section~\ref{sec:short}).

\smallhead{Extending by batches of predictions}
The geometric recursion builds a dictionary of complete assignments, one of which differs from $\sigma^\star$ on few jobs (Section~\ref{sec:dict}). We reveal the jobs in a random order, roughly doubling the observed set in each stage. At the start of a stage, we look for a prediction that makes few errors on the observed jobs of each state, and discard the state if the search fails. Why should that prediction remain accurate on the next jobs? If two predictions disagree often, a random prefix is likely to reveal many disagreements. For the state of $\sigma^\star$, we can compare the selected prediction with the accurate one in the dictionary. The selected prediction therefore makes few errors in the enlarged sample. Dividing the new jobs into sufficiently many random batches puts these errors in distinct batches with high probability. We can now extend the state over a whole batch by following its prediction with at most one change (Section~\ref{sec:observe}).

The single change could still move any job of the batch to any machine. An exchange argument narrows the candidates. Suppose that two jobs of a batch are predicted to run on $i$, both take time $4$ there, and they take times $3$ and $7$ on $y$. If the correction sends the second job to $y$, sending the first instead leaves the load of $i$ unchanged and saves $4$ units on $y$, so the perturbed optimum prefers it. We therefore group the possible moves by source machine, processing time on the source and destination, and in each group try only a job with the shortest time at the destination, breaking ties by the perturbation prices. This leaves $O_m(\zmax+\log(2\pmax))$ extensions per state. The same rule lets the pruning recursion remove options without losing $\sigma^\star$ (Section~\ref{sec:exchange}).

\smallhead{Pruning by certified improvements}
The main technical work is to keep the table at $\Ot_{m,\eta}(\pmax^{m-1+\eta})$ entries for any fixed $\eta>0$, independently of $n$. After merging at equal loads, the geometric pruning step deletes an entry only when some assignment of the same jobs reaches exactly its loads at strictly smaller cost. This protects the restriction of $\sigma^\star$. A fractional improvement of this kind is easy to find. The difficulty is integrality, since each job can move only once and only to an eligible machine. Building on the treatment of multidimensional subset sum by Chen, Mao, and Zhang~\cite{cmz} and of multi-choice programs in~\cite{mcip}, we set aside disjoint reserves of jobs that can absorb small rounding errors (Section~\ref{sec:switches}). Where the fractional solutions leave enough room, the reserves turn a fractional improvement into an integral one and the entry is deleted. Where they do not, the geometry yields structure instead: either an additional integer coordinate that the recursion tracks from then on (Section~\ref{sec:transfer}), or, near the boundary of the feasible region, a restriction of the options of most jobs (Section~\ref{sec:cover}). Section~\ref{sec:framework} handles the jobs whose option in $\sigma^\star$ is removed by such a restriction.

Why $\pmax^{m-1}$ entries? Divide each load by $\pmax$, so that a single job changes a coordinate by at most one. The analysis keeps the entries of each class of the table within a box of radius $p^{\delta}$ for a small constant $\delta>0$, and a unit box contains about $\pmax^{m-1}$ possible load vectors. Each new coordinate or restriction shrinks the box or thins the lattice of possible loads, but it may also split the table into several classes. A potential function shows that the total does not grow, and it bounds the dictionary in the same way (Section~\ref{sec:weight}).

Pruning requires more of the sample than a bound on the number of errors, because two predictions can have nearly equal total loads merely because large contributions of opposite signs cancel. How much cancellation survives on a sample? For a fixed pair and a fixed direction, sampling without replacement concentrates the positive and negative contributions separately. A union bound gives~\eqref{eq:physical} simultaneously for all pairs, endpoints and directions, even though pruning chooses its directions after seeing the table.

\smallhead{Choosing the samples deterministically}
In the randomized algorithm the union bound appears only in the analysis and costs no time. A deterministic algorithm must enforce the same estimates, and checking every pair of predictions explicitly could square the size of the dictionary. We therefore represent the predictions by a tree of single-job changes and cover nearby pairs by stars. Two predictions in a star can be compared through its center, so it suffices to balance signed differences along the edges. We also reserve jobs that witness disagreements, so that distant predictions do not look close on the sample. Finally, we do not know in advance which errors must be separated, so we construct several batch sequences per stage, one of which separates them. Merging at the end of each stage keeps the number of sequences from multiplying across stages. Section~\ref{sec:derand} states the precise guarantees needed to reuse the randomized proof.

\smallhead{Implementation}
Scanning the processing times for each of the $O_m(\zmax+\log(2\pmax))$ proposals per state would introduce a second factor of $\zmax$. Grouping the jobs by their options and processing times lets the proposals share this work (Section~\ref{sec:implementation}). In short, the exponent $m-1$ comes from counting states, the factor $\zmax$ comes from extending them, and this factor enters only once.

\smallhead{Related and identical machines}
Since the total work does not depend on the assignment, the amount left for the last machine is fixed once the other $m-1$ machines have received their work. Equal prices per unit of work therefore suffice, and Lemma~\ref{lem:load} gives the deterministic bound linear in $z$. When many sizes occur, we replace exact loads by residues. On related machines we reserve disjoint sets of jobs whose subset sums contain long arithmetic progressions with a common difference, so that a machine with enough capacity can use its reserve to reach its target once its residue is correct (Section~\ref{sec:related}). We compute the joint table of exact loads and residues by adapting Chan's halving method~\cite{chanhalver}. The adaptation replaces partial assignments by representatives that preserve the loads and residues on all machines simultaneously while keeping their job sets disjoint.

On identical machines all targets are equal, so residues work on every machine even when fewer sizes occur. Only a small exceptional set then needs a joint assignment. We split the remaining jobs into groups by balancing their work and ensuring that each group contains enough nonmultiples of every relevant divisor. This deterministic partition leaves one independent subset sum problem per group (Section~\ref{sec:identical}).

\subsection{Further related work}\label{sec:prior}

Algorithms for bounded integer programming with few rows~\cite{bipplus,bip,js} allow individual variable bounds, but encoding the choice of one machine per job directly would add one equation per job. Combinatorial $n$-fold programs~\cite{jkpt,jos,kkm} separate these local equations from the load constraints. Generalized $n$-fold programs~\cite{gnfold} allow several local equations per group, whereas the multi-choice formulation~\cite{mcip} prescribes one total per group.

Our geometric argument builds on the treatment of multidimensional subset sum by Chen, Mao, and Zhang~\cite[Theorem~1.1]{cmz} and on the treatment of exchanges within groups in~\cite{mcip}. In the dense case, Chen et al.~\cite{dense} show that under a lattice nonconcentration condition the subset sums fill the integer points of an inner zonotope. Our setting adds two constraints: each switch must respect eligibility and each job can switch at most once, and to prune a state we must certify a strict improvement in the perturbed objective at exactly the same loads on $m-1$ machines.

For $\Pm$ and $\Qm$, the multi-choice algorithm of Chen et al.~\cite{mcip} also gives a bound in terms of $z$. After padding as in Section~\ref{sec:few}, form one group for each size $a$ and prescribe its multiplicity as the group total. Each group has $m$ options, with columns $ae_1,\ldots,ae_{m-1},0$ and zero cost, and the target consists of the first $m-1$ loads. The group totals ensure that every job is assigned, and conservation of work enforces the last load.

In the notation of Chen et al.~\cite[Theorem~1.4, equation~(4)]{mcip}, the dimension is $d=m-1$, the coefficient bound is $N=\pmax$, the total number of options is $M\le m(z+1)$, and the largest group has $s_{\max}=m$ options. The costs need only a constant number of bits, and the grouped input has length $\Ot_m(z+1)$. Substituting these parameters into the factor $N^{2d+\eps}\min\{N^d,Ms_{\max}\}$ and accounting for grouping, makespan search and reconstruction gives deterministic time
\[
  \Ot_{m,\eps}\!\left(n+z\pmax^{2m-2+\eps}\right)
  \ \subseteq\ \Ot_{m,\eps}\!\left(n+\pmax^{2m-1+\eps}\right).
\]
This is the previous bound for $\Qm$ and $\Pm$ in Table~\ref{tab:bounds}.

Hermelin and Shabtay also consider restricted assignment and two unrelated machines~\cite[Theorem~7 and Corollary~1]{hs26}.
Rohwedder~\cite[Theorem~1]{roh} solves uniform-machine scheduling with integer speeds in $\pmax^{O(z)}n$ time, and Jansen et al.~\cite[Theorem~2]{jkpt} obtain $\pmax^{O(z)}|I|^{O(1)}$ time for high-multiplicity instances of encoding length $|I|$. Both allow the number of machines to vary.

For unrelated machines, Mnich and Wiese~\cite{mw} parameterize by the number of machines and the number of distinct processing times, Knop and Kouteck\'y~\cite{kk} by the largest processing time and the number of machine types, and Chen et al.~\cite{cmyz} by the rank of the processing-time matrix together with the largest processing time. In contrast, Lemma~\ref{lem:load} counts distinct processing times separately on each machine, which lets us extend a partial assignment without enumerating all job types at each state.

For a fixed number of related machines, Jansen and Wambsganz~\cite{jw} give a deterministic approximation scheme with running time $\Ot_m(n+\delta^{-(m-1)})$ for relative error $\delta$, and they report the same bound for the randomized scheme of Chen et al.~\cite{fptas}.

Exact search algorithms for identical machines also exploit the equivalence to multi-way number partitioning~\cite{korf,skm}. For two identical machines, the bounds stated in Section~\ref{sec:previous} follow from two results on subset sums. Chen, Mao, and Zhang~\cite[Corollary~1.2 and Section~10]{cmz} compute the optimal makespan in $\Ot_\eps(n+\pmax^{1+\eps})$ time. To recover a schedule, group the jobs by size, add an integer slack variable to the first load, and apply the search algorithm of Jin and Mao~\cite[Problem~2 and Theorem~1.1]{jm} within a binary search over the makespan. This takes $O(n+\pmax^{1+o(1)})$ time, including grouping and the expansion of the returned counts. Both algorithms are deterministic.

\section{Reduction to load minimization on one machine}\label{sec:reduction}

Our first goal is the following intermediate result, which Theorem~\ref{th:R} later supersedes. We prove it first because random samples make the algorithm easier to follow, and because the deterministic proof reuses most of the analysis. The reduction in this section serves both versions.

\begin{proposition}[Randomized version of Theorem~\ref{th:R}]\label{th:random}
Under the hypotheses of Theorem~\ref{th:R}, for any fixed $c>0$ a randomized algorithm finds an optimal schedule with probability at least $1-(2n\pmax)^{-c}$ in time
\[
             \Ot_{m,\eps,c}\!\left(n+\zmax\pmax^{m-1+\eps}\right).
\]
Every schedule it returns is feasible.
\end{proposition}

Fix a candidate makespan $\bar C$. Suppose we can minimize the load of one machine $r$ while keeping all other loads within their capacities. Comparing the minimum with the capacity of $r$ then decides feasibility. The choice of $r$ matters because our algorithm needs a bound on the reduced cost. We first state the required bound and then derive it from the fractional assignment problem.

\subsection{Machine capacities and the computational model}

Write $[a]=\{1,\ldots,a\}$ for a positive integer $a$, so $\mathcal J=[n]$ and $\mathcal M=[m]$. We assume $n\ge1$. If some $\mathcal M_j$ is empty, the instance is infeasible. Unused machines have load zero.

For each machine $i$, choose a unit $\lambda_i>0$ such that $p_{ij}=\lambda_i b_{ij}$ with $b_{ij}$ a positive integer for $i\in \mathcal M_j$. For integer processing times we can take $\lambda_i=1$.
For $\Qm$ we take $\lambda_i=1/s_i$ and $b_{ij}=p_j$.
For rational processing times, clearing denominators on each machine with eligible jobs and dividing by the greatest common divisor of the resulting integers gives the largest such unit on that machine. We may perform the same normalization on the job sizes of a related-machine instance by scaling all speeds accordingly.

Let $P_i\ge 1$ be an integer upper bound on $b_{ij}$ for machine $i$, and put
\[
    p=\max\{2,P_1,\ldots,P_m\},\qquad
    z_i=\bigl|\{b_{ij}:j\in\mathcal J,\ i\in\mathcal M_j\}\bigr|,\qquad
    \zmax=\max_{i\in[m]}z_i.
\]
Changing units preserves the number $z_i$ of distinct processing times on machine $i$. In Theorems~\ref{th:R} and~\ref{th:special} we can take $P_i=\pmax$ on every machine, so that $p=\max\{2,\pmax\}$. The cutoff at two affects only constants. For rational inputs the bounds depend on the integer magnitudes in the chosen units.

The algorithm operates on words of $O_{m,\eps}(\log(2np))$ bits. We write $\Ot_{m,\eps}$ to suppress factors polynomial in $\log(2np)$ and constants depending on $m$ and $\eps$.
The bounds count operations on the integer data. They exclude the bit cost of reading and normalizing rational inputs and of comparisons involving speeds or units longer than a word.

For a makespan bound $\bar C$, define the load and capacity of machine $i$ in integer units by
\begin{equation}\label{eq:deadline}
  \widehat L_i(\sigma)=\sum_{j:\sigma(j)=i} b_{ij},\qquad
  U_i=\min\left\{\sum_{j:i\in \mathcal M_j} b_{ij},\
                       \left\lfloor \bar C/\lambda_i\right\rfloor\right\}.
\end{equation}
Thus $L_i(\sigma)=\lambda_i\widehat L_i(\sigma)$. A schedule has $C_{\max}(\sigma)\le\bar C$ if and only if $\widehat L_i(\sigma)\le U_i$ for all $i\in\mathcal M$.
To compute $U_i$ even when $\lambda_i$ requires more than one word, search the integers from zero to the total eligible work on $i$ for the largest $t$ satisfying $\lambda_i t\le\bar C$. Binary search uses $O(\log(2np))$ comparisons under the convention above.

Some machine $i$ finishes at $C_{\max}^\star$, so the optimum belongs to at least one of the $m$ sorted lists
$\{\lambda_i t:0\le t\le\sum_{j:i\in \mathcal M_j}b_{ij},\ t\in\Z\}$.
We perform a binary search on each list by evaluating its entries as needed and take the smallest feasible value found. This requires $O_m(\log(2np))$ feasibility tests. We check every positive answer against the capacities.

\subsection{A common load minimization subproblem}

Fix nonnegative machine prices $\alpha_1,\ldots,\alpha_m$ summing to one. Choose $r$ with $\alpha_r=\max_i\alpha_i$, and renumber machines so that $r=m$. Define
\[
     d=m-1,\qquad V_0=\prod_{i=1}^{d}P_i.
\]
The first $d$ loads index the dynamic program. We call them the \emph{horizontal loads} and minimize the remaining load on $r$. For the choice $P_i=\pmax$ in Theorem~\ref{th:R}, we have $V_0=\pmax^{m-1}$.

Divide the load on $i$ by $P_i$, so that a single job contributes at most one. Assigning $j$ to $i$ gives the normalized load vector $\bar v_{ij}=(b_{ij}/P_i)e_i$, where $e_i$ is the $i$th unit vector in $\R^m$. Its price is $\alpha\bar v_{ij}$. We subtract the cheapest eligible price and divide by the largest machine price to obtain the reduced cost
\begin{equation}\label{eq:pricecost}
    \mu_j=\min_{i\in \mathcal M_j}\alpha\bar v_{ij},\qquad
    c_{ij}=\frac{\alpha\bar v_{ij}-\mu_j}{\alpha_r}.
\end{equation}
A row vector multiplied by a column vector denotes their scalar product. Since $\alpha_r\ge\alpha_i$ and $b_{ij}\le P_i$, all reduced costs lie in $[0,1]$.

We price unused capacity in the same way. Let $T=(T_i)_{i\le d}$ be the integer capacities and suppose $\widehat L_i(\sigma)\le T_i$ for $i\le d$. Charge each unused unit on these machines at the same rate as an assigned unit. Since the assigned and unused units on $i$ sum to $T_i$, the actual horizontal loads cancel in the following expression.
\begin{equation}\label{eq:charged}
\begin{aligned}
 c_T(\sigma)
   &=\sum_j c_{\sigma(j),j}+
              \sum_{i=1}^d\frac{\alpha_i(T_i-\widehat L_i(\sigma))}{\alpha_r P_i}\\
   &=\frac{\widehat L_r(\sigma)}{P_r}
       +\sum_{i=1}^d\frac{\alpha_i T_i}{\alpha_r P_i}
       -\frac{1}{\alpha_r}\sum_j\mu_j .
\end{aligned}
\end{equation}
For fixed $T$, only $\widehat L_r(\sigma)$ varies in the last line. Thus the assignments minimizing $c_T$ are exactly those minimizing $\widehat L_r$.

\begin{lemma}[Load minimization with bounded reduced cost]\label{lem:load}
Suppose the prices have a common denominator at most $p^{O_m(1)}$, and let $B_c=O_m(1)$ be nonnegative.
Given integer capacities $0\le T_i\le nP_i$ for $i\le d$, there is a deterministic algorithm with running time
\[
      \Ot_{m,\eps}\!\left(n+\zmax V_0 p^\eps\right)
\]
that returns an assignment satisfying the horizontal capacities or reports failure. If some such assignment has $c_T(\sigma)\le B_c$, the algorithm returns one minimizing $\widehat L_r(\sigma)$.
\end{lemma}

We first prove a randomized version of this lemma. Under the reduced-cost promise, one trial returns a minimizer with probability at least $2/3$. Even outside the promise, any assignment returned must pass the capacity checks. Section~\ref{sec:runtime} proves this guarantee and amplifies it to obtain Proposition~\ref{th:random}. Section~\ref{sec:finish} proves the deterministic lemma as stated.

For the feasibility test, we need its optimality guarantee only when $\bar C$ is feasible. In that case we will show that \emph{every} schedule meeting $\bar C$ satisfies the cost bound. If $\bar C$ is infeasible, either the algorithm reports failure or the returned assignment fails the capacity check.

\subsection{Choosing the distinguished machine by linear programming}

We use the assignment relaxation familiar from the rounding algorithm of Lenstra, Shmoys, and Tardos~\cite{lst}, but here its dual prices serve to select the machine whose load we minimize. The fractional assignment polytope is the product of the simplices on the sets $\mathcal M_j$. Its image in normalized load space is the Minkowski sum
\[
    K=\sum_{j=1}^n\conv\{\bar v_{ij}:i\in \mathcal M_j\}.
\]
Let $q_i=U_i/P_i$. The maximum common slack in the fractional relaxation is
\begin{equation}\label{eq:tauLP}
 \tau=\max_{v\in K}\min_{i\in[m]}(q_i-v_i)
     =\min_{\alpha\ge0,\ \sum_i\alpha_i=1}
           \left(\alpha q-\sum_{j=1}^n\min_{i\in \mathcal M_j}\alpha\bar v_{ij}\right).
\end{equation}
The equality follows from linear programming duality. The common slack $\tau$ determines which of three cases applies.
\begin{itemize}
\item If $\tau<0$, even the fractional relaxation is infeasible.
\item If $\tau\ge m$, choose an optimal fractional assignment with at most $m$ fractional jobs. Assign each of them to any machine in its support. Each normalized load increases by at most $m$, so the resulting schedule meets $\bar C$.
\item If $0\le\tau<m$, we use the optimal dual prices in Lemma~\ref{lem:load}. The small slack bounds the reduced cost, as shown below.
\end{itemize}

For any direction, linear optimization over $K$ takes one scan of the jobs. The equivalence of separation and optimization for rational polyhedra~\cite[Chapter~6]{gls} therefore gives the optimum in $\Ot_m(n)$ time in fixed dimension. The same argument applies to the epigraph of the dual objective, since a minimizing option for each job gives a supporting hyperplane. The input vectors have a common denominator at most $\prod_iP_i$, and the coordinates of all vertices of $K$ have $O_m(\log(2np))$ bits.

To recover an assignment realizing a specified fractional load vector $v$, split the jobs into two lists of nearly equal size with polytopes $K_1,K_2$. Choose a vertex $v_1$ of $K_1\cap(v-K_2)$ by successive coordinate optimization. Recurse on the two lists with loads $v_1$ and $v-v_1$, choosing a vertex in the local fiber at each leaf.

The resulting point is a vertex of the product of the assignment simplices intersected with the $m$ load equations. Indeed, a two-sided feasible perturbation would contradict the vertex choice at the first split where a child total changes, or the local vertex choice if no total changes. The minimal face of the product containing this point has dimension at most $m$, since a higher-dimensional face admits a nonzero perturbation preserving all loads. Hence at most $m$ jobs are fractional.

Each vertex choice restricts the preceding feasible set to a face. Consequently every intermediate total is a sum of job contributions at a vertex of the original sliced product. Cramer's rule applied to at most $m$ independent differences bounds the bit lengths by $O_m(\log(2np))$ when $v$ has that bit length, as it does at an optimal vertex of the relaxation. There are logarithmically many levels, and the lists on one level are disjoint. Thus assignment recovery also takes $\Ot_m(n)$ time.

Lemma~\ref{lem:load} also requires the prices to have a small common denominator. To ensure this, choose an extreme optimal price vector in~\eqref{eq:tauLP}. The dual objective is affine on every cell of the arrangement in the simplex defined by equalities $\alpha\bar v_{ij}=\alpha\bar v_{kj}$ for options of the same job. An extreme minimizer is a vertex of this arrangement, since otherwise it would lie in the interior of a segment on which the objective is affine and hence constant at its minimum. The defining equations of the vertex involve only the option comparisons and the simplex constraints. Cramer's rule gives a common denominator at most $p^{O_m(1)}$, independently of $n$ and the capacities.

\begin{proof}[Reduction of Proposition~\ref{th:random} and Theorem~\ref{th:R} to load minimization]
It remains to consider $0\le\tau<m$. Choose $r$ with maximum optimal price, so $\alpha_r\ge 1/m$, and set $T_i=U_i$ for $i\ne r$. For any schedule $\sigma$ meeting $\bar C$, we have $\widehat L_r(\sigma)\le U_r$. Substituting the optimal prices from~\eqref{eq:tauLP} into~\eqref{eq:charged} gives
\[
 c_T(\sigma)
    =\frac{\tau}{\alpha_r}-\frac{U_r-\widehat L_r(\sigma)}{P_r}
    \le\frac{\tau}{\alpha_r}<m^2.
\]
Apply the load minimization procedure of Lemma~\ref{lem:load} or its randomized version with $B_c=m^2$. When a feasible schedule exists and the call succeeds, the returned assignment minimizes $\widehat L_r$ subject to the other capacities, so $\widehat L_r\le U_r$. Conversely, we accept a schedule only after checking all $m$ capacities.

The running time per test is $\Ot_{m,\eps}(n+\zmax p^\eps\prod_{i\ne r}P_i)$. For integer processing times take $\lambda_i=1$ and $P_i=\pmax$ for every machine. Then $p=\max\{2,\pmax\}\le2\pmax$ and $\prod_{i\ne r}P_i=\pmax^{m-1}$ for any choice of $r$. Each machine has at most $n$ eligible jobs, and every finite processing time lies in $\{1,\ldots,\pmax\}$. Hence $\zmax\le\min\{n,\pmax\}$. The $O_m(\log(2n\pmax))$ tests in the makespan search contribute only a logarithmic factor.
\end{proof}

\section{A reduced instance and a canonical optimal assignment}\label{sec:short}

We begin with the steps common to both versions of Lemma~\ref{lem:load}. The input is a capacity vector $T$ for the first $d=m-1$ machines together with a reduced cost bound $B_c$, and the goal is to minimize $\widehat L_r$. Throughout the proof we measure loads in integer units.

Let $\operatorname{OPT}_S(x)$ be the minimum load on $r$ over assignments of the jobs in $S$ with horizontal load vector $x$. Put $\operatorname{OPT}_\varnothing(0)=0$ and assign value $+\infty$ to unattainable states. For $j\notin S$, write $\delta_{ij}$ for the horizontal contribution of assigning $j$ to $i$ and $\ell_{ij}$ for its contribution to machine $r$. The standard dynamic programming recurrence gives
\[
 \operatorname{OPT}_{S\cup\{j\}}(x)=
 \min_{i\in \mathcal M_j}\bigl(\operatorname{OPT}_S(x-\delta_{ij})+\ell_{ij}\bigr),
 \qquad
 (\delta_{ij},\ell_{ij})=
 \begin{cases}
   (b_{ij}e_i,0)&i\ne r,\\
   (0,b_{rj})&i=r.
 \end{cases}
\]
Here $e_i$ is a unit vector in $\R^d$. Even after preprocessing, many load vectors can occur, and the direct recurrence requires another pass over the table for every job.

Suppose that unused capacity has been filled with dummy jobs, so that the final horizontal load vector must equal $T$. Fix the canonical optimum $\sigma^\star$ specified in Section~\ref{sec:ties}. For a sample $S$, write $x^\star(S)$ for the horizontal loads of $\sigma^\star|_S$. At each completed stage our invariant is that \emph{the table contains $\sigma^\star|_S$ at index $x^\star(S)$}.

We know this index only at the full sample, where it equals $T$. However, a strict improvement at the same index would also improve the full assignment. This gives a test for discarding entries without knowing the index.

The algorithm builds a dictionary of complete predictions, then processes a growing sample of jobs. It tries all options for the first job. At the start of each stage it selects a prediction for each surviving state using the jobs seen so far. In the randomized algorithm, the new jobs arrive in consecutive batches of a random permutation. Each batch requires three operations.
\begin{enumerate}
\item \emph{Extend.} Follow the prediction on the new jobs. Also try changing one predicted choice, using the exchange rule to select the candidates.
\item \emph{Merge.} Reject proposals that fail the distance or exchange tests. At each horizontal load vector, retain a proposal of minimum fine cost, breaking ties by the canonical order.
\item \emph{Prune.} Use the geometric tests to certify improvements and discard the corresponding entries. Continue with the surviving assignments.
\end{enumerate}
For the state representing $\sigma^\star$, it suffices that the chosen prediction make at most one error in each batch. At the full sample, look up $T$ and restore the fixed jobs.

\par\medskip\noindent\begin{minipage}{\linewidth}
\smallhead{Guide to the proof of Lemma~\ref{lem:load}}
Sections~\ref{sec:framework}--\ref{sec:cover} give the geometric tools used by the dynamic program in Section~\ref{sec:dp}.
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.06}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.187\linewidth}>{\raggedright\arraybackslash}p{.606\linewidth}l@{}}
\toprule
\textbf{Step} & \textbf{Guarantee} & \textbf{Section}\\
\midrule
Prediction & Some prediction is close to $\sigma^\star$ in Hamming distance. & \ref{sec:dict}\\[2pt]
Extension & Random batches separate the errors on the path to $\sigma^\star$. & \ref{sec:observe}\\[2pt]
Pruning & Each deletion certifies an improvement at fixed loads. & \ref{sec:framework}--\ref{sec:cover}, \ref{sec:prune}\\[2pt]
Counting & One bound controls predictions and surviving states. & \ref{sec:weight}\\[2pt]
Implementation & Shared work gives the randomized time bound. & \ref{sec:implementation}\\[2pt]
Derandomization & A tree of edits and stars reduce the comparisons needed. & \ref{sec:derand}--\ref{sec:shortstars}\\[2pt]
& Deterministic samples and lookup give Theorem~\ref{th:R}. & \ref{sec:one}--\ref{sec:finish}\\
\bottomrule
\end{tabular}
\end{center}
\end{minipage}

\subsection{Encoding unused capacity}

We replace the inequality $\widehat L_i\le T_i$ by an equality. If the real jobs leave $t$ units unused, the dummy jobs must be able to supply exactly $t$ units at the price in~\eqref{eq:charged}.

For each $i\le d$, introduce dummy jobs that either contribute a specified positive integer to load $i$ or contribute zero. We denote these options by $i$ and $0$, respectively. The allowed positive contributions are at most $P_i$ and their subset sums must be exactly $\{0,\ldots,T_i\}$.

For $T_i=fP_i+a$ with $0\le a<P_i$ and $f\ge1$, use $f-1$ copies of $P_i$, one copy of $a+1$, and a binary decomposition of $P_i-1$. For $f=0$ use a binary decomposition of $T_i$. Here a binary decomposition of an integer uses consecutive powers of two, shortening the final term to obtain the required sum. Omit zero terms. If the terms are listed starting with the smaller binary terms, each term is at most one plus the sum of the preceding ones, which proves the subset-sum property.

For each dummy job $j$ associated with machine $i$, we allow $\sigma(j)\in\{0,i\}$. An assignment satisfying all horizontal capacities can now be extended to one with horizontal loads exactly $T$. The cost of a dummy job is zero for option $0$ and $\alpha_i b_{ij}/(\alpha_r P_i)$ for option $i$ with contribution $b_{ij}$. Thus the total reduced cost of the extended assignment is precisely~\eqref{eq:charged}. There are $O_m(n+\log(2p))$ dummy jobs and only $O_m(\log(2p))$ distinct sizes per machine.

\subsection{Proximity to a fractional assignment}\label{sec:proximity}

We need to identify a small set of jobs outside which we can fix the assignment. The following lemma states the outcome.

\begin{lemma}[Reduced instance]\label{lem:reduced}
In $\Ot_m(n)$ time one can either report that no assignment satisfies the horizontal capacities, or fix all real jobs outside a retained set and rebuild the dummy jobs, obtaining a reduced instance whose number of jobs satisfies
\begin{equation}\label{eq:length}
      N=O_m(\zmax V_0+\log(2p)),\qquad N=O_m(n+\log(2p)).
\end{equation}
In the second case, if some assignment satisfying the horizontal capacities has $c_T\le B_c$, then some optimum of the reduced instance also has reduced cost at most $B_c$. Moreover, restoring the fixed jobs turns any optimum of the reduced instance into an assignment that minimizes $\widehat L_r$ for the original instance.
\end{lemma}

The proof first bounds the \emph{number} of jobs that must move from a reference assignment. It then chooses a short list of candidates for these moves without knowing the optimum.

The proximity argument of Eisenbrand and Weismantel~\cite{ew} uses the Steinitz lemma to bound the distance to an integral optimum. Related arguments apply to block-structured and combinatorial $n$-fold programs~\cite{block,ehk,gupta}. We adapt the argument for groups of choices in Chen et al.~\cite[Lemma~2.2]{mcip}, keeping the separate coordinate bounds $P_i$ in the count of possible partial sums.

\begin{proof}
We first bound the number of moves. Minimize the load of machine $r$ fractionally subject to the horizontal equalities, including the dummy jobs. If the relaxation is infeasible, report failure. Otherwise use the decomposition of Section~\ref{sec:reduction} to obtain an optimum in which at most $m$ jobs are fractional. Mark these jobs and round them arbitrarily within their supports to obtain a reference assignment.

Among integral optima, if any exist, choose one differing from the reference assignment on as few unmarked jobs as possible. For each such difference take its change in normalized horizontal loads, directed from the reference assignment to the optimum. Each change has infinity norm at most one, and the infinity norm of their sum is at most $m$, since the marked jobs account for the remaining difference from the fractional optimum.

No nonempty subcollection of the changes can sum to zero. Otherwise, applying those changes to the fractional optimum would preserve the horizontal equalities and hence could not decrease the load of machine $r$. Reversing them in the integral optimum would then either decrease that load or keep it and reduce the number of differences, a contradiction in both cases.

Append the negative of the total change and apply the Steinitz rearrangement lemma~\cite{steinitz} in dimension $d$. All vectors have norm at most $m$, so the partial sums of a suitable ordering lie in a cube of radius $md$. Rotate the order to start just after the appended vector and omit that vector. The new partial sums lie in a cube of radius $2md$, and they are distinct by the absence of a zero-sum subcollection. They belong to the grid $\prod_{i\le d}P_i^{-1}\Z$. It follows that the number of changed unmarked jobs is at most
\begin{equation}\label{eq:proximity}
                F=\prod_{i=1}^{d}(1+4mdP_i)=O_m(V_0).
\end{equation}

We now select the jobs to keep, starting with all marked real jobs. The bound $F$ tells us how many candidates to keep for each possible move. For every triple $(i,a,y)$ with $i\ne y$, consider the unmarked real jobs assigned to $i$ in the reference assignment, with $b_{ij}=a$ and $y\in \mathcal M_j$. Retain the first $F$ such jobs in order of nondecreasing $b_{yj}$, or all of them if fewer exist. Take the union of the lists and fix all other real jobs to their reference machines.

To see that these choices preserve an optimum, consider a changed real job outside the retained set. Its list contains $F$ retained jobs, and fewer than $F$ of them are currently changed. Send an unchanged representative to the destination $y$ and return the omitted job to its source $i$. The load of $i$ is unchanged and the load of $y$ does not increase. If $y=r$, it cannot decrease either, by optimality. If a horizontal load decreases, the dummy jobs restore the equality. This may reassign many dummy jobs, which is harmless because dummy jobs are never fixed. Both real jobs are unmarked, so each substitution preserves the number of changed unmarked real jobs, which is at most $F$ by~\eqref{eq:proximity}. Repeating the substitution yields an optimum in which only retained real jobs change machines.

To form the reduced instance, subtract the fixed real loads from the capacities. Reject negative residual capacities and cap each remaining capacity at the total size of the retained jobs eligible on that machine. Rebuild the dummy jobs for these residual capacities and continue to denote the new target by $T$.

There are $O_m(\zmax)$ lists, each of at most $F$ jobs, and at most $m$ marked jobs, so we retain $O_m(\zmax V_0)$ real jobs. Since each capacity is capped at the total size of the retained jobs eligible on that machine, the number of new dummy jobs is at most a constant depending on $m$ times the number of retained jobs, plus $O_m(\log(2p))$. This gives the first bound in~\eqref{eq:length}. The second bound follows because we retain only input jobs and generate the new dummy jobs after capping the residual capacities. The entire reduction takes $\Ot_m(n)$ time.

At the original target, the substitutions cannot increase~\eqref{eq:charged}. Removing fixed jobs and reducing unused capacities subtracts only nonnegative terms. Hence some reduced optimum has cost at most $B_c$ whenever some assignment satisfying the horizontal capacities does. Finally, the fixed jobs contribute a constant to the load of $r$, and some optimum moves only retained real jobs. Restoring the fixed jobs therefore turns any reduced optimum into an assignment minimizing $\widehat L_r$.
\end{proof}

For bounded $p$, \eqref{eq:length} permits exhaustive enumeration. We solve instances with at most one job left directly. In the estimates below we may therefore assume that $N\ge2$ and that $p$ is sufficiently large.

\subsection{Deterministic prices and the canonical optimum}\label{sec:ties}\label{sec:pricesDet}

We use the same costs on every subset of jobs. Two numerical perturbations determine the exchange order and rule out short arithmetic relations when the load coordinates determine the cost. A final lexicographic comparison resolves any remaining ties. This keeps the numerical denominators polynomial in $p$.

The first cost, $C^0$, uses a common price for real jobs with the same processing time on a given machine. The second cost, $\vartheta$, distinguishes jobs even when exchanging them would leave those prices unchanged. Their combination preserves the primary objective of minimizing the load on $r$.

For a real job $j$, the \emph{slot} of option $i$ is the pair $s(i,j)=(i,b_{ij})$.
For a dummy job, the positive option uses a separate copy of the machine--size pairs, and the zero option uses a common zero slot. Index the reduced jobs permanently by $1,\ldots,N$. Write $b^{\rm real}_{ij}=b_{ij}$ for real jobs and $b^{\rm real}_{ij}=0$ for dummy jobs. We extend costs and vectors on individual options to assignments by summation.

Use the dimension bound $k_*$ specified in~\eqref{eq:scales}. Number the slots consecutively from one. Separately number job--option pairs by $(m+1)(j-1)+i+1$, including option zero. Let $T_*=(m+1)N$ bound both numberings. For the price construction only, put
\[
 n_{\rm mom}=2(k_*+1),\quad A=p^{d+3},\quad
 \Xi=1+2n_{\rm mom}A(T_*+1)^{n_{\rm mom}},\qquad u(t)=\sum_{a=0}^{n_{\rm mom}-1}\Xi^a t^a.
\]
For a slot $s$ with number $t$ put $u_s=u(t)$, and for a job--option pair with number $t$ put $u'_{ij}=u(t)$. Write $M_p=\Xi u(T_*)$. Since $k_*$ depends only on $m,\eps$ and $T_*=p^{O_m(1)}$, we have $M_p=p^{O_{m,\eps}(1)}$.

Let $Q_0\le p^{O_m(1)}$ be a common denominator for the costs~\eqref{eq:pricecost}, including those of the dummy jobs. Such a denominator exists by the price assumption and the bound on $\prod_iP_i$. Define
\begin{equation}\label{eq:Cslot}
 C^0_{ij}=c_{ij}+
     \frac{b_{ij}^{\rm real}}{4Q_0(Np+1)}
      +\frac{u_{s(i,j)}}{16Q_0(Np+1)(N{M_p}+1)} .
\end{equation}
A common denominator is $Q_1=16Q_0(Np+1)(N{M_p}+1)$.

For each real job $j$, let $f_j\in[m]$ be a preferred machine, possibly ineligible for $j$. Section~\ref{sec:detguard} chooses the $f_j$ after the part of the dictionary construction that uses only $C^0$. Set $\pi_{ij}=N-j+1$ if $j$ is real and $i\ne f_j$, and $\pi_{ij}=0$ otherwise. Define
\begin{equation}\label{eq:Cfine}
 \vartheta_{ij}=\frac{\pi_{ij}+u'_{ij}/(4N{M_p}+4)}{2(N+1)^2},\qquad
             C^{\rm fine}_{ij}= C^0_{ij}+\frac{\vartheta_{ij}}{2Q_1}.
\end{equation}
The total $\vartheta$-cost of any assignment is less than one, and the $\vartheta_{ij}$ have common denominator $Q_2=2(N+1)^2(4N{M_p}+4)$.

A switch changes the option of one job. Its formal slot difference is the unit vector of the new slot minus that of the old slot. Define the formal job--option difference analogously.

\begin{lemma}[Moment prices]\label{lem:moment}
For any choices of the preferred machines, consider a list of at most $k_*+1$ switches with integer coefficients of absolute value at most $A=p^{d+3}$. If the weighted sum of the changes in $C^0$ vanishes, so does the weighted sum of the formal slot differences. If the weighted sum of the changes in $\vartheta$ vanishes, so does the weighted sum of the formal job--option differences.
\end{lemma}
\begin{proof}
Multiply the relation by $Q_1$ for $C^0$ or $Q_2$ for $\vartheta$. By~\eqref{eq:Cslot} and~\eqref{eq:Cfine}, all terms before the final prices are multiples of $4(NM_p+1)$. The remaining sum has magnitude at most $n_{\rm mom}Au(T_*)<M_p$, so it is zero. Write it as $\sum_t a_t u(t)$, with $\sum_t |a_t|\le n_{\rm mom}A$. Every moment $\sum_t a_t t^b$ for $0\le b<n_{\rm mom}$ has magnitude less than $\Xi/2$. Reduction modulo $\Xi$ and successive division give zero for each moment. If $q\le n_{\rm mom}$ distinct indices occur, the first $q$ moments give a square nonsingular Vandermonde system. Hence every $a_t=0$.
\end{proof}

\smallhead{Order of comparison}
At fixed horizontal loads, minimizing the \emph{fine cost} $C^{\rm fine}$ compares assignments lexicographically. First minimize the load on $r$. Next minimize the sum of real processing times in integer units, then the total slot price, then the sum of the $\pi_{ij}$, and finally the sum of the $u'_{ij}$. The entire range of the lower-priority terms is less than one unit of the preceding term. All perturbations together add less than one to the original cost.

In particular, suppose a reassignment decreases one real load and increases none of the others. Refill any unused horizontal capacity with dummy jobs. If the load of $r$ decreased, the primary objective improved. Otherwise the sum of real processing times decreased. In either case the new assignment has smaller fine cost.

\smallhead{Canonical choice}
Fix a total order of the jobs for comparing assignments. Among the minimizers of $C^{\rm fine}$ at fixed horizontal loads, take the lexicographically first assignment in this order, comparing the options by label. Use the induced order on each subset. At the full target, denote the chosen assignment by $\sigma^\star$ whenever it exists. The comparison order may be chosen after the dictionary has been built. It affects only ties in the table. All prices, boxes and exchange tests continue to use the permanent indices.

Every restriction $\sigma^\star|_S$ is the canonical minimizer at its own horizontal loads. Replacing the restriction by a cheaper assignment or a lexicographically earlier one of equal cost would improve the complete choice. The geometric tests will certify strict cost improvements. We use the final lexicographic comparison only when merging proposals.

\smallhead{Pairwise exchanges}
For real jobs with the same processing time on machine $i$, order the possible moves to machine $y$ lexicographically by
\begin{equation}\label{eq:keypair}
             \kappa_{iy}(j)=(b_{yj},\,\vartheta_{yj}-\vartheta_{ij}),
\end{equation}
with an infinite key when $y\notin\mathcal M_j$. For each fixed ordered pair of eligible machines, distinct jobs have distinct second coordinates. Otherwise the difference of their two switches would contradict Lemma~\ref{lem:moment} for $\vartheta$. The same argument applies to two dummy jobs making the same move.

Suppose real jobs $u$ and $v$ run on $i$ and $y$, respectively, and that each is eligible on the other's machine. Optimality of $\sigma^\star$ rules out the simultaneous conditions
\begin{equation}\label{eq:swap}
 \begin{gathered}
 b_{yu}\le b_{yv},\qquad b_{iv}\le b_{iu},\\
 \text{at least one inequality is strict, or both are equalities and}\\
         \vartheta_{yu}-\vartheta_{iu}<\vartheta_{yv}-\vartheta_{iv}.
 \end{gathered}
\end{equation}
A strict inequality decreases at least one load without increasing the other. When both are equalities, the slot counts are unchanged, so the last comparison determines the improvement.
Every pair of real jobs in a restriction $\sigma^\star|_S$ is also a pair in $\sigma^\star$, so the condition is excluded in every restriction as well. This holds even if the dummy jobs in $S$ cannot fill the slack created by a strict decrease, because the improving exchange is carried out in the full assignment $\sigma^\star$, with all its dummy jobs. In particular, if $u<v$, $f_u=y$ and both processing-time inequalities are equalities, the decrease of $N-u+1$ at $u$ exceeds the possible increase of $N-v+1$ at $v$ even after the individual prices are included.

\begin{lemma}[Properties of the fine cost]\label{lem:fine}
For any choice of preferred machines the following hold.
\begin{enumerate}
\item At fixed horizontal loads, $C^{\rm fine}$ compares assignments lexicographically by the load on $r$, the sum of real processing times, the total slot price, the sum of the $\pi_{ij}$ and the sum of the $u'_{ij}$.
\item At a feasible target, the canonical minimizer $\sigma^\star$ restricts to the canonical minimizer at its own horizontal loads on every subset of jobs.
\item For every ordered pair of eligible machines, distinct real jobs have distinct keys~\eqref{eq:keypair}.
\item No two real jobs of $\sigma^\star$, or of any restriction $\sigma^\star|_S$, satisfy~\eqref{eq:swap}.
\end{enumerate}
\end{lemma}
\begin{proof}
The four assertions are proved in the paragraphs \emph{Order of comparison}, \emph{Canonical choice} and \emph{Pairwise exchanges} above.
\end{proof}

\subsection{Parameters and the order of constants}\label{sec:params}

The reduction leaves $N$ jobs, with $N$ bounded by~\eqref{eq:length}. We now choose the scales for the two recursions. The dictionary must predict the optimum accurately enough for the sample table to correct its errors. We therefore give the dictionary a smaller allowance for exceptional jobs (Section~\ref{sec:framework}). The parameter $s$ bounds the length of short sums of load changes, and $k_*$ bounds the horizontal dimension.

On a first reading, it suffices to remember that $s$ grows more slowly than the dictionary scale $B_0$, which in turn grows more slowly than the sample table scale. Fix a rational $0<\Delta\le\min\{1/10,\eps/10\}$ and set
\begin{equation}\label{eq:scales}
\begin{gathered}
 L=10+\lceil\log_2(2Np)\rceil,\qquad
 b_1=\frac{\Delta}{1000(d+1)},\qquad \kappa=\frac{b_1}{1000},\qquad b_0=\frac{\kappa}{100},\\
 k_*=\left\lceil\frac{10(d+1)}{b_0}\right\rceil,\qquad
 \alpha_0=\left(\frac{b_0}{10^5(m+1)}\right)^3,\\
 s=\lceil p^{\alpha_0}\rceil,\qquad B=\lceil p^b\rceil,\qquad
 b=\begin{cases}b_0 &\text{for the dictionary},\\
                 b_1 &\text{for the sample table}.
 \end{cases}
\end{gathered}
\end{equation}
Write $B_0=\lceil p^{b_0}\rceil$ for the dictionary scale. All exponents of $L$ that appear below are fixed once $m$ and $\eps$ have been chosen, so $L^{O(1)}=p^{o(1)}$ by~\eqref{eq:length}. We round integer parameters upward when needed, allowing constant factors in the estimates. The threshold $M_l$ below controls when an option is removed from a set of size $l$. For a sufficiently large fixed $A$, put
\begin{equation}\label{eq:heights}
       M_l=s^2 L^{A(l-1)}\quad(2\le l\le m+1),\qquad
                     R=M_{m+1}\le p^{3\alpha_0}.
\end{equation}
The Hamming bounds for the complete prediction, the prediction selected at the start of a stage and its use during the stage are respectively
\[
 H_0=B_0L^6,\qquad H_1=\lceil p^\kappa\rceil,\qquad H_2=\lceil p^{8\kappa}\rceil.
\]
In particular $H_0L^{O(1)}=o(H_1)$ and $H_2=o(p^{b_1/10})$.

The table summarizes the parameters used to prove Lemma~\ref{lem:load}.
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.24\linewidth}>{\raggedright\arraybackslash}p{.53\linewidth}l@{}}
\toprule
\textbf{Parameter} & \textbf{Role} & \textbf{Where}\\
\midrule
$L=10+\lceil\log_2(2Np)\rceil$ & logarithmic unit & \eqref{eq:scales}\\
$\Delta,\ b_1,\ \kappa,\ b_0$ & slack, table, sampling and dictionary exponents & \eqref{eq:scales}\\
$B=\lceil p^b\rceil$, $B_0$ & scales for exceptional jobs and window radii & \eqref{eq:scales}\\
$s=\lceil p^{\alpha_0}\rceil$ & length of short sums of switches & \eqref{eq:scales}\\
$k_*$ & bound on the horizontal dimension & \eqref{eq:scales}\\
$M_l$, $R=M_{m+1}$ & deletion thresholds and bound on increments & \eqref{eq:heights}\\
$Z=L^G$ & slack in the size test & \eqref{eq:size}\\
$G_1$ & exponent bounding the core indices $I\le I_\Lambda\le L^{G_1}$ & \eqref{eq:index}\\
$\delta=L^{-K_0}$, $\gamma=L^{-C_\gamma}$ & depth margin and interpolation factor & \ref{sec:transfer}\\
$h_t$ & number of tuples per pair & Lemma~\ref{lem:variation}\\
$C_*$ & normalization of an added coordinate & \eqref{eq:newaxis}\\
$a,\ D_{\rm cov},\ J_c,\ \eta$ & window exponent, depth, cost exponent and accuracy in the covering lemma & \ref{sec:cover}\\
$H_0,H_1,H_2$ & Hamming radii for predictions & \ref{sec:dict}, \ref{sec:observe}\\
$Q_b$, $\lambda_s$ & batch field size and accuracy of load estimates & \ref{sec:stages}, \ref{sec:observe}\\
$\zeta,\ \xi_0,\ \zeta_c$ & exponents in the weight of a node & \ref{sec:weight}\\
\bottomrule
\end{tabular}
\end{center}

\smallhead{Symbols with local meanings}
In Section~\ref{sec:reduction}, $K$ is the fractional load region and $\tau$ is the common slack. In Section~\ref{sec:transfer}, $K$ is the epigraph of the fractional cost, $\tau=(\tau_x,\tau_c)$ is a transfer target and $\beta$ is an intercept of a supporting bound. Section~\ref{sec:cover} uses $\Omega$ for a convex body, $s$ for interpolation time and $\nu$ for the tilt. In Section~\ref{sec:narrow} we write $\kappa_{\rm w}$ for the width bound. In Sections~\ref{sec:one} and~\ref{sec:stages}, $\eta$ denotes a sampling accuracy and $d_Z$ a Hamming distance. The sections on related and identical machines use their own $q$, $Q$, $M$, $U$, $E$ and the thresholds $K_\rho$ and $K_Q$.

\smallhead{Order of the constants}
The exponents in~\eqref{eq:scales} depend only on $m$ and $\eps$. This fixes the moment prices and hence a denominator exponent $D_0$ for both phases. We then set $a=12$ and choose $G$, which fixes $G_1$. Next we choose the covering depth $D_{\rm cov}$ and cost exponent $J_c$, followed by the accuracy of the covering lemma and $K_0$. We then fix $A>K_0+20$ and finally $C_\gamma$ and $C_*$. Section~\ref{sec:weight} explains these choices. All subsequent estimates hold for sufficiently large $p$ once the constants are fixed.

\subsection{Linear dependence of a perturbed cost}\label{sec:generic}

When the load coordinates determine all cost differences, the cost can no longer distinguish choices at a fixed load vector. The prices of Section~\ref{sec:ties} ensure that only a few choices remain. We bound the number of active slots for $C^0$ and the number of undecided jobs for $\vartheta$.

During the algorithm each job $j$ has a nonempty set $Y_j$ of admissible options. A switch within $Y_j$ induces a horizontal change $\Delta X$. The current changes span $\R^k$ and generate a lattice $\Gamma$. The parameters $k_*$ and $R$ are specified in Section~\ref{sec:params}. We will have $k\le k_*$ and
\begin{equation}\label{eq:gentrigger}
       \norm{\Delta X}_\infty\le R,\qquad W=2^k/\det\Gamma\le p^{d+1},
                         \qquad (C_kR)^k\le p
\end{equation}
for sufficiently large dimension-dependent constants $C_k$. At rank zero we take $W=1$.

\begin{lemma}[Few choices under linear dependence]\label{lem:generic}
The following statements hold simultaneously for all admissible sets and coordinate maps satisfying~\eqref{eq:gentrigger}.
\begin{enumerate}
\item If $\Delta C^0$ is linear in $\Delta X$ on the admissible switches, at most $2k$ slots occur in nonsingleton admissible sets.
\item If $\Delta\vartheta$ is linear in $\Delta X$ on these switches, at most $k$ jobs have nonsingleton admissible sets.
\end{enumerate}
\end{lemma}
\begin{proof}
We express each additional load change in terms of a basis using a bounded integer relation. Lemma~\ref{lem:moment} will give the same relation among the formal differences.

Choose $k$ independent horizontal changes and one further change. Each determinant of a $k$-tuple divided by $\det\Gamma$ is an integer of absolute value at most $(C_kR)^k W$. Cramer's rule thus expresses a nonzero integer multiple of the last change as a combination of the first $k$, with all coefficients of absolute value at most $p^{d+3}$. At rank zero use the last change alone.

If the cost changes are linear in the load changes, each such relation also holds among the cost changes. Lemma~\ref{lem:moment} therefore gives the corresponding relation among the formal differences. Each additional formal difference lies in the span of the first $k$.

For slot differences, form the graph on active slots whose edges are the admissible switches. Its incidence matrix has rank equal to the number of vertices minus the number of connected components. Every component contains at least two vertices, so the number of active slots is at most $2k$, which proves the first assertion. For job--option differences, one switch per job with at least two options gives a linearly independent set, which proves the second.
\end{proof}

The algorithm starts with $C^0$. Once the changes of $C^0$ are linear in the horizontal changes, the remaining contribution to the fine cost at a fixed horizontal vector of regular choices is determined by $\vartheta$, and we switch to $\vartheta$. At the next dependence, at most $k_*$ jobs still have more than one admissible option. Section~\ref{sec:prune} explains how to compare actual assignments that use options outside the current sets.

\section{Admissible assignments and changes of coordinates}\label{sec:framework}

The proof of Lemma~\ref{lem:load} uses two recursive procedures. The first builds a \emph{dictionary} of complete assignments, at least one of which differs from $\sigma^\star$ on few jobs. The second prunes a table of assignments on a sample of jobs. Both progressively restrict the options of each job. Since a restriction can eliminate an option used by $\sigma^\star$, we distinguish the actual assignment from the one used in the geometric analysis.

\subsection{Surrogate assignments}\label{sec:surrogates}

At a node let $Y_j$ be the nonempty set of options still available to job $j$. We call these the \emph{regular options}. The sets $Y_j$ can only shrink along a path. Fix an ordering of the options independent of the preferred machines, and take the least element of $Y_j$ as the \emph{base option} of $j$.

Given an actual assignment $\sigma$, call $j$ \emph{exceptional} if $\sigma(j)\notin Y_j$. The \emph{surrogate assignment} retains every regular choice and sends each exceptional job to its base option. We measure option vectors relative to the base, subtracting the sum of the base contributions from the target as well. In these coordinates an exceptional job contributes zero to the surrogate. We update the bases after restrictions as needed, leaving the actual assignment unchanged.

We call the actual assignments we track at a node its \emph{preserved assignments}. In the dictionary we track $\sigma^\star$ along the branch that follows its surrogate. In the sample table we track the actual assignment of each entry at the node, provided it has passed the exchange test on real jobs and differs from a dictionary prediction at at most $H_2$ jobs. As the sets $Y_j$ shrink, the surrogate of a preserved assignment may change. A table entry can still be pruned if we certify a strict improvement at the same original loads.

The scale $B$ from Section~\ref{sec:params} controls the number of exceptional jobs.

\subsection{Load coordinates and the cost}

A \emph{switch} changes the choice of a single job from one regular option to another. Fix an orientation of each unordered pair of options, including the dummy pairs $\{0,i\}$. The \emph{switch vector} is the signed change in the original integer horizontal loads, before normalization. Reversing a switch negates the vector. A pair involving $r$ or $0$ changes only one horizontal coordinate. Two switches with the same switch vector may have different costs.

Let $X$ be the sum of the selected horizontal option vectors in the current coordinates. Let $k$ be the dimension of the space spanned by the horizontal increments of the switches. Initially we use the normalized horizontal loads, retaining a set of independent coordinate rows on the span of the switches. Every subsequent projection is injective on the surviving span. Thus the original horizontal load changes can always be recovered. At rank zero each $Y_j$ is a singleton, because every switch changes at least one original horizontal load.

To count the possible loads, we track the lattice $\Gamma$ generated by the current horizontal changes. Write $W=2^k/\det\Gamma$ for $k>0$ and $W=1$ for $k=0$. At positive rank this is the volume of $[-1,1]^k$ in units of a lattice cell. Initially $W\le2^dV_0$ since the projected lattice is contained in the corresponding coordinate projection of $\prod_{i\le d}P_i^{-1}\Z$.

In addition to $X$ we keep a scalar cost $C$. Its initial value $C^{\rm init}$ is $C^0$ in the first phase and $\vartheta$ in the second. We maintain a linear map on changes that recovers the original normalized horizontal load change and the initial cost change in the current phase,
\begin{equation}\label{eq:inverse}
       (\Delta X,\Delta C)\longmapsto
         (\Pi\Delta X,\ \rho\Delta C+\ell\Delta X)
         =(\Delta X^{\rm orig},\,\Delta C^{\rm init}),
                         \qquad 0<\rho\le1.
\end{equation}
Here $\Pi$ is a matrix and $\ell$ is a row vector. Since $\rho>0$, a strict decrease in $C$ at fixed $X$ strictly decreases $C^{\rm init}$. During the second phase $\Delta C^0$ is also linear in $\Delta X$ on regular switches. We call the cost independent if the joint changes have rank $k+1$. If it is dependent, we apply the phase transition of Section~\ref{sec:switchphase} before any further step requiring independence.

Throughout the recursion, the horizontal increment of a switch depends only on its pair and its switch vector. Within each pair, every signed zero sum of at most $2s$ switch vectors induces a zero sum of the corresponding increments. Both properties hold initially and are preserved by linear maps and restrictions. Section~\ref{sec:narrow} establishes them when a new coordinate is added.

Write $\cube=[-1,1]^k$ in the current horizontal space and use the same notation for a cube in the dimension indicated by its argument. A unit row has infinity norm one. The support function of $K$ is $h_K(w)=\sup_{x\in K}wx$ in directions where this is finite. Lattice determinants are measured with respect to Euclidean volume in the lattice span.
The following operations ensure that every component of a horizontal or cost increment has magnitude at most $R$.

\subsection{Restricting the admissible sets}\label{sec:restrictions}

Some operations fix a bounded number of jobs to regular options. Others eliminate options with large losses in a supporting direction $w=(u,-\xi)$, where $\xi\ge0$. We record each such row with a positive tolerance $b_w$ between $L^{-O(1)}$ and $L^{O(1)}$.
Write $v_{xj}$ for the joint load and cost vector of option $x$ at job $j$ at the time the row is recorded. The \emph{score} of $x$ at $j$ is its loss relative to the best option in this direction, scaled by the tolerance, given by
\begin{equation}\label{eq:score}
       d_{w,x,j}=\frac{\max_{z\in Y_j} w(v_{zj}-v_{xj})}{b_w}.
\end{equation}
Tolerances are chosen up to constant factors so that every assignment $x$ passed to the child satisfies
\begin{equation}\label{eq:scoretotal}
             \sum_{j:\, x_j\in Y_j} d_{w,x_j,j}\le B
                  \qquad\text{when the row is recorded}.
\end{equation}

Keep the original coordinates and sets for each record. In subsequent tests we recompute the maximum over the \emph{current} set $Y_j$ in the recorded coordinates. The resulting trimmed score is no larger than the recorded score. Order the records by creation time, using a fixed order common to all jobs for records created together.
For each job with $l=|Y_j|\ge2$, scan the records in this order and the options within each record in increasing label order. Delete the first option whose trimmed score exceeds $M_l$. After each deletion update $l$ and restart the scan, recomputing the maxima over the remaining options. Stop when all tests pass or only one option remains. Thus jobs with the same initial option set and the same test outcomes undergo the same deletions, independently of their indices. Although the trimmed scores can only decrease, a deletion also lowers the threshold for the remaining options.
We treat a main restriction and each subsequent exchange restriction of Section~\ref{sec:exchange} as separate steps. In each step we first impose its fixings, new records or exchange restrictions and run the trimmed score tests to completion. We then update the bases and determine the surviving lattice in the incoming coordinates, before applying the coordinate change for that step.

The following operations either rescale a direction in which the loads or costs vary little, or record an additional integer quantity.
\begin{enumerate}
\item \emph{Horizontal restriction.}
A family of horizontal rows $v$ with widths $b_v$ determines
\[
       Q=\cube\cap\{x:|vx|\le b_v\text{ for every selected row }v\},
                 \qquad q=\vol(Q)/2^k .
\]
Each $(v/b_v,0)$ is a bounded linear combination of at most two recorded rows $w/b_w$. If the rank is unchanged, choose a basis of maximum absolute determinant among the cube rows and the normalized rows $v/b_v$. The inverse image of the cube under the basis matrix contains $Q$ and lies in $kQ$, since every other row has coefficients of absolute value at most one in this basis. Use the basis rows divided by a sufficiently large dimension-dependent constant as the new coordinates. By comparing volumes, the new value of $W$ is at most $C_kq$ times its old value before any restriction of the lattice. The cost is unchanged.
\item \emph{Cost restriction.}
Record a low-loss row $(g,-1)$ with tolerance $L^{-J_c}$ up to a constant factor. If the horizontal rank is unchanged, replace $C$ by $(C-gX)/(C_k L^{-J_c})$ for sufficiently large $C_k$. This leaves the horizontal coordinates unchanged and multiplies $\rho$ by $C_kL^{-J_c}<1$.
\item \emph{Addition of a horizontal coordinate.}
In the narrow case of Section~\ref{sec:narrow}, append the coordinate
\begin{equation}\label{eq:newaxis}
                  (Z'-\lambda X)/\omega,\qquad
                     \omega=s^2L^{C_*}/B ,
\end{equation}
where $Z'$ is integer-valued, $\lambda$ is a horizontal row and $C_*$ is a fixed constant. Its increments have absolute value at most one (proved in Section~\ref{sec:narrow}). The old coordinates are retained, possibly dividing the horizontal coordinates by a fixed constant, and the cost is unchanged.
\end{enumerate}
If the horizontal rank drops, keep $C$ and $\rho$ unchanged and project onto the old horizontal coordinates corresponding to a largest absolute minor on the surviving span. The inverse on this span has bounded norm by maximality. We may divide the retained horizontal coordinates by a dimension-dependent constant when necessary. Keep all recorded scores, including those for rows omitted from the new coordinates. A pure deletion or an exchange restriction that preserves rank leaves the coordinates unchanged.

\subsection{Restricting admissible sets by exchanges}\label{sec:exchange}

The exchange rule~\eqref{eq:swap} lets us remove options without creating new exceptional jobs. We prove this for the actual choices of the preserved assignments. Section~\ref{sec:compression} shows how to represent the restricted sets efficiently.

For the current scale $B$, let $h=\lceil B^2\rceil$.
Let $U$ consist of the real jobs in the current sample, or all real jobs when constructing the dictionary, except for jobs fixed individually by the arithmetic restrictions.
We store the latter separately. Jobs with singleton admissible sets remain in $U$ unless explicitly fixed.
Job indices are permanent, and we set $b_{ij}=+\infty$ if machine $i$ is ineligible for job $j$.

In the first phase, up to and including the first dependence, define the \emph{profile} of job $j$ to be
\[
                 \bigl(S,(a_i)_{i\in S}\bigr),
                 \qquad S=Y_j,\quad a_i=b_{ij}\quad(i\in S).
\]
A group $G$ consists of all jobs of one profile, and we denote its admissible set by $S_G$.
Within a group, each switch induces the same change in every current or earlier coordinate map needed to reevaluate the scores.
Indeed, the profile determines the original switch vector and both slots, the job-specific minimum price cancels in a difference, and each added horizontal coordinate depends only on the machine pair and its switch vector.

Consider a group $G$ with admissible set $S$. The jobs of $G$ agree in processing time on $S$, but can differ on machines outside $S$. For each outside machine $y$, keep a short list of the jobs of $G$ that run fastest on $y$. These lists will certify that certain jobs, even outside $G$, cannot be assigned to $y$ in an assignment we must preserve.

For each group $G$ with $S_G=S$ and each $y\notin S$, order the jobs in $G$ lexicographically by $(b_{yj},j)$ and select the first $\min\{h,|G|\}$ jobs.
If $|G|\ge h$, let $(c_{Gy},t_{Gy})$ be the $h$th pair in this order.
Define $R_G$ to be the set of jobs in $U$ satisfying
\begin{equation}\label{eq:guard}
   b_{ij}=a_i\quad(i\in S),\qquad
   (b_{yj},j)\ge(c_{Gy},t_{Gy})\quad(y\notin S).
\end{equation}
When $c_{Gy}=+\infty$ we impose only $b_{yj}=+\infty$. Set $R_G=\varnothing$ for $|G|<h$.
By separating the strict and equality cases in each lexicographic comparison, we can express $R_G$ as a disjoint union of $O_m(1)$ boxes in the processing-time coordinates and the job index.

Let $E=\bigcup_G(G\setminus R_G)$.
Each job in $G\setminus R_G$ belongs to a selected list for $G$ unless $|G|<h$, in which case we store the entire group.
Thus $|E|$ is at most $O_m(h)$ times the number of groups, including groups with $S_G=[m]$.

For a finite threshold $(c_{Gy},t_{Gy})$ and a preserved assignment $\sigma$, call a real job $u$ in its domain a \emph{witness} if
\[
 f_u=y,\quad \sigma(u)\in S_G,\quad b_{iu}=a_i\quad(i\in S_G),\qquad
 (b_{yu},u)\le(c_{Gy},t_{Gy}).
\]
In particular, the witness may be outside $G$.

\begin{lemma}[Restriction by exchanges]\label{lem:guard}
Throughout the first phase of either recursion, for every preserved assignment each finite threshold has a witness.
For every group $G$, each preserved assignment at the node assigns every job of $R_G$ to a machine in $S_G$.
\end{lemma}
\begin{proof}
Section~\ref{sec:detguard} establishes the witness assertion using the incoming bounds in Section~\ref{sec:invariants}. To see why it suffices, suppose a job $v\in R_G$ is assigned to $y\notin S_G$. Its eligibility on $y$ forces $c_{Gy}$ to be finite. Take a witness $u$ and let $i=\sigma(u)\in S_G$.
Then $b_{iv}=b_{iu}$ and $b_{yu}\le b_{yv}$.
If $b_{yu}=b_{yv}$, the ordering of the indices and $u\ne v$ imply $u<v$.
In either case the exchange of $u$ and $v$ is forbidden by \eqref{eq:swap}, using $f_u=y$ in the equality case.
\end{proof}

For $j\in U\setminus E$, replace $Y_j$ by
\begin{equation}\label{eq:mask}
                        \bigcap_{G:\,j\in R_G} S_G .
\end{equation}
The family in \eqref{eq:mask} includes the original group of $j$, so the new set is contained in $Y_j$.
By Lemma~\ref{lem:guard}, it contains the machine selected by each preserved assignment.
Leave the admissible sets of jobs in $E$ unchanged.
An empty intersection at any job of $U$ contradicts the lemma on a preserved path.
Discard a dictionary branch on which this happens. The lemma rules out such an intersection in a nonempty sample class.
Finally, reevaluate the earlier scores on the restricted sets.
The intersection step creates no new exceptional job. Any job that becomes exceptional during reevaluation is charged to the original score record as in Section~\ref{sec:exceptional}.

\subsection{Bounding the contribution of exceptional jobs}\label{sec:exceptional}

We bound both the number of choices the surrogate changes and the total variation still possible at those jobs. A singleton $Y_j$ contributes nothing to this variation.

For now assume that a recursion path contains $O(L)$ score records and $O(BL^3)$ explicit fixings. Section~\ref{sec:weight} justifies these bounds by imposing provisional limits and proving they cannot be reached. The induction in Section~\ref{sec:invariants} uses the bound on exceptional jobs at the parent to apply Lemma~\ref{lem:guard}. The lemma then ensures that the exchange restriction creates no new exceptional jobs at the child.
Consider a preserved assignment $\sigma'$ along the path. If $\sigma'(j)$ is no longer admissible and $|Y_j|=l\ge2$, the option $\sigma'(j)$ was deleted from a set of size at least $l+1$. An explicit fixing would have left a singleton. By Lemma~\ref{lem:guard}, exchange restrictions preserve the required regular choices. Thus some record created while the job was regular gave this option a score greater than $M_{l+1}$. Summing~\eqref{eq:scoretotal} over the records yields
\begin{equation}\label{eq:exceptional}
       |\{j:\sigma'(j)\notin Y_j,\ |Y_j|=l\}|
                             =O(BL/M_{l+1})\quad(2\le l\le m).
\end{equation}
There are $O(BL/M_2)$ exceptional jobs due to scores and $O(BL^3)$ exceptional jobs in total. Only $o(B/s^2)$ of them have a nonsingleton admissible set.

Fix $l\ge2$. The deletion that created an exception at a job with $|Y_j|=l$ was charged at least $M_{l+1}$. We claim that any two remaining options at this job differ by at most $M_l$ in each current coordinate. For a recorded row this follows from the trimmed scores, since both losses from its maximum are in $[0,M_l]$ after scaling. The fixed divisors absorb the constants in the horizontal combinations. Original and newly added coordinates have bounded increments when introduced and can subsequently only contract while retained. The initial costs of the two phases have increments of absolute value at most two. For the current joint vectors $v_{xj}$ we therefore have
\begin{equation}\label{eq:diameter}
  \sum_{j:\,\sigma'(j)\notin Y_j}\max_{x,z\in Y_j}
            \norm{v_{xj}-v_{zj}}_\infty
      = O_m\left(BL\sum_{l=2}^m M_l/M_{l+1}\right)=O_m(BL^{1-A}).
\end{equation}

For any previously recorded row, the loss of the current surrogate assignment from the current product maximum, measured in units of its tolerance, is $O(B)$. Indeed, regular options are charged their recorded scores. At an exceptional job with $|Y_j|=l\ge2$, the surrogate uses the base option, which survived the trimmed test for this record and therefore has trimmed score at most $M_l$. Thus each such job contributes at most $M_l$ in units of the tolerance, measured in the recorded coordinates, and~\eqref{eq:exceptional} bounds the total by $O(BL\sum_l M_l/M_{l+1})=o(B)$. Singletons contribute zero. Comparing two surrogate assignments to the jobwise maxima bounds the sum of absolute differences of their contributions by $O(B)$ on an axis formed from such rows.
For each newly added integer coordinate we prove the corresponding bound when we introduce it. Every subsequent change of a surrogate option costs at most one on that coordinate. We allow $O(BL^3)$ for the resulting sum on each nonoriginal coordinate. The same estimate holds for the initial nonnegative cost whenever the admitted actual assignments have cost $O(BL^3)$, since changing their exceptional options contributes at most another $O(BL^3)$.

\Needspace{10\baselineskip}
\subsection{Invariants of the recursion}\label{sec:invariants}

We prove five properties together by induction along a path. The preserved assignments are those defined in Section~\ref{sec:surrogates}.
\begin{enumerate}[label=\textup{(I\arabic*)},ref=\textup{(I\arabic*)}]
\item\label{inv:path} \emph{Path bounds.} A path has $O(L)$ score records and $O(BL^3)$ explicit fixings, and every preserved assignment satisfies~\eqref{eq:exceptional} and~\eqref{eq:diameter}.
\item\label{inv:window} \emph{Windows.} The surrogate of $\sigma^\star$ satisfies~\eqref{eq:dictwin} in the dictionary, and the entries of each class of the sample table satisfy~\eqref{eq:invariants}.
\item\label{inv:dim} \emph{Dimension.} $k\le k_*$, $W\le p^{d+1}$ and $(C_kR)^k\le p$, as in~\eqref{eq:gentrigger}.
\item\label{inv:rho} \emph{Cost scale.} While the cost is independent, $\rho\ge p^{-(D_0+d+4)}$ with $D_0$ as in Section~\ref{sec:weight}.
\item\label{inv:guard} \emph{Exchange restrictions.} No exchange restriction removes a regular option used by a preserved assignment.
\end{enumerate}

\smallhead{The induction}
First apply the induction to the dictionary, using the preferred machines chosen in Section~\ref{sec:detguard}. After completing the dictionary, use the induction separately for each pruning call, with its sample satisfying~\eqref{eq:detcolsample}. All five invariants hold at the root. Consider one step of a path, either a main restriction (Section~\ref{sec:restrictions}) or an exchange restriction (Section~\ref{sec:exchange}), and assume the invariants at its parent.
\begin{itemize}
\item For \ref{inv:guard}, the witness construction for Lemma~\ref{lem:guard} uses the incoming bounds~\ref{inv:path}, the score bounds~\eqref{eq:scoretotal} for earlier records and the validity of earlier exchanges.
\item For \ref{inv:path}, by~\ref{inv:guard} at this step, every new exceptional job is caused by a score test or an explicit fixing, so the argument of Section~\ref{sec:exceptional} applies. The bounds on records and fixings are proved in Section~\ref{sec:weight} under provisional caps that are never reached.
\item \ref{inv:window} holds at the child by the update rules in Section~\ref{sec:classes} for the dictionary and by Section~\ref{sec:prune} for the table. Both use~\ref{inv:path}.
\item \ref{inv:dim} and~\ref{inv:rho} hold at the child by Section~\ref{sec:weight}, again under the provisional caps.
\end{itemize}

\subsection{Witnesses from preferred machines}\label{sec:witness}

Lemma~\ref{lem:guard} relies on the existence of witnesses. We state here what the later sections need and give the idea. Section~\ref{sec:detguard} contains the construction and the proof, which also use the dictionary and the compact representation of admissible sets.

Call the preferred machine $f_j$ of a real job its \emph{color}. An \emph{original box} is a box in the processing times and permanent index, working separately for each eligibility set. In the dictionary, we choose the colors so that every selected list for a finite threshold contains more jobs of each color than there can be exceptional jobs. Some selected job of color $y$ is then regular, and it is a witness for destination $y$.

In the sample table we need the sample to preserve the counts of the colors. Write $A_c$ for the set of jobs of color $c$ in an original box $A$ that is a product of dyadic intervals in rank coordinates. We require that for each endpoint $S$, some common fraction $\lambda_S\in[0,1]$ and each such restricted box $A_c$,
\begin{equation}\label{eq:detcolsample}
 \tfrac12\lambda_S|A_c|-D_s\le |S\cap A_c|
                       \le 2\lambda_S|A_c|+D_s,\qquad D_s\le B^{3/2},
\end{equation}
where $B=\lceil p^{b_1}\rceil$ is the sample scale.
We establish this estimate for random prefixes in Section~\ref{sec:randomprefix} and for the deterministic samples in Section~\ref{sec:stages}.

\begin{lemma}[Witnesses for sample groups]\label{lem:detsampleguard}
Suppose a sample satisfies~\eqref{eq:detcolsample}. Fix a table entry passing the exchange and distance tests. At every first-phase exchange pass along its pruning path, for each group $G$ and each finite threshold $(c_{Gy},t_{Gy})$, the entry has a witness as defined in Section~\ref{sec:exchange}.
\end{lemma}

The proof is by contradiction. If a threshold had no witness, we could find two large populations of sampled jobs with similar counts on every original box, the first assigned to a machine $i\in S_G$ and the second to a machine $x\notin S_G$. The jobs of the first population that belong to $G$ no longer admit $x$. Earlier exchange restrictions can remove $x$ only on boxes that contain no job of the second population, and by the similar counts such boxes contain few jobs of the first. A score test cannot separate the two options either, since the difference of their scores is the same on both populations and each actual choice has a small score. Most jobs of the first population must therefore still admit $x$, a contradiction.

\section{Geometric structure of feasible assignments}

Suppose two assignments of the same jobs give different loads on the first $d$ machines. We can discard the second assignment if we can change the first to match those loads at strictly smaller cost. We call such a reassignment a \emph{transfer}. A fractional transfer may split a job between machines. How can we enforce integrality without losing the cost improvement?

We set aside jobs to correct rounding errors (Section~\ref{sec:switches}), then study the fractional solutions at fixed loads and bounded cost (Section~\ref{sec:transfer}). At a sufficiently deep point, a wide slice in the lifted coordinates allows an integral correction, while a narrow direction gives a new integer coordinate for the recursion.

\subsection{Short sums of switches between machines}\label{sec:switches}

Our use of short sums, disjoint reserves, and tests on fibers follows the approach to multi-choice integer programming in~\cite[Sections~3--5]{mcip}. Here each switch specifies a pair of machines, and all pairs must use a common system of load coordinates.

We first study sums of switch vectors for one pair of options. For a symmetric set $A_0$ containing zero, write $tA_0$ for the set of sums of at most $t$ elements of $A_0$, with repetitions allowed. Sumsets allow repetition, but an assignment can switch each job at most once, so Lemma~\ref{lem:core} supplies disjoint sets of jobs to realize the corrections we need. Appendix~\ref{app:arith} gives the implementation and running time.

\subsubsection{Lattice coordinates and short relations}

We will enclose the possible corrections in a box whose sides follow a lattice basis. The following consequence of lattice basis reduction controls the number of lattice points in the box. All constants in this section may depend on the fixed dimension and on the parameters in \eqref{eq:scales}.

\begin{lemma}[A box in lattice coordinates]\label{lem:box}
Let $\Lambda$ be a lattice of rank $q$ in its real span, and let $C$ be an origin-symmetric convex body in this span such that $C\cap\Lambda$ spans the space. There are a lattice basis $v_1,\ldots,v_q$ and integers $n_i\ge 1$ such that
\[
 C\subseteq Q=\left\{\sum_{i=1}^q t_i v_i: |t_i|\le n_i\right\}
 \subseteq O_q(1)C,\qquad
 |Q\cap\Lambda|=O_q\bigl(\vol(C)/\det\Lambda\bigr).
\]
For a rational parallelepiped or the convex hull of a list of rational vectors and their negatives, the box can be computed in time linear in the input list length up to factors polynomial in the bit length and logarithmic in the list length, for fixed $q$.
\end{lemma}
\begin{proof}
Apply an invertible linear map under which $C$ contains the unit crosspolytope and lies in $[-2,2]^q$. For existence, take a tuple of vectors in $C$ of maximum absolute determinant as the coordinate basis. For a parallelepiped, map it to the unit cube. For a list of signed vectors, start from any independent tuple. If a vector has a coordinate of absolute value greater than two, replace the corresponding basis vector by it. Each replacement more than doubles the absolute determinant, so the number of scans is polynomial in the bit length.

Write $\Lambda$ for the transformed lattice. By lattice basis reduction~\cite{lll}, we can find a basis satisfying
\[
 \prod_i\norm{v_i}_2\le 2^{q(q-1)/4}\det\Lambda.
\]
The cofactor formula implies $\norm{v_i}_2\norm{v_i^*}_2=O_q(1)$ for its dual basis. Set $n_i=\lceil\max_{x\in C}|v_i^*x|\rceil$. The maximum is at least one since $C\cap\Lambda$ spans the space. Thus $n_i\norm{v_i}_2=O_q(1)$, and the two inclusions follow from the inner and outer bounds on $C$. Finally, $\prod_i(2n_i+1)=O_q(\vol(Q)/\det\Lambda)$. Transforming back proves the lemma.
\end{proof}

The recursion may add load coordinates. We construct a space from which we can recover the current increments using just the short relations that every coordinate change preserves.

For each pair $e$ of options, let $A_e$ consist of zero and both signs of every integer switch vector available for $e$ at the current node. A switch affects at most two original horizontal loads, each by at most $p$. Hence
\begin{equation}\label{eq:me}
 m_e=|sA_e|\le (1+2sp)^2 .
\end{equation}
We impose all relations needed to compare two $s$-term sums. Introduce a rational vector space with formal generators indexed by $b\in A_e$. Identify the generator of zero with zero, identify opposite generators with negatives of one another, and quotient out all relations $\sum_{\ell=1}^{t} b_\ell=0$ with $t\le 2s$. Write $u_b$ for the image of $b$ in this quotient. Let $\Lambda_e$ be the lattice generated by these images, $r_e$ its rank, and $C_e=\conv\{u_b:b\in A_e\}$.

The map $u_b\mapsto b$ extends linearly. It is bijective on the two sets of $s$-sums, since equality of two original sums gives a relation of length at most $2s$. In particular, $\binom{s+r_e}{r_e}\le m_e$ by considering sums of independent generators. As $s=\lceil p^{\alpha_0}\rceil$, the rank is bounded in terms of $\alpha_0$.

\begin{lemma}[Growth and lattice index of lifted sums]\label{lem:switches}
Let $D_t$ be the $t$-fold sumset of a symmetric subset of the lifted vectors containing zero, or of its image under a group homomorphism. For $t\ge\lfloor\sqrt{s}\rfloor$ we have $|D_{2t}|\le C|D_t|$. In coordinates given by a tuple of lifted vectors of maximum absolute determinant,
\[
 C_e\subseteq[-1,1]^{r_e},\qquad
 [\Lambda_e:\Z^{r_e}]\le C\,m_e/s^{r_e}.
\]
The determinant-doubling procedure in Lemma~\ref{lem:box} gives $C_e\subseteq[-2,2]^{r_e}$ and the same index bound.
\end{lemma}
\begin{proof}
By \eqref{eq:me} and $p\le s^{1/\alpha_0}$, $|D_s|$ is polynomial in $s$, with an exponent depending on $\alpha_0$; this is why the constant $C$ depends on the parameters in~\eqref{eq:scales}. Taking the product of the ratios $|D_{4j}|/|D_j|$ for powers of four $j\le s^{1/3}$ shows that some such $j$ satisfies $|D_{4j}|\le C_0|D_j|$. Choose a maximal family of disjoint translates $x+D_j$, $x\in T\subseteq D_{3j}$. All are contained in $D_{4j}$, so $|T|\le C_0$. Maximality and symmetry give $D_{3j}\subseteq T+D_{2j}$ and, by induction,
\[
 D_{qj}\subseteq(q-2)T+D_{2j}\qquad(q\ge2).
\]
Take $q=\lceil 2t/j\rceil$. Round each multiplicity of an element of $T$ down to a multiple of $\lfloor t/(8j|T|)\rfloor$. Since $t/j$ tends to infinity, there are only a bounded number of rounded sums. The discarded terms and $D_{2j}$ together use at most $3t/8+2j\le t$ summands for large $s$. This covers $D_{2t}$ by a bounded number of translates of $D_t$.

We first show that sums of at most $s$ generators reach a constant fraction of the cosets. Pass to the quotient of $\Lambda_e$ by the lattice generated by an independent tuple of $r_e$ lifted vectors. Let $I_0$ be its order and let $D_t$ now denote the sumsets of the images of all generators in this quotient.

For every nontrivial character $\chi$, some generator has principal argument, measured in turns, of absolute value at least $1/(2s)$. Otherwise the arguments sum to an integer of absolute value less than one on every defining relation. They would extend to a real linear functional vanishing on the entire tuple, contradicting nontriviality. Thus there is $x\in D_s$ with $|\chi(x)-1|\ge1$, obtained by taking at most $s$ copies of one generator.

Fix a sufficiently small constant $\lambda>0$. The doubling bound implies polynomial growth in $l$ of $|D_{ls}|/|D_s|$. Consequently, some bounded positive integer $l$ satisfies $|D_{(l+1)s}|\le(1+\lambda)|D_{ls}|$. For $D=D_{ls}$, translation by the element $x$ above changes at most $2\lambda |D|$ elements in symmetric difference. Hence $|\widehat{1_D}(\chi)|\le2\lambda|D|$ for each nontrivial character. Cauchy--Schwarz applied to the representations of elements of $D+D$, followed by character orthogonality and Parseval's identity, yields
\[
 |D|^3/C\le I_0^{-1}\sum_\chi|\widehat{1_D}(\chi)|^4
 \le |D|^4/I_0+4\lambda^2|D|^3 .
\]
The constant $C$ is independent of $l$. Taking $4\lambda^2<1/(2C)$ gives $I_0=O(|D|)=O(|D_s|)$.

For each residue in $D_s$, choose a representative using at most $s$ lifted vectors and add all sums of at most $s$ tuple elements. Each residue yields at least $\binom{s+r_e}{r_e}$ distinct sums. The sets for different residues are disjoint, and their union lies in the lifted $2s$-fold sumset of size $O(m_e)$. This proves the index estimate, including the trivial quotient and rank-zero cases. The coordinate bounds follow from the determinant change under a single replacement.
\end{proof}

We test the effect of deleting jobs by comparing short sumset sizes. Fix a sufficiently large exponent $G$ and set $Z=L^G$. After deleting some jobs, denote the remaining switch sets by $A'_e$, retaining zero and both signs. We use the test
\begin{equation}\label{eq:size}
 |sA'_e|\ge m_e/Z\qquad\text{for every }e.
\end{equation}
Passing this test has two consequences, both in the original lifted coordinates of the node.

\begin{lemma}[Robustness of the size test]\label{lem:sizetest}
Suppose the remaining switch sets satisfy~\eqref{eq:size}. Then for every pair $e$:
\begin{enumerate}
\item for every row $w$ and a fixed $c>0$, $\max_{b\in A'_e}|w u_b|\ge c\,h_{C_e}(w)/Z$; in particular the surviving vectors span the lifted space;
\item the surviving vectors generate a sublattice of index $O(Z)$ in $\Lambda_e$.
\end{enumerate}
\end{lemma}
\begin{proof}
For the first assertion, suppose the bound fails. Translate the surviving lifted $s$-sums by multiples of a vector attaining $h_{C_e}(w)$, using $0$ through $s$ copies in steps of $\lfloor2sc/Z\rfloor+1$. Their projections on $w$ are disjoint. All translates lie in the original lifted $2s$-fold sumset, contradicting Lemma~\ref{lem:switches} and \eqref{eq:size} when $c$ is small enough. In particular the surviving vectors span the original space.

For the second assertion, work in the tuple coordinates of Lemma~\ref{lem:switches}. Rounding in independent surviving vectors bounds the covering radius of this sublattice by a constant. The number of its points in an $O(s)$ cube is therefore at most $C s^{r_e}$ divided by its determinant. This number is at least $m_e/Z$ by \eqref{eq:size}, whereas $\det\Lambda_e\ge s^{r_e}/(C m_e)$ by Lemma~\ref{lem:switches}.
\end{proof}

\subsubsection{A common space for all machine pairs}

We keep the lifts for different pairs in separate summands. Let $\Lambda=\bigoplus_e\Lambda_e$, $\nu=\sum_e r_e$, and $\cR=\prod_e C_e$. The short-relation property of the horizontal coordinates gives a linear map $F$ from the lifted space to the current horizontal space. For a job $j$, let $\mathsf U_{xj}$ be the lift of the switch from its base option to $x$, taking zero at the base. Write $u_{j,x\to y}$ for the oriented lift of the switch from $x$ to $y$ in the corresponding pair summand, with $u_{j,x\to x}=0$.

A direct move to $y$ and a move via $x$ can have different lifts. We allow both by introducing the expanded options
\begin{equation}\label{eq:expand}
 \mathsf U_{xj}+u_{j,x\to y}\qquad(x,y\in Y_j),
 \qquad\text{representing assignment to }y.
\end{equation}
The option $x=y$ is called direct. Subtract the base contributions from all horizontal coordinates and costs. Every expanded option representing $y$ projects under $F$ to the horizontal contribution of $y$ and receives its actual cost, which need not be linear in the lift. Thus expansion preserves the joint convex hull of horizontal coordinates and cost. To isolate the switch from $x$ to $y$, subtract the direct option for $x$ from the expanded option via $x$ for $y$. This realizes every available switch as a difference. Conversely, each difference is a sum of at most four lifted switch vectors. In particular $F\Lambda=\Gamma$: every lifted switch vector $u_b$ lies in $\Lambda$ and is mapped by $F$ to the corresponding horizontal change, and these changes generate $\Gamma$. No relation between different pair summands is needed.

\subsubsection{Disjoint sets of jobs for correcting rounding errors}

Unless removing a small set of jobs reduces a short sumset substantially, we can select two kinds of disjoint job sets. The \emph{reserves} correct integer errors after rounding. The \emph{tuples} let us vary a fractional solution in every lifted direction before rounding. Both depend only on the regular options.

The construction of reserves uses the following additive lemma, which does not involve scheduling.

\Needspace{7\baselineskip}
\begin{lemma}[Filling a box]\label{lem:fillbox}
Fix $0<\rho_*\le1$ and a positive integer $r'$. Put $H=\lceil8/\rho_*\rceil$ and $D_*=H^{r'}$. For integers $n_\ell\ge H^2$ let $Q_0=\prod_{\ell=1}^{r'}\{-n_\ell,\ldots,n_\ell\}\subseteq\Z^{r'}$.
Let $\mathcal T_1,\mathcal T_2,\ldots$ be subsets of $Q_0$, each containing zero, generating $\Z^{r'}$ and of size at least $\rho_*|Q_0|$. Then for some $N_b$ polynomial in $H$, $D_*$ and $\log(2\max_\ell n_\ell)$, the sumset $\mathcal T_1+\cdots+\mathcal T_{N_b}$ contains a translate of $Q_0$. A representation of any point of this translate can be traced back through the construction.
\end{lemma}
\begin{proof}
We first build a long arithmetic progression along each axis, using fresh sets each time, and then fill the residue classes missing from their product. We choose zero from any unused set.

Fix a coordinate $\ell$ and write $M=2n_\ell+1$. By averaging, each fresh set has a line parallel to this axis containing $t\ge\rho_* M$ of its points. Since $n_\ell\ge H^2$, we have $t\ge2$. Some consecutive pair has positive gap at most $(M-1)/(t-1)\le 2/\rho_*\le H$. Among $H^2$ fresh sets we can therefore choose $H$ pairs with a common gap $v_\ell$. Choosing one point from each pair gives a translate of an arithmetic progression of step $v_\ell$ and span $T=Hv_\ell\le H^2\le n_\ell$.

While $T<2(D_*+1)n_\ell$, put $X=\min\{T,2n_\ell\}$. On a dense line of a fresh set, partition the $M$ positions into $\lceil M/(X+1)\rceil\le 2M/(X+1)$ consecutive intervals of at most $X+1$ positions each. One interval contains at least $\rho_*(X+1)/2$ points of the set. In its largest residue class modulo $v_\ell$, the two extreme points have gap at most $X$ and at least
\[
       \rho_*X/2-v_\ell\ge\rho_*X/4,
\]
because $X\ge Hv_\ell$ and $\rho_* H\ge8$. The gap is a multiple of $v_\ell$ and at most $T$, so adding this pair extends the progression without gaps. Its span grows by a factor of at least $1+\rho_*/4$ until it reaches $2n_\ell$, and by at least $\rho_*n_\ell/2$ per step thereafter. This uses $O(H^2+H\log(2n_\ell)+HD_*)$ sets per axis.

Combine the progressions and use $D_*$ additional sets to realize all residue vectors modulo the coordinate steps $v_\ell$. The quotient group has order at most $D_*$. As long as the attainable set of residues is proper, adding another set strictly enlarges it, since the set contains zero and generates the group. Each resulting shift is bounded in coordinate $\ell$ by $D_*n_\ell$. The intervals of the shifted progressions thus have a common range containing a translate of $Q_0$. Every point in that translate is obtained by first choosing its residue and then the progression terms.
\end{proof}

\begin{lemma}[Disjoint reserves and tuples]\label{lem:core}
Assume $k>0$. One can find either a set of $O(BL)$ jobs whose removal violates \eqref{eq:size}, or a set $\cC$ of jobs, called the core, with the following properties.
\begin{enumerate}
\item The core contains all but $O(BL)$ jobs and satisfies \eqref{eq:size}.
\item Let $\Lambda_*$ be the direct sum of the lattices generated by the core switches in the original pair coordinates, and put $\Gamma_*=F\Lambda_*$. Then
\begin{equation}\label{eq:index}
 I=[\Gamma:\Gamma_*]\le I_\Lambda=[\Lambda:\Lambda_*]\le L^{G_1},
 \qquad G_1=O_m(G+1).
\end{equation}
\item The core contains $\lceil B/s^2\rceil$ pairwise disjoint sets of jobs, called reserves. Each reserve consists of $sL^{O(1)}$ jobs, each with a designated initial option and a switch. For some $z\in\Lambda_*$ depending on the reserve, the subset sums of these lifted switches contain
\begin{equation}\label{eq:reserve}
 z+\bigl((4\nu+4I_\Lambda+4)\cR\cap\Lambda_*\bigr).
\end{equation}
\item For every pair $e$ of positive rank there are $\lceil B/L\rceil$ tuples of at most $r_e$ jobs admitting that pair. All tuples are mutually disjoint and disjoint from the reserves. In each tuple and for every row $w$ on the pair space, at least one switch vector $u_b$ satisfies $|w u_b|\ge c'h_{C_e}(w)/Z$.
\end{enumerate}
\end{lemma}
\begin{proof}
Start with all jobs as the candidate core. Temporarily remove each job as we select it, so the selected sets are disjoint. After each removal, check \eqref{eq:size}. If it fails, return all jobs removed so far. Otherwise compare the remaining lattice for each pair with the corresponding candidate core lattice. If any lattice has decreased strictly, delete the temporarily removed jobs permanently and restart. Permanent deletions happen only after a passed test, so the candidate core always satisfies~\eqref{eq:size}. Lemma~\ref{lem:sizetest} then bounds the index of each pair lattice by $O(Z)$, so $I_\Lambda\le\prod_eO(Z)=Z^{O_m(1)}$, which gives \eqref{eq:index} since $F$ maps the quotient onto $\Gamma/\Gamma_*$. A strict decrease at least doubles the index, allowing only $O(\log L)$ restarts. One attempt uses
\[
 O(B/L)+(1+B/s^2)sL^{O(1)}=O(B/L)
\]
jobs. Thus at most $O(BL)$ jobs are deleted, even if the last attempt fails. The final core includes the temporarily selected jobs of the successful attempt.

To form a tuple, apply determinant doubling to the currently available vectors of the pair and choose one distinct job per selected vector. Each job offers only one vector up to sign for this pair. The coordinate bound on the tuple and Lemma~\ref{lem:sizetest} give the last assertion. For the reserves, work separately on each pair of positive rank, always using the smaller option as the initial option.

To form a batch of jobs, first choose independent switches and then switches outside the lattice generated so far until they generate the core lattice of this pair. This takes $O(L)$ jobs since the initial index is polynomial by Lemma~\ref{lem:switches} and each extension at least halves it. Let $T_0$ denote the subset sums of the switches chosen for this batch. While $|T_0|<m_e/(4Z)$, the available signed $s$-sums include at least $2|T_0|$ distinct vectors. Summing $|T_0\cap(T_0+x)|$ over those vectors $x$ gives at most $|T_0|^2$. Some translate therefore loses at least half the set. Since translation loss is invariant under sign reversal and subadditive, an available switch increases the number of subset sums by at least $|T_0|/(2s)$. Repeating this step requires $O(sL)$ jobs in total per batch. Its set of subset sums contains zero and generates the core lattice of the pair.

Apply Lemma~\ref{lem:box} to $C_e$ and the core lattice of this pair. Dilate the resulting box by $\lceil C_1sL\rceil$ for a sufficiently large constant $C_1$. In core lattice coordinates the integer points of this box form $Q_0=\prod_\ell\{-n_\ell,\ldots,n_\ell\}$, where $n_\ell\ge s$. The box contains all subset sums of each batch. By Lemma~\ref{lem:switches}, $|Q_0|\le L^{O(1)}m_e$, so each batch attains a fraction at least $\rho_*=L^{-O(1)}$ of the box. The subset sums of each batch contain zero and generate the core lattice.

To apply Lemma~\ref{lem:fillbox}, take $r'=r_e$ and $H=\lceil8/\rho_*\rceil$. Since $s=\lceil p^{\alpha_0}\rceil$ dominates every fixed power of $L$, we have $H^2\le s\le n_\ell$ for every $\ell$ when $p$ is sufficiently large. Also $D_*=H^{r_e}=L^{O(1)}$ because $r_e$ is bounded, and $\log(2n_\ell)=O(L)$. Thus $L^{O(1)}$ batches suffice. By \eqref{eq:index}, the same choice of $s$ ensures that the dilated box contains the required part of $(4\nu+4I_\Lambda+4)C_e$. Combining these constructions on disjoint sets of jobs for all pairs proves \eqref{eq:reserve}.
\end{proof}

The dictionary and the sample table need only the existence of a correction, which certifies that an assignment can be discarded. The algorithm identifies the jobs in the batches but never enumerates the Cartesian product of the pair sumsets.

\subsection{Integral assignments under a cost bound}\label{sec:transfer}

To correct a fractional assignment with a reserve, we need a lift with both the desired projected loads and the right lattice class.

Fix a core from Lemma~\ref{lem:core} with $k>0$. For each expanded option in \eqref{eq:expand}, form the pair $(w,c)$ of its lifted vector and its current cost. Let $\cP$ be the Minkowski sum, over jobs, of the convex hulls of these pairs, with the base contributions subtracted as before. Define
\[
 K=\{(Fw,c+u):(w,c)\in\cP,\ u\ge0\}.
\]
Thus $K$ is the epigraph of the minimum fractional cost as a function of the horizontal coordinates. Each expanded option has the same projected contribution and cost as the direct option it represents. Consequently, $K$ can also be computed from the regular options alone. Its support function is finite precisely in directions $(a,-\xi)$ with $\xi\ge0$.

Set $\delta=L^{-K_0}$ for a sufficiently large constant $K_0$. We call a rational point $v=(v_x,v_c)$ \emph{deep} if
\begin{equation}\label{eq:deep}
 v+\delta B\cube\subseteq K.
\end{equation}
At such a point we hold the projected loads fixed and ask how much freedom remains in the lift. This gives the slice
\begin{equation}\label{eq:slice}
 S_v=\{w:Fw=v_x,\ (w,c)\in\cP\text{ for some }c\le v_c\}.
\end{equation}
Here the \emph{fiber} $F^{-1}(v_x)$ is the affine space of all lifts of $v_x$. The slice has full relative dimension in $F^{-1}(v_x)$. Indeed, by \eqref{eq:expand}, the projection of $\cP$ onto the lifted space has full dimension. Since $v_x$ is interior to the horizontal projection, there is an interior lift above $v_x$, obtained by interpolating an interior point with a lift on the opposite side of $v_x$. Take a sufficiently small positive fraction of this interior lift in a convex combination with a lift of cost at most $v_c-\delta B$. The result is interior in the fiber and satisfies the cost constraint strictly. This also covers the case in which the lifted vector determines the cost.

Let $\gamma=L^{-C_\gamma}$, where $C_\gamma$ is chosen sufficiently large after $G,A,K_0$ and the dimension bounds. The following lemma determines whether the slice allows an integral correction or supplies an additional coordinate for the algorithm.

\begin{lemma}[Width of a fractional slice]\label{lem:slice}
At a deep rational point $v$ whose coordinates have bit length polynomial in $L$, one can obtain one of the following two outcomes.
\begin{enumerate}
\item In the \emph{wide} case, every translate of $\gamma S_v$ in a parallel fiber intersects every translate of $\Lambda_*\cap\ker F$ in that fiber.
\item In the \emph{narrow} case, a row $\psi$ integral on $\Lambda$ and nonzero on $\ker F$ has range at most $L^{O(1)}$ on $S_v$.
\end{enumerate}
The computation requires a polylogarithmic number of fixed-dimensional rational optimizations and lattice operations on data of polylogarithmic bit length.
\end{lemma}
\begin{proof}
The wide case holds if the fiber has dimension zero. Otherwise let $b'$ be its dimension. Choose $b'+1$ affinely independent vertices of $S_v$ by linear optimization, testing rows annihilating the span already obtained and using successive coordinate objectives to select vertices. Take the first vertex as origin and the edges to the others as a basis. If some coordinate exceeds two in absolute value anywhere on $S_v$, replace the corresponding vertex by an extremizing vertex. Each replacement more than doubles the simplex volume, so the number of replacements is polynomial in the vertex bit length. In the resulting coordinates, $S_v$ lies in $[-2,2]^{b'}$ and contains the standard simplex, hence a cube of radius $1/(b'(b'+1))$ about the barycenter.

Reduce a basis of the transformed lattice $\Lambda_*\cap\ker F$. If all basis vectors have length at most $\gamma/(b'^2(b'+1))$, rounding basis coefficients at the center of the scaled cube proves the wide case for every translate. Otherwise the dual row corresponding to a longer basis vector has norm $O_{b'}(1/\gamma)$ by the determinant bound in Lemma~\ref{lem:box}. Its width on the slice is of the same order or smaller. Transform this row back and extend it integrally to $\Lambda_*$, which is possible because the kernel sublattice is saturated. The extension agrees on all differences of points of the fiber. Multiplication by $I_\Lambda$ makes the row integral on $\Lambda$ and preserves the polylogarithmic bound by \eqref{eq:index}. Appendix~\ref{app:oracles} gives the bit bounds and optimization oracles.
\end{proof}

The tuples in Lemma~\ref{lem:core} let us vary the lift while spending only a small part of the margin $\delta B$. In the narrow case this variation controls the error in a new coordinate. In the wide case it absorbs the effect of fixing some jobs in advance. Put
\[
 h_t=\left\lfloor\frac{\delta B}{100(\nu+1)R}\right\rfloor .
\]

\begin{lemma}[Variation along disjoint switches]\label{lem:variation}
For each pair of positive rank, one can select $h_t$ tuples from Lemma~\ref{lem:core} that avoid all exceptional jobs with more than one regular option. For every selected job take the segment between two expanded options differing by its indicated switch, and fix the midpoint of each segment. Then:
\begin{enumerate}
\item the projected support in any admissible direction of $1$-norm one changes by at most $\nu h_tR$;
\item if $y$ is the lift of a fractional assignment with these midpoints, varying the selected options along the segments yields all lifts in $y+(c_1 h_t/Z)\cR$ for a fixed $c_1>0$, with cost variation at most $\nu h_tR$.
\end{enumerate}
\end{lemma}
\begin{proof}
The tuples can avoid the exceptional jobs since $h_t=o(B/L)$ and \eqref{eq:exceptional} excludes only $o(B/s^2)$ tuples. The first assertion follows from the bound $R$ on each coordinate change and the use of at most $\nu h_t$ jobs. For the second, the sum of the centered segments for each pair has support at least $c'h_t/(2Z)$ times that of $C_e$ in every direction by the last property in Lemma~\ref{lem:core}, and the sets of jobs used for different pairs are disjoint.
\end{proof}

\subsubsection{The narrow case}\label{sec:narrow}

The row $\psi$ must give the same integer value to every lift of a given option. We prove this and the preservation of short relations by finding a horizontal row $\lambda$ such that $\psi$ differs from $\lambda F$ by $o(1/s)$ on each switch.

\begin{lemma}[A new integer coordinate]\label{lem:narrow}
In the narrow case of Lemma~\ref{lem:slice}, let $1\le\kappa_{\rm w}\le L^{O(1)}$ bound the width of $S_v$ in direction $\psi$. There are a horizontal row $\lambda$, numbers $\xi,\xi'\ge0$ and affine functions $f,g_0$ satisfying~\eqref{eq:supports} and~\eqref{eq:residual} below, with the following properties.
\begin{enumerate}
\item $\psi$ induces an integer coordinate $Z'$ on the regular options. Its increments are the nearest integers to $\lambda$ applied to the corresponding horizontal changes, depend only on the pair and the switch vector, and preserve every signed relation of length at most $2s$. Appending $Z'$ increases the horizontal rank by one.
\item For any family of surrogate assignments satisfying~\eqref{eq:familyslope} whose sums of absolute cost differences are $O(BL^3)$, a sufficiently large $C_*$ in~\eqref{eq:newaxis} makes every increment of the normalized coordinate at most one in absolute value and the sum of absolute differences between any two members at most $B/20$.
\item The oscillation of $f$ on the options of any single job is at most $s^2L^{O(1)}/B$.
\end{enumerate}
\end{lemma}
\begin{proof}
Applying linear programming duality to the minimum and maximum of $\psi w$ on \eqref{eq:slice} gives
\[
 \lambda Fw-\xi c+\beta\le \psi w\le\lambda'Fw+\xi'c+\beta',
 \qquad \xi,\xi'\ge0,\quad (w,c)\in\cP.
\]
At $(v_x,v_c)$ the two affine bounds equal the respective extrema. The resulting functions $f$ and $g_0$ satisfy the following bounds.
\begin{equation}\label{eq:supports}
\begin{aligned}
 f(w,c)&=\psi w-\lambda Fw+\xi c,\\
 g_0(x,c)&=(\lambda'-\lambda)x+(\xi+\xi')c+\beta'-\beta,\\
 0&\le f(w,c)-\beta\le g_0(Fw,c),\\
 0&\le g_0(v)\le\kappa_{\rm w},\qquad
 \norm{\lambda'-\lambda}_1+\xi+\xi'\le\kappa_{\rm w}/(\delta B).
\end{aligned}
\end{equation}
For the last inequality, use nonnegativity of $g_0$ on $K$ and minimize it over the cube in \eqref{eq:deep}.

Fix the midpoints of Lemma~\ref{lem:variation}. By its support bound and \eqref{eq:deep}, there is a fractional solution with these midpoints above $v_x$ of cost at most $v_c-\delta B/2$. Varying the selected jobs gives the entire translate of $(c_1h_t/Z)\cR$, with $Fw$ within $\delta B$ of $v_x$ and $c\le v_c+\delta B$. Since $g_0$ is nondecreasing in cost, \eqref{eq:supports} implies $0\le f(w,c)-\beta\le 2\kappa_{\rm w}$ throughout these realizations. Their costs differ by at most $\nu h_tR$. Thus subtracting $\xi c$ increases the oscillation by at most $O(\kappa_{\rm w})$, and
\begin{equation}\label{eq:residual}
 h_{\cR}(\psi-\lambda F)
 \le O(\kappa_{\rm w} Z/h_t)\le s^2 L^{O(1)}/B=o(1/s).
\end{equation}

Every lifted switch vector belongs to $\cR$. Two expanded options representing the same assignment to a job have the same $\psi$-value. Indeed, their difference projects to zero, is a sum of at most four lifted switch vectors, and has integral $\psi$-value of magnitude less than one by \eqref{eq:residual}. We therefore obtain an integer coordinate $Z'$ on the regular options. Its increments are the nearest integers to $\lambda$ applied to the corresponding horizontal changes, and depend only on the pair and the switch vector. Every signed relation of length at most $2s$ is preserved, since the sum of the rounding errors has magnitude less than one and is integral on such a relation. The new coordinate increases the rank by one because the expanded differences span the lifted space and $\psi$ is nonzero on $\ker F$.

Consider any family of surrogate assignments with joint coordinate vectors $A_i$ satisfying
\begin{equation}\label{eq:familyslope}
 g_0(A_i)\le L^{O(1)} .
\end{equation}
For any two members the sum of absolute differences of their individual contributions to $f$ is at most $L^{O(1)}$. To see this, compare each member to the sum of the jobwise minima of $f$, which is at least $\beta$ by \eqref{eq:supports}. The same bound holds for $Z'-\lambda X$, since $\xi\le\kappa_{\rm w}/(\delta B)$ and the sum of absolute cost differences in our applications is $O(BL^3)$. Choosing $C_*$ in \eqref{eq:newaxis} sufficiently large bounds each increment in the normalized coordinate by one and the sum of absolute differences by $B/20$. Finally, the oscillation of $f$ on the options of any single job is at most $s^2L^{O(1)}/B$ by \eqref{eq:residual} and the bound on $\xi R$.
\end{proof}
Section~\ref{sec:lines} uses the last estimate to recover $Z'$ exactly.

\subsubsection{The wide case}

Let $w_0$ be the direct lift of a surrogate assignment. At each exceptional job, prescribe its direct option so that we can restore the actual choice after the transfer. Consider a target $\tau=(\tau_x,\tau_c)$ satisfying
\begin{equation}\label{eq:tau}
 \tau_x-Fw_0\in\Gamma_*,\qquad
 t=\frac{\tau-\gamma v}{1-\gamma},\qquad
 t+(\delta B/2)\cube\subseteq K ,
\end{equation}
where $K$ is formed before imposing the prescribed options. The point $t$ is chosen so that $\tau=\gamma v+(1-\gamma)t$. We will use the slice at $v$ to reach the required lattice class and the margin at $t$ to pay for rounding.

\begin{lemma}[Integral transfer in the wide case]\label{lem:wide}
Assume \eqref{eq:exceptional} and \eqref{eq:diameter}, and let the exceptional jobs be prescribed as above. In the wide case, under \eqref{eq:tau}, there is a regular assignment respecting the prescribed options with horizontal coordinate vector $\tau_x$ and cost less than $\tau_c$.
\end{lemma}
\begin{proof}
By \eqref{eq:exceptional}, at least one reserve of Lemma~\ref{lem:core} avoids all exceptional jobs with multiple regular options. Fix the prescribed options and the initial options of this reserve. Translate the lifted coordinate by the vector $z$ of \eqref{eq:reserve} without changing the cost, and denote the resulting convex set by $J'$. Its projected epigraph contains $t+(\delta B/3)\cube$. Indeed, the support in any admissible direction of $1$-norm one changes by at most
\[
 O(BL^{1-A})+RsL^{O(1)}=o(\delta B).
\]
The first term follows from \eqref{eq:diameter}. For the second, $z$ itself is attainable by a subset of the reserve switches, by taking the zero lattice point in \eqref{eq:reserve}.

Use the disjoint tuples of Lemma~\ref{lem:variation}, avoiding the exceptional jobs and the reserve, and fix their midpoints. Since $\nu h_tR\le\delta B/100$, the resulting set has a point above $t_x$ of cost at most $t_c-\delta B/5$. If $y$ is its lift, varying the midpoint choices gives
\begin{equation}\label{eq:buffer}
 y+(c_1 h_t/Z)\cR
 \subseteq\{w:(w,c)\in J'\text{ for some }c\le t_c-\delta B/6\}.
\end{equation}

For each $w\in S_v$, start from a fractional solution attaining $w$ at cost at most $v_c$. Imposing the prescribed and initial options and translating by $z$ yields a point of $J'$ with lift $w+e$ and cost at most $v_c+o(\delta B)$. We bound the two errors separately. The cost changes by at most the total diameter in~\eqref{eq:diameter} at the prescribed jobs and by $RsL^{O(1)}$ at the reserve jobs, which is $o(\delta B)$. The lift error satisfies $e\in D_1\cR$ for $D_1=O(B/s^2)$, since only $o(B/s^2)$ exceptional jobs with multiple regular options and $sL^{O(1)}$ reserve jobs are affected, and each change is a convex combination of sums of at most four switch vectors. Since $R/s^2=L^{O(1)}$, we may choose $C_\gamma$ so that $\gamma D_1\le (1-\gamma)c_1h_t/Z$. Interpolating $w+e$ with $y-\gamma e/(1-\gamma)$ from \eqref{eq:buffer} cancels the error. Thus
\begin{equation}\label{eq:mix}
 \gamma S_v+(1-\gamma)y
 \subseteq\left\{w:Fw=\tau_x,\ 
             (w,c)\in J'\text{ for some }c\le\tau_c-\delta B/10\right\}.
\end{equation}
By \eqref{eq:tau}, $w_0+\Lambda_*$ intersects $F^{-1}(\tau_x)$ in a translate of $\Lambda_*\cap\ker F$. The wide case gives a point $w'$ of this translate on the left of \eqref{eq:mix}.

Remove the translation and minimize cost at lifted sum $w'-z$ with the prescribed and initial options fixed. A vertex of the optimal face is also a vertex of the product of the job simplices subject to the lifted equality. At most $\nu$ jobs are fractional, by the dimension bound for the face of this product. Round each to an option in its support.

The rounded assignment may lie in the wrong coset of $\Lambda_*$. Relative to $w_0$, the prescribed jobs have not changed and all reserve changes lie in $\Lambda_*$. The residue of the rounded assignment relative to $w_0$ in $\Lambda/\Lambda_*$ is therefore a sum of differences on free jobs. A sublist of at most $I_\Lambda-1$ differences realizes this residue. Indeed, whenever at least $I_\Lambda$ remain, two of the first $I_\Lambda+1$ partial sums coincide modulo $\Lambda_*$, and we can remove the intervening segment.

Restore the jobs of this sublist to their source options. The discrepancy from the desired lift $w'-z$ now belongs to $\Lambda_*$ and lies in $(4\nu+4I_\Lambda)\cR$. By \eqref{eq:reserve} the reserve can supply $z$ plus this discrepancy, giving lift $w'$. The cost increase over the fractional minimum is at most
\[
 (\nu+I_\Lambda+sL^{O(1)})R=o(\delta B).
\]
The projected assignment therefore has the required horizontal coordinates and, by \eqref{eq:mix}, cost at most $\tau_c-\delta B/10+o(\delta B)<\tau_c$.
\end{proof}

\section{A covering lemma for the load coordinates}\label{sec:cover}

After testing for transfers, we group the remaining entries. Their horizontal coordinates lie in a bounded region, but their cost keys may be arbitrarily far apart, so a grid in all $k+1$ coordinates could have arbitrarily many occupied cells. We show how to bound the number of groups using only the horizontal dimension. Each group permits a cost or horizontal restriction as in Section~\ref{sec:restrictions}.

An entry $i$ has two vectors. The vector $y_i$ describes its position relative to the supporting rows, while $t_i$ is the key used to compare entries. They coincide for the dictionary. In the sample table they can differ because the geometry uses surrogate assignments.

Within this section ${\Omega}$ denotes a symmetric convex body, $\alpha$ the magnitude of the last component of a supporting row, and $s$ an interpolation parameter. The exponent $J_c$ is the one used in the cost restriction. Fix a horizontal dimension $k\ge1$ and positive integers $a,D_{\rm cov},J_c$. All exponents of $L$ below may depend on these constants and on $k$. Let $\mathcal I$ be a finite nonempty index set with the uniform probability measure. Each $i\in\mathcal I$ has vectors
\[
 y_i=(y_i^x,y_i^c)\in L^a[-1,1]^{k+1},
 \qquad t_i=(t_i^x,t_i^c),\qquad
 \norm{t_i^x}_\infty\le L^a,\quad t_i^c\in\R.
\]
Admissible rows have the form $w=(u,-\alpha)$ with $\alpha\ge0$. A unit row satisfies $\norm{w}_\infty=1$. Let $G_i$ be continuous, nonnegative, positively homogeneous losses on the admissible rows. First, assume there is a common function $H$ such that for every $i$ and every admissible unit row $w$ we have
\begin{equation}\label{eq:cover1}
 |G_i(w)-H(w)+w y_i|\le\eta(1+G_i(w)),\qquad G_i(0,-1)\le L^a.
\end{equation}
Second, assume that for each ordered pair $(i,j)$, including $i=j$, some admissible unit row $w$ satisfies
\begin{equation}\label{eq:cover2}
 G_i(w)\le w(t_j-t_i)+\eta .
\end{equation}
Here $\eta=L^{-C}$ for a sufficiently large constant $C$ chosen after the other exponents.

\begin{lemma}[Projected cover]\label{lem:cover}
A subset of $\mathcal I$ of measure at least a fixed positive constant can be partitioned into at most $L^{(a+2)k+D_{\rm cov}+o(1)}$ classes of the following two types.
\begin{enumerate}
\item A \emph{cost class} has a row $(g,-1)$ such that $\norm{g}_\infty\le L^{O(1)}$ and $G_i(g,-1)\le L^{-J_c}$ for all its members.
\item A \emph{horizontal class} has at most $k$ rows $v$ with associated widths $b_v>0$. Their norms and widths lie between $L^{-O(1)}$ and $L^{O(1)}$. For all members $i,j$ of the class,
\begin{equation}\label{eq:cover3}
\begin{gathered}
 |v(t_i^x-t_j^x)|\le b_v,\qquad |v(y_i^x-y_j^x)|\le b_v
      \qquad\text{for every selected }v,\\
 2^{-k}\vol\bigl(\{x\in[-1,1]^k: |v x|\le b_v\text{ for every selected }v\}\bigr)
      \le C_{k,D_{\rm cov}}L^{6k-D_{\rm cov}}.
\end{gathered}
\end{equation}
\end{enumerate}
Each $(v/b_v,0)$ is a difference of two nonnegative multiples of admissible rows divided by their respective loss tolerances, with coefficients bounded by a dimension-dependent constant. Each of the two losses is at most its tolerance throughout the class.

When each loss is a support function minus a linear form and admits the fixed-dimensional optimization oracle of Appendix~\ref{app:oracles}, the classes can be computed using $L^{O(1)}$ operations per member and $L^{O(1)}$ oracle queries for the entire list.
\end{lemma}

\begin{proof}
We partition the entries at several values of $s$, using the horizontal components of $t_i-sy_i$. At a fixed $s$ we either find one of the two restrictions or leave a cell unclassified. The main difficulty is that many entries might lie in unclassified cells. We use a random walk to show that this cannot happen at every $s$. The algorithm itself only constructs the partitions and compares their sizes.

The proof has four parts. The paragraphs from \emph{Construction} to \emph{Counting classes} build the partition at a fixed $s$ and verify the properties of the classes. The paragraph \emph{Finding a block with comparable supports} is pure convex geometry and uses only~\eqref{eq:cover5}. The paragraphs from \emph{A walk through the bad cells} to \emph{Existence of a partition of positive mass} bound the mass of the unclassified cells. The last paragraph concerns the implementation.

\smallhead{Construction at a fixed value of the parameter}
Let $N_0=\lceil(\log L)^{r_0+2}\rceil$, with $r_0$ fixed below, and set
\[
 s_l=3/4-l/(2N_0)\quad(1\le l\le N_0),\qquad
 \theta=N_0^{-3},\qquad {\beta_w}=\theta/8 .
\]
At time $s=s_l$, put $z_i=t_i-s y_i$. Partition the horizontal vectors $z_i^x$ into unit cubes. For each cell maintain an origin-symmetric convex body ${\Omega}\subseteq\R^k$ such that a translate of ${\Omega}$ contains all $z_i^x$ in the cell. Initially ${\Omega}=[-1,1]^k$. Maintain also a row $g$ and number ${T_g}$ satisfying $G_i(g,-1)\le {T_g}$ throughout the cell. Initially take $g=0$ and ${T_g}=L^a$. With the local parameter $\nu=L^{-J_c-10}$, define the tilted body and its support function by
\[
 \widehat {\Omega}=\{(x,gx+e):x\in {\Omega},\ |e|\le\nu\},
 \qquad H_{\Omega}(w)=h_{\widehat {\Omega}}(w)=h_{\Omega}(u-\alpha g)+\alpha\nu .
\]
The tilt separates the horizontal part $u-\alpha g$ of the row from the contribution of the current cost bound. Search for an admissible unit row such that a fraction at least ${\beta_w}$ of the current cell satisfies
\begin{equation}\label{eq:cover4}
 G_i(w)\le L H_{\Omega}(w).
\end{equation}
The algorithm may return a group satisfying the relaxed inequality with $2L$ in place of $L$. A failed search must certify that every unit row has conditional mass below ${\beta_w}$ in \eqref{eq:cover4}. On failure, mark the remaining cell as bad. On success, remove the group, apply one of the following two refinements to it, and resume the search on the remainder with the previous $g,{T_g},{\Omega}$.

If $\alpha {T_g}>L^3H_{\Omega}(w)$, set
\[
 g'=u/\alpha,\qquad {T_g}'=2L H_{\Omega}(w)/\alpha .
\]
By homogeneity, $G_i(g',-1)\le {T_g}'<2{T_g}/L^2$ on the selected group. If ${T_g}'\le L^{-J_c}$, return this group as a cost class. Otherwise continue with $g',{T_g}'$ in the same horizontal cell. At most $J_c+a+2$ such refinements occur between horizontal cuts. Moreover,
\[
 h_{\Omega}(g'-g)\le H_{\Omega}(w)/\alpha<{T_g}/L^3 .
\]
Every horizontal cut retains ${\Omega}/L$, as shown below. Thus ${\Omega}$ contains $L^{-D_{\rm cov}}[-1,1]^k$ up to horizontal depth $D_{\rm cov}$, and all slopes have norm polynomial in $L$.

In the other case put $v=u-\alpha g$ and ${h_v}=h_{\Omega}(v)$. Since ${T_g}>L^{-J_c}$ and $\nu=L^{-J_c-10}$, the condition $\alpha {T_g}\le L^3H_{\Omega}(w)$ implies
\[
 {h_v}\ge H_{\Omega}(w)/2>0,\qquad G_i(w)\le4L{h_v},\qquad \alpha {T_g}\le2L^3{h_v} .
\]
Apply \eqref{eq:cover1} to $w$ and to the normalization of $w_0=(g,-1)$. Taking differences between two members and using $(v,0)=w-\alpha w_0$ gives
\[
 |v(y_i^x-y_j^x)|\le4L{h_v}+\alpha {T_g}+o({h_v})\le4L^3{h_v}.
\]
The error is $o({h_v})$ by the polynomial bounds on the slopes and the inverse polynomial lower bound on $H_{\Omega}$ established below. Partition the group by intervals of width ${h_v}/L$ in $v z_i^x$. Within any resulting cell, $|v(t_i^x-t_j^x)|\le5L^3{h_v}$. Center the new body
\[
 {\Omega}'=2{\Omega}\cap\{x:|v x|\le {h_v}/L\}
\]
at any horizontal point of that cell, and initialize the slope and cost bound afresh. At horizontal depth $D_{\rm cov}$ return the cell as a horizontal class.

For this cut take $b_v=L^5 {h_v}$. The required representation is
\[
 (v/b_v,0)=\frac{4L{h_v}}{b_v}\,\frac{w}{4L{h_v}}
              -\frac{\alpha {T_g}}{b_v}\,\frac{w_0}{{T_g}}.
\]
The coefficients are at most one for large $L$, and both rows meet their respective loss bounds. This allows the score tests to be applied to the two supporting rows individually.

Each cut retains ${\Omega}/L$ and satisfies $\vol({\Omega}')\le(C_k/L)\vol({\Omega})$. Indeed, the central section perpendicular to $v$ has maximum area by the Brunn--Minkowski inequality~\cite{gardner}. The cones from this section to the two extreme points in direction $v$ lower-bound the old volume by a dimension-dependent constant times the central area times the width. Integrating sections over the new strip gives the claimed bound, including the dilation by two. The unit cube intersected with all strips of widths $L^5{h_v}$ along the path is contained in $L^6{\Omega}_{\rm final}$ by the defining inequalities of the successive bodies. This proves the volume estimate in \eqref{eq:cover3}. Finally, choose a maximum-determinant basis from the normalized cut rows and the cube rows. Its parallelepiped is contained in the $k$-fold dilation of the intersection. Keeping just its selected cuts and all cube bounds preserves the estimate up to a dimension-dependent factor.

\smallhead{Counting classes}
In each search, discard the remainder if its mass falls below a fraction $1/(20(D_{\rm cov}+1)(J_c+a+4))$ of the initial mass of that search. Summing over depths loses at most $1/20$ of the total mass at each time. Each removal takes at least a ${\beta_w}$ fraction of the remainder, so there are $L^{o(1)}$ removals per search. The number of refinements on a path is bounded independently of $L$. Only horizontal cuts subdivide a group into $O(L)$ intervals, since the range of $v z_i^x$ is at most $2{h_v}$. Together with the initial horizontal cubes, this yields at most $L^{(a+2)k+D_{\rm cov}+o(1)}$ classes, including bad cells. In particular, increasing $J_c$ adds no power of $L$ to this count.

\smallhead{Finding a block with comparable supports}
The random walk requires a support bound that holds even for a direction chosen after seeing the block.
There is a fixed $C_1$ such that all tilted bodies in the construction satisfy
\begin{equation}\label{eq:cover5}
 L^{-C_1}[-1,1]^{k+1}\subseteq\widehat {\Omega}\subseteq L^{C_1}[-1,1]^{k+1}.
\end{equation}
Indeed, $L^{-D_{\rm cov}}[-1,1]^k\subseteq {\Omega}\subseteq 2^{D_{\rm cov}}[-1,1]^k$. The inclusions follow from the slope bound and $\nu$, using $|z-gx|\le |z|+\norm{g}_1\norm{x}_\infty$ for the inner cube. In particular ${h_v}\ge L^{-C_1}/2$ at every horizontal cut.

Fix $b_*=\lceil C_2\log L\rceil$. Every sequence of at least $(\log L)^{r_0}$ such bodies contains a consecutive block with the following property. For every unit direction, at least $b_*$ bodies have support at least $L^{-1/3}$ times the maximum support of the block in that direction. To prove this, suppose that the property fails, and remove the fewer than $b_*$ bodies that meet the threshold in a failing direction. Keep the longest consecutive remaining interval, which has at least a $1/(2b_*)$ fraction of the current length while the sequence is sufficiently long. The convex hull of the union is restricted to a central strip, so its volume shrinks by a factor at most $C_kL^{-1/3}$ by the section estimate above. The inclusions \eqref{eq:cover5} allow only a constant number of such contractions. Taking $r_0$ larger than this constant plus two suffices, independently of the fixed value $C_2$.

\smallhead{A walk through the bad cells}
A bad cell has few entries of small loss in any fixed direction. We design a walk for which a long sequence of jumps would force many destinations to have small loss in a common direction.

At each time ignore bad cells of unconditional mass below $L^{-E}$, where $E=(a+2)k+D_{\rm cov}+4$. By the class count their total mass is $o(1)$. Start a walk uniformly on $\mathcal I$ and process times $s_l$ in decreasing order. Within each remaining bad cell order the states by
\[
 z_i^c-g z_i^x
\]
with deterministic tie breaking. If the current state belongs to such a cell, draw a point uniformly in its conditional quantile interval, add an independent uniform offset in $[\theta,2\theta]$ modulo one, and move to the state containing the new quantile. Call this a jump, even if the state stays the same. At every other state leave the walk unchanged. This operation preserves the uniform distribution at each time. With probability $1-o(1)$ no quantile wraps around, since the probability of any wrap is at most $2N_0\theta$.

On a jump from $i$ to $j$ without a wrap, the tilted cost cannot decrease. Thus $e=z_j-z_i$ satisfies
\begin{equation}\label{eq:cover6}
 e^x\in2{\Omega},\qquad e^c\ge g e^x,\qquad
 we\le 2H_{\Omega}(w)\quad(\alpha\ge0).
\end{equation}
For any fixed admissible unit row, conditional on the past just before a jump, the probability that its destination satisfies \eqref{eq:cover4} is at most ${\beta_w}/\theta=1/8$. Indeed, the relevant quantiles have total length less than ${\beta_w}$ and the offset has density $1/\theta$. This probability estimate uses the walk before conditioning on the absence of wraps.

Consider a consecutive block of jumps on a path without wraps, with states $i_0,\ldots,i_l$ and times $s_1>\cdots>s_l$ indexed locally. Apply \eqref{eq:cover2} to the two endpoints, even if they coincide. For the witnessing row use the identity
\[
 t_{i_l}-t_{i_0}=\sum_{j=1}^l e_j-s_1 y_{i_0}
             +\sum_{j=1}^{l-1}(s_j-s_{j+1})y_{i_j}+s_l y_{i_l}.
\]
Substituting \eqref{eq:cover1} cancels the common term $H(w)$. The losses on the left have weights $1-s_1$, the successive time differences, and $s_l$, all at least $1/(2N_0)$. Terms of order $\eta$ times these losses can be absorbed since $N_0\eta=o(1)$. Equations~\eqref{eq:cover5} and \eqref{eq:cover6} now give
\begin{equation}\label{eq:cover7}
 G_{i_j}(w)\le C_kN_0^2\max_{1\le b\le l} H_{{\Omega}_b}(w)
 \qquad(0\le j\le l).
\end{equation}
Only the upper bound on $we$ was used, so this estimate is independent of the spread of $t_i^c$.

The witnessing row may depend on the entire block. To use the conditional probability bound for a fixed row, we replace the witness by a member of a fixed finite list.

Cover each admissible face of the unit cube of rows by closed grid cells of diameter at most $L^{-C_3}$ for $C_3>3C_1+a+20$. Fix one reference member $i_*$ of the entire list. On each cell choose a minimizer of $G_{i_*}$ as its representative. Such a minimizer exists by continuity and compactness. For a row on a shared boundary, use the representative of any incident cell. These rows form a fixed list of size polynomial in $L$. If some $G_i(w)$ satisfies \eqref{eq:cover7} or \eqref{eq:cover4}, \eqref{eq:cover1} bounds the reference loss there by $O(L^{C_1+1}+L^a)$ for large $L$. At the representative it is no larger. Subtracting \eqref{eq:cover1} for the reference member from that for $i$ at both points shows that $G_i$ increases by at most $o(L^{-C_1-2})$, since the linear terms vary by $O_k(L^{a-C_3})$ and $C$ is chosen sufficiently large. The support values change by at most $O_k(L^{C_1-C_3})$. Thus \eqref{eq:cover7} holds at the representative with a larger constant. If a row satisfies \eqref{eq:cover4} for a group, its representative $w$ therefore satisfies $G_i(w)\le (1+o(1))L H_{\Omega}(w)$ for every member $i$ of that group, by \eqref{eq:cover5}.

\smallhead{Existence of a partition of positive mass}
If there are at least $(\log L)^{r_0}$ jumps, take the consecutive block given by the property of tilted bodies. For the representative row obtained from \eqref{eq:cover7}, let $M$ be its maximum support on the block and choose a dyadic threshold in $[L^{-1/3}M/2,L^{-1/3}M]$. At least $b_*$ jumps in this block have support at least the threshold. Each such jump lands at a state satisfying \eqref{eq:cover4}, since $C_kN_0^2 L^{1/3}=o(L)$.

For each fixed interval of times, representative row and dyadic threshold, whether a jump meets the threshold is known before drawing its destination. By successive conditioning, the probability of at least $b_*$ qualifying jumps with the first $b_*$ all landing in \eqref{eq:cover4} is at most $8^{-b_*}$. There are polynomially many triples to consider by \eqref{eq:cover5}. Taking $C_2$ sufficiently large and applying a union bound, including the probability of a wrap, shows that the expected fraction of times at which a jump occurs is $o(1)$. By stationarity this expectation equals the average mass of the remaining bad cells. The ignored bad cells have mass $o(1)$ at each time, and the discarded remainders have mass at most $1/20$. Hence at some time the good classes cover a fixed positive fraction of the list.

\smallhead{Sharing oracle queries across the list}
For each representative $w$, compute and store $G_{i_*}(w)$ once. To test a member $i$ of the current cell, use the estimate
\[
   \widetilde G_i(w)=G_{i_*}(w)+w(y_{i_*}-y_i).
\]
Subtracting the two estimates in \eqref{eq:cover1} gives
\[
   |G_i(w)-\widetilde G_i(w)|\le\eta\bigl(2+G_i(w)+G_{i_*}(w)\bigr).
\]
Since $\norm{y_i}_\infty,\norm{y_{i_*}}_\infty\le L^a$, absorbing the term $\eta G_{i_*}(w)$ gives $G_{i_*}(w)=O_k(G_i(w)+L^a+1)$.
Put $A=L H_{\Omega}(w)$. By \eqref{eq:cover5}, $A\ge L^{1-C_1}$, so for sufficiently large $C$ the error is $o(A+G_i(w))$ uniformly over all members and cells.

For each representative $w$, count the members with $\widetilde G_i(w)\le 3A/2$. If they form at least a ${\beta_w}$ fraction of the current cell, return them as a group.
If some direction satisfies \eqref{eq:cover4} for a ${\beta_w}$ fraction of the cell, its representative satisfies $G_i(w)\le(1+o(1))A$ for all these members, so all of them are counted. Conversely, for every selected member,
\[
   G_i(w)\le \tfrac32 A+o(A+G_i(w)),
   \qquad\text{so}\qquad G_i(w)\le (\tfrac32+o(1))A\le 2A
\]
for large $L$.
Thus a failed search certifies the required mass bound for \eqref{eq:cover4}, and a successful search meets the relaxed bound.

Computing the representatives and their reference losses takes $L^{O(1)}$ oracle queries for the entire list. All subsequent tests and comparisons of partitions take $L^{O(1)}$ arithmetic operations per member.
In Sections~\ref{sec:dict} and~\ref{sec:prune}, the losses within each list share a support function. There we can evaluate every loss exactly by computing the common support value once per representative and subtracting the individual linear terms.
We use exact representatives during the search and round only the rows and tolerances stored for a restriction, as described in Appendix~\ref{app:oracles}.
\end{proof}

\section{A randomized dynamic program for the reduced instance}\label{sec:dp}

How can we extend a partial assignment by a whole batch of jobs using only single-job corrections? First construct a dictionary of complete assignments. Then expose the jobs in a random order. A prediction that is accurate on a prefix is likely to remain accurate when we double the prefix, and the few errors on the new jobs are likely to fall in distinct batches.

After the reduction of Lemma~\ref{lem:reduced}, use the prices of Section~\ref{sec:ties} and proceed as follows.
\begin{enumerate}
\item \emph{Predictions.} Build the dictionary on the reduced instance (Section~\ref{sec:dict}). Choose the preferred machines between the two phases as in Section~\ref{sec:detguard}. Apply the prediction filters and report failure if the dictionary is empty.
\item \emph{Samples.} Draw a uniform permutation of the jobs, independently of the dictionary. Start with all choices for its first job. In each stage reveal the next segment of the permutation in batches (Section~\ref{sec:observe}).
\item \emph{Extension and merging.} Choose one prediction per state at the start of a stage. In each batch try the predicted extension and one change for each possible source slot and destination or dummy type. Check distances and exchanges, then keep one assignment per original horizontal load vector, minimizing the fine cost with the canonical tie rule.
\item \emph{Pruning.} After merging each batch, apply Section~\ref{sec:prune}. A deletion certifies a strict improvement at the same original loads. Each surviving entry continues in just one child of the pruning recursion.
\item \emph{Recovery.} At the full sample inspect the state with horizontal loads $T$. Decode its assignment, remove the dummy jobs and restore the fixed jobs. Verify eligibility and all original horizontal capacities. Report failure if no verified assignment is found.
\end{enumerate}
Section~\ref{sec:weight} bounds the number of states, and Section~\ref{sec:runtime} combines the running times.

\par\medskip\noindent\begin{minipage}{\linewidth}
\smallhead{The node step shared by both recursions}
The dictionary branches on possible locations of the optimum. In the sample table, a single restriction can produce several children because the keys split into cosets of the surviving horizontal lattice (Section~\ref{sec:comparekeys}). Each entry belongs to just one coset.
\begin{enumerate}[label=\textup{(N\arabic*)},ref=\textup{(N\arabic*)}]
\item\label{node:stop} At rank zero, stop. If the cost depends linearly on the horizontal coordinates, change phase or stop (Section~\ref{sec:switchphase}).
\item\label{node:core} Apply Lemma~\ref{lem:core}. If it gives a \emph{size decrease} (a violation of~\eqref{eq:size} after removing $O(BL)$ jobs), fix those jobs to their base options and recurse immediately. This gives one dictionary child and one table child per occupied coset of the surviving lattice.
\item\label{node:points} Otherwise the lemma supplies a core. In the dictionary, form the grid of the window~\eqref{eq:dictwin}. In the table, group entries by their horizontal keys modulo the core lattice $\Gamma_*$. Within each occupied \emph{core-lattice coset}, form the test points $v(z)$ from pairs of cells as in Section~\ref{sec:certify}.
\item\label{node:deep} Apply Lemma~\ref{lem:slice} to each deep dictionary point or to the first deep point of each cell pair that has one. In the dictionary, a narrow slice gives a child with the new coordinate of Lemma~\ref{lem:narrow}, and a wide slice lets us discard the point by Lemma~\ref{lem:wide}. In the table, if any slice in a core-lattice coset is narrow, add one coordinate for the entire coset and make no deletions there at this step. Otherwise delete the targets certified by the wide slices.
\item\label{node:cover} Apply Lemma~\ref{lem:cover} repeatedly to the remaining grid points or to the surviving entries of each core-lattice coset with no narrow outcome. Each resulting class gives a cost or horizontal restriction as in Section~\ref{sec:restrictions}.
\end{enumerate}
In the first phase, after each restriction or change of rank we apply the exchange restriction of Section~\ref{sec:exchange} and retest the scores. Section~\ref{sec:compression} describes the implementation. The dictionary verifies the hypotheses of Lemma~\ref{lem:cover} directly on grid points. For the table we must first account for the correction $\mathcal O_i$ in Section~\ref{sec:prune}.
\end{minipage}

\subsection{A dictionary of complete assignments}\label{sec:dict}

Fix the target $T$ of Lemma~\ref{lem:load} after the reduction of Section~\ref{sec:short}, and suppose that it admits an assignment of cost at most $B_c$ under~\eqref{eq:charged}.
Call the canonical minimizer $\sigma^\star$ of Section~\ref{sec:ties} at this target the \emph{protected assignment}.
The algorithm first constructs a dictionary $\cD$ of complete assignments to all $N$ jobs, including the dummy jobs.
Each entry is a prediction of the machine choices in $\sigma^\star$ and need not attain $T$.
Writing $\ds$ for Hamming distance on the job set, we will show that
\begin{equation}\label{eq:forecastclaim}
   |\cD|\le \Ot_{m,\eps}(V_0 p^{\Delta/5}),\qquad
   \min_{D'\in\cD}\ds(D',\sigma^\star)\le H_0,\qquad H_0=B_0L^6 .
\end{equation}
We prove the distance bound here and the cardinality bound in Section~\ref{sec:weight}.
The dictionary and its filters use the permanent indices and the numerical costs alone. We prove the distance assertion for an arbitrary fine-cost minimizer by tracing its path. Thus the same dictionary works for every final comparison order, even one chosen from the sample sets.

\subsubsection{Discretization of the load and cost coordinates}

Set $B=B_0$. We analyze the recursion by following a path for $\sigma^\star$. Each node maintains a center $o$. Along the path, the joint vector $A=(X,C)$ of the surrogate of $\sigma^\star$ must lie in the window
\begin{equation}\label{eq:dictwin}
                      o+BL^8[-1,1]^{k+1}.
\end{equation}
Initially the horizontal part of $o$ is $(T_i/P_i)_{i\le d}$, after the projection and translation used to define $X$, and its cost coordinate is the minimum cost over the product of the admissible sets, without load constraints.
Equation~\eqref{eq:charged} and the bound on the perturbations give \eqref{eq:dictwin} at the root.
Section~\ref{sec:classes} gives the update rules.

The rest of this subsection implements the node step for the dictionary. At rank zero, include the unique regular assignment in $\cD$ and stop this branch. If the cost is linearly dependent on the horizontal coordinates, follow Section~\ref{sec:switchphase}. Otherwise apply Lemma~\ref{lem:core}. If it identifies $O(BL)$ jobs whose removal violates \eqref{eq:size}, create a single child fixing these jobs to their base options. We call this a \emph{size decrease}, since at least one cardinality $m_e$ drops by a factor greater than $Z$.

When the lemma supplies a core, cover \eqref{eq:dictwin} by a grid of mesh at most $\delta B/(100(k+1))$. Its size is polylogarithmic in $p$ for fixed $k$. Retain the grid points in $K'=K+(\delta B/4)\cube$, where $K$ is the epigraph of Section~\ref{sec:transfer}. Since $A\in K$, the grid point nearest to $A$ survives. We treat deep points individually and group the others by the covering lemma.

In the first phase we apply the compression of Section~\ref{sec:compression} after each restriction or change of rank. By Lemma~\ref{lem:guard}, this preserves the regular choices of $\sigma^\star$ along its path.

For each deep point $v$, apply Lemma~\ref{lem:slice}.
In the wide case we discard $v$; we claim that the surrogate of $\sigma^\star$ cannot lie within one mesh width of $v$.
Suppose that it did, and use this surrogate as the source in Lemma~\ref{lem:wide}, prescribing its choices at the exceptional jobs and setting $\tau_x=A^x$ and $\tau_c=A^c-\delta B/10$.
The lattice condition in \eqref{eq:tau} holds since the horizontal change is zero, and the remaining condition follows from \eqref{eq:deep}, the mesh width and $\gamma=o(1)$.
After the transfer, restore the actual choices of the exceptional jobs.
The resulting assignment has the same horizontal loads as $\sigma^\star$ and a strictly smaller initial cost for this phase, by \eqref{eq:inverse} and $\rho>0$.
In either phase this strictly improves $C^{\rm fine}$, a contradiction.

In the narrow case, create a child with the additional coordinate \eqref{eq:newaxis}.
The slope bound in \eqref{eq:supports} gives \eqref{eq:familyslope} for all surrogates within one mesh width of $v$.
Moreover, $Z'-\lambda X=\beta-\xi v_c+O(L^{O(1)})$ for these surrogates, by the same bound.
Thus the new coordinate has center $(\beta-\xi v_c)/\omega$, up to the base translation, with error $O(B)$.

For each retained point $v_i$ that fails \eqref{eq:deep}, define
\[
 t_i=y_i=(v_i-o)/B,\qquad
 G_i(w)=(h_{K'}(w)-wv_i)/B .
\]
These choices satisfy \eqref{eq:cover1} with $H(w)=(h_{K'}(w)-wo)/B$ and zero error, taking $a=12$.
The cost bound follows from the choice of $o$ and \eqref{eq:dictwin}.
By separation, failure of \eqref{eq:deep} at $v_j$ gives an admissible unit row $w$ with $G_j(w)=O_k(\delta)$.
For every $i$, we then have $G_i(w)=G_j(w)+w(t_j-t_i)$.
This proves \eqref{eq:cover2} for sufficiently large $K_0$.

Apply Lemma~\ref{lem:cover} repeatedly to the points that have yet to be classified.
Its hypotheses are inherited by every sublist, and each application classifies at least a fixed fraction.
On any list of polynomial size, $O(L)$ applications therefore suffice, giving at most
\begin{equation}\label{eq:classcount}
                              L^{(a+2)k+D_{\rm cov}+1+o(1)}
\end{equation}
classes. The exponent in this bound is independent of the grid resolution.

\subsubsection{Restrictions and the choice of centers}\label{sec:classes}

Create one child for each class. To pass from grid points to assignments, we must verify that the score bound \eqref{eq:scoretotal} tolerates the grid error.
For a cost class, record the supporting row $(g,-1)$ with tolerance $2L^{-J_c}$ and perform a cost restriction.
For a horizontal class, record the two supporting rows that generate each selected horizontal row.
The resulting horizontal restriction satisfies $q\le C_{k,D_{\rm cov}}L^{6k-D_{\rm cov}}$ by \eqref{eq:cover3}.

For a unit row, replacing the grid point by a surrogate within one mesh width changes the loss divided by $B$ by at most $O_k(\delta)$.
Replacing $K'$ by $K$ can only decrease the loss.
All row norms and inverse tolerances are bounded by fixed powers of $L$ chosen before $K_0$.
Consequently a constant factor increase in the tolerances suffices for \eqref{eq:scoretotal}, since the regular jobs contribute nonnegative losses whose sum is bounded by the total loss of the surrogate.
Apply the score tests and coordinate changes of Section~\ref{sec:restrictions}, including its rule for a decrease in rank.
We use the same restrictions for the sample table, where no grid error enters the losses.

To verify \eqref{eq:dictwin}, update the center in each coordinate as follows, accounting for changes in base options by translation.
\begin{enumerate}
\item For an original horizontal coordinate, use the normalized target.
The exceptional jobs change this coordinate by $O(BL^3)$ in total.
For a coordinate added by \eqref{eq:newaxis}, retain the center used at its introduction.
Each subsequent change of a surrogate choice contributes at most one unit in this coordinate.
\item For a horizontal coordinate formed from two supporting rows, take the same linear combination of the two support maxima over the \emph{current} admissible sets, evaluated in the coordinates in which the rows were recorded.
The loss bound following \eqref{eq:diameter} gives error $O(B)$.
Whenever a coordinate is divided by a constant, divide its center by that constant as well.
\item For the cost coordinate, use the current unconstrained product minimum.
Until the first cost rescaling in a phase, the error is $O(BL^3)$ by nonnegativity, the bound on the initial cost and the number of exceptional jobs.
Thereafter the estimate follows from the supporting row used in the most recent cost rescaling.
\end{enumerate}
All centers can be evaluated relative to one common assignment using the current admissible sets.
Fixing $O(BL)$ jobs changes the product maxima used in the second rule; recomputing them avoids an error of order $BLR$ in the recorded directions.

\subsubsection{Changing the cost and terminating a branch}\label{sec:switchphase}

When the horizontal coordinates determine the current cost, we either switch to the next perturbation or finish the prediction.

\smallhead{First dependence}
At the first dependence, \eqref{eq:inverse} gives a row $g_1$ with $\Delta C^0=g_1\Delta X$ on regular switches.
Check that at most $2k$ slots are active and complete the first-phase compression of Section~\ref{sec:seconddata}, including the score tests.
The dependence persists under restriction, so after any rank drop we repeat the check with the new rank.
At rank zero terminate the branch. Otherwise express $g_1$ in the resulting coordinates, set the cost to $\vartheta$ from \eqref{eq:Cfine} and restart \eqref{eq:inverse} with $\rho=1$ and $\ell=0$.
Keep the horizontal coordinates and the score records.
Regular changes in $C^0$ remain recoverable from horizontal changes, even after further restrictions and coordinate additions.
Thus at fixed $X$ any strict decrease in $\vartheta$ strictly decreases $C^{\rm fine}$.
The bound $\sum_j\vartheta_{\sigma(j),j}<1$ for every assignment $\sigma$ gives the initial bound on absolute cost differences in this phase.

\smallhead{Second dependence}
Check that at most $k$ jobs have more than one admissible option and include in $\cD$ the assignment taking the least admissible option at each job.
Both dependence tests succeed by Lemma~\ref{lem:generic}.
Rank zero terminates the branch in either phase.
Section~\ref{sec:prune} explains how to change the cost in the sample table when actual assignments differ on exceptional jobs.

\smallhead{Accuracy of the prediction}
Along a path corresponding to $\sigma^\star$, the terminal assignment differs from $\sigma^\star$ on at most $O(BL^3)$ exceptional jobs and $k_*$ additional jobs.
For sufficiently large $p$ this is at most $H_0$.
Discard predictions whose original normalized horizontal loads differ from $(T_i/P_i)_{i\le d}$ by more than $H_0$ in the infinity norm or whose total $C^0$ exceeds $B_c+1+2H_0$.
A single change contributes at most one unit to any original normalized horizontal load and at most two units to $C^0$.
The prediction just obtained therefore survives these tests. Also apply the exclusion-list filter of Section~\ref{sec:detguard}. The protected prediction passes it since the protected assignment has the witness property and differs from the prediction on at most $H_0$ jobs.

\subsection{Extending the table on random prefixes}\label{sec:observe}

Write $B=\lceil p^{b_1}\rceil$. A state stores an actual assignment on the observed sample, indexed by its original horizontal loads. Initialize the table by trying all options for the first job.

\subsubsection{Stages and prediction lookup}
If the current sample $S$ is a prefix of length $a<N$, the next sample $U$ is the prefix of length $\min\{2a,N\}$. A \emph{batch sequence} is an ordered partition of $U\setminus S$. Use the order in the permutation, dividing this segment into $\min\{F_0,|U\setminus S|\}$ consecutive batches whose sizes differ by at most one, where $F_0=\lceil p^{24\kappa}\rceil$. Fix the sizes before sampling. An endpoint is $S$ together with any prefix of the batches, including the empty and full prefixes. There are $O(LF_0)$ endpoints in total.

For the lexicographic comparison of Section~\ref{sec:ties}, order jobs by the stage in which they enter the sample, treating the initial job as stage zero. Within a stage use increasing permanent index. This fixes the canonical optimum given just the chain of sample sets. Conditional on the chain, the orders within the new sets are still uniform and independent. We will use this distinction when bounding the probability that two errors fall in the same batch.

At the start of a stage, choose at most one reference prediction $D$ for each state $\sigma$ on $S$. The lookup must succeed whenever some prediction is within $H_0$ of $\sigma$ on $S$. Every returned prediction must satisfy
\begin{equation}\label{eq:lookup}
 \ds(\sigma,D|_S)\le H_1,\qquad H_1=\lceil p^\kappa\rceil,\qquad
 H_2=\lceil p^{8\kappa}\rceil .
\end{equation}
Discard states without an answer. For the analysis, consider the lookup on any given state, even if that state is never reached. In the randomized algorithm its answer must depend only on the state, $S$, the dictionary and fresh random bits independent of the permutation. Section~\ref{sec:randomlookup} implements this rule, including the list of disagreements, with failure probability at most $p^{-10}$ over the trial.

Keep the reference of each initial state fixed for all its descendants within the stage. Extend each state by the predicted options on the next batch and try at most one change in that batch. Discard proposals whose new distance from the reference exceeds $H_2$, or that admit an exchange~\eqref{eq:swap} on real jobs. At every load vector keep the minimum fine cost, breaking ties by the lexicographic order of the actual assignments. Then prune the merged table.

\subsubsection{Enumerating single changes}

Even with at most one error, trying every possible correction would cost a factor proportional to the batch size. The exchange condition lets us try just one job per group.

Group the possible changes for real jobs in the new batch by triples $(i,a,y)$, where $i$ is the predicted machine, $a=b_{ij}$ the processing requirement there, and $y\ne i$ an eligible destination.
For each triple try changing only the job minimizing $\kappa_{iy}$ in \eqref{eq:keypair}.
If the unique error in the batch were at a different job of this group, the minimizer would still be assigned to $i$ by $\sigma^\star$.
Interchanging the two jobs would then yield \eqref{eq:swap}, even if their processing requirements on $y$ differ.

For dummy jobs with the same machine, size and direction of change, minimize the change in the $\vartheta$-cost, since all preceding cost terms agree.
Including the extension with no change, the number of proposals per state is
\begin{equation}\label{eq:proposals}
                              O_m(\zmax+\log(2p)).
\end{equation}
For a dummy error the same argument uses a swap between two copies with the same machine and size. Since their individual price differences are distinct, changing any copy other than the minimizer would give a strictly larger fine cost. Thus whenever the reference makes at most one error in the batch, a proposal extends the protected restriction correctly.

Each retained proposal differs from its prediction on at most $H_2=o(B)$ sampled jobs.
By nonnegativity of $C^0$ and the dictionary filter, its total $C^0$ is at most $B_c+1+2H_0+2H_2=O_m(B)$.
This provides the initial cost bound for the pruning recursion.

\subsubsection{What a random prefix preserves}\label{sec:randomprefix}
Two different guarantees are needed. A small distance on $S$ must suffice to predict the protected choices throughout $U$. Also, two predictions with almost equal full loads may have large contributions of opposite signs on different jobs. Enough of this cancellation must survive at \emph{every} endpoint to justify pruning, even in directions chosen after observing the table.

\begin{lemma}[Random prefixes]\label{lem:randomprefix}
Fix the filtered dictionary before drawing the permutation. With probability $1-\exp(-\Omega(L^2))$ the following statements hold simultaneously.
\begin{enumerate}
\item At every enlargement $S\subset U$, any two dictionary words $D,D'$ satisfy
\begin{equation}\label{eq:lookupbound}
 \ds(D|_S,D'|_S)\le H_0+H_1
       \quad\Longrightarrow\quad \ds(D|_U,D'|_U)<p^{7\kappa}.
\end{equation}
\item The counts of preferred machines satisfy~\eqref{eq:detcolsample} at every endpoint.
\item Let $Z$ be any endpoint. Take two assignments on $Z$, each differing from a dictionary prediction on at most $H_2$ jobs. Write $u'_j$ for the difference of their normalized original horizontal contributions at job $j$. With $\lambda_s=p^{-b_1/10}$, every row $v$ with $\norm{v}_\infty\le1$ satisfies
\begin{equation}\label{eq:physical}
 \left|\sum_{j\in Z}vu'_j\right|
    \le C_m\lambda_s\sum_{j\in Z}|vu'_j|
                        +(\lambda_s^{-1}+B_0)L^{O_m(1)} .
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
For fixed numbers $0\le x_j\le 2$ and a prefix $Z$ of prescribed length, put
$\mu=(|Z|/N)\sum_j x_j$. For $0<\delta\le 1/2$ we have
\[
 \Pr\!\left[\left|\sum_{j\in Z}x_j-\mu\right|>
              \delta\mu+C L^2/\delta\right]\le 2\exp(-\Omega(L^2))
\]
for an absolute constant $C$. Indeed, by the comparison for sampling without replacement~\cite[Theorem~4]{hoeffding}, the exponential moment is at most that for $|Z|$ independent draws with replacement. For completeness, the former is the normalized elementary symmetric function of degree $|Z|$ in the numbers $\exp(t x_j)$. Averaging any two of these numbers at fixed sum can only increase this function, giving the comparison when all are equal. Using $\exp(t x_j)\le 1+t x_j+C't^2 x_j$ for $|t|\le 1/4$ bounds the centered exponential moment by $\exp(C't^2\mu)$. Apply Markov's inequality with $t$ of either sign and magnitude a sufficiently small constant times $\delta$.

Take $\delta=1/2$ and apply the estimate to the disagreement indicators of every pair of predictions. The dictionary bound in Section~\ref{sec:weight} is polynomial in $p$ and independent of the samples. For a fixed pair with $h$ disagreements in total, the mean distance on $S$ is $\mu_S=|S|h/N$. On the event of the estimate, a distance of at most $H_0+H_1$ on $S$ implies $\mu_S\le2(H_0+H_1)+O(L^2)$. Since $\mu_U=|U|h/N\le 2\mu_S$, the upper bound on $U$ gives $O(H_0+H_1+L^2)<p^{7\kappa}$, proving~\eqref{eq:lookupbound}. Applying the same estimate to the indicator of each color-restricted dyadic box in Section~\ref{sec:detguard} gives~\eqref{eq:detcolsample} with $\lambda_Z=|Z|/N$ and $D_s=O(L^2)\le B^{3/2}$.

First take two predictions on all jobs, and let $u_j$ be the difference of their normalized horizontal contributions. For a fixed row $v$ in the unit cube, $|vu_j|\le2$. Put
\[
 A_Z=\sum_{j\in Z}|vu_j|,\qquad
 \bar A_Z=\frac{|Z|}{N}\sum_j|vu_j|.
\]
Apply the estimate with $\delta=\lambda_s$ to the positive and negative parts of $vu_j$ separately and to $|vu_j|$. It gives
\[
 \left|\sum_{j\in Z}vu_j-\frac{|Z|}{N}\sum_j vu_j\right|
       \le \lambda_s\bar A_Z+O(L^2/\lambda_s),
 \qquad
 \bar A_Z\le 2A_Z+O(L^2/\lambda_s).
\]
Both predictions pass the filter of Section~\ref{sec:dict}, so the full signed sum has magnitude at most $2dH_0$. The estimates hold simultaneously for every pair, every endpoint and a grid of mesh $(2Np)^{-3}$ in the unit cube. Indeed, these and the preceding tests number only $(Np)^{O_{m,\eps}(1)}$, so the union bound preserves the stated probability. Moving from a grid point to any row in its cell changes each sum by $O_m(1)$ since $\norm{u_j}_1\le2$. Finally, changing at most $H_2$ jobs in each prediction changes both sample sums by $O(H_2)$. As $H_2=o(\lambda_s^{-1})$ and $H_0=B_0L^6$, we obtain~\eqref{eq:physical}. This last step is deterministic and covers even edits chosen after seeing the sample.
\end{proof}

\subsubsection{Separating the errors of the protected assignment}\label{sec:separation}

The preceding lemma controls all prediction pairs. We need separation of errors only for one reference per stage. Consider the hypothetical lookup on $\sigma^\star|_S$, whether or not this state reaches the start of the stage. A prediction $D^\star$ with $\ds(D^\star,\sigma^\star)\le H_0$ exists by~\eqref{eq:forecastclaim}. When the lookup succeeds, its answer $D$ satisfies $\ds(D|_S,D^\star|_S)\le H_0+H_1$. Hence~\eqref{eq:lookupbound} gives
\[
       \ds(D|_U,\sigma^\star|_U)<p^{7\kappa}+H_0\le H_2 .
\]

To bound collisions, condition only on the chain of sets at the stage boundaries and the independent lookup tests. The comparison order, $\sigma^\star$ and the hypothetical answers under the exact tests of Section~\ref{sec:randomlookup} are now fixed. The order inside each new set $U\setminus S$ is still uniform. In particular we have not conditioned on the load estimates at intermediate endpoints or on the actual survival of any state.

For each answer with at most $H_2$ errors on $U$, a given pair of its errors on the $t=|U\setminus S|$ new jobs falls in a common batch with probability zero if $t\le F_0$, and otherwise with probability at most
\[
       \frac{\lceil t/F_0\rceil-1}{t-1}\le \frac{2}{F_0}.
\]
Thus the probability that some such hypothetical answer has a collision is $O(L H_2^2/F_0)=o(1)$. Adding the failure probabilities of Lemma~\ref{lem:randomprefix} and the lookup separately, we obtain a reference with at most one new error per batch on the protected path with probability $1-o(1)$. All other states are still subject to the distance and exchange tests. These ensure that the pruning analysis below applies to every admitted state.

\subsection{Pruning the sample table}\label{sec:prune}

Fix a sample $S$ and the merged table, which retains one minimum-cost assignment for each original horizontal load vector.
All geometric constructions in this section use only the jobs in $S$, but with the bounds and scales of the full reduced instance.
For every entry we discard, we prove that some assignment on $S$ has the same original horizontal loads and strictly smaller fine cost.
This improving assignment need not occur in the table. Typically, the algorithm deletes a target entry $j$ by showing that a source entry $i$ can be modified to attain the loads of $j$ at lower cost.

The geometric test uses surrogates. To turn it into a valid comparison of actual loads and costs, we must track the effect of exceptional jobs through every change of coordinates.

\subsubsection{Comparison of actual and surrogate assignments}\label{sec:comparekeys}

For entries indexed by $i$ and $j$, we distinguish two representations.
\begin{itemize}
\item The surrogate $Y^i$ of the actual assignment $\sigma^i$ has joint vector $A_i=(A_i^x,A_i^c)$. It uses only admissible options, so $A_i$ lies in $K$.
\item The keys $(\chi_i,c_i)$ let us compare the loads and costs of \emph{actual} assignments, accounting for their choices at exceptional jobs.
\end{itemize}

Initially the keys are the normalized original horizontal loads and the $C^0$-cost of $\sigma^i$, up to common translations.
The horizontal keys lie in one translate of $\Gamma$.
Their differences map under $\Pi$ in \eqref{eq:inverse} to the actual horizontal load differences, and in the first phase
\[
        C^0(\sigma^j)-C^0(\sigma^i)=\rho(c_j-c_i)+\ell(\chi_j-\chi_i).
\]

After a restriction, partition the keys into cosets of the surviving horizontal lattice in the old coordinates.
Within each coset, key differences lie in the surviving span, on which the new coordinate map is injective.
Apply the same linear transformations to key differences as to regular switches, including any cost transformation, and compose the inverse maps accordingly.
The scalar keys may have arbitrarily large spread.

At the first dependence, $\Delta C^0=g_1\Delta X$ holds for regular switches. Actual assignments can differ on exceptional jobs, so their keys must also record the part of $C^0$ that this identity misses. Perform the checks and final first-phase compression of Section~\ref{sec:switchphase}, updating the keys within each coset as above. If the rank remains positive, use the resulting $g_1$ and replace $c_i$ by
\begin{equation}\label{eq:restart}
       \vartheta(\sigma^i)+2Q_1\big(\rho c_i+(\ell-g_1)\chi_i\big).
\end{equation}
Restart \eqref{eq:inverse} for the regular $\vartheta$-cost.
Express $g_1$ in each subsequent horizontal coordinate system by composition with the inverse horizontal maps.
Substitution into \eqref{eq:Cfine} shows that the fine-cost difference of $\sigma^j$ and $\sigma^i$ in the second phase is
\begin{equation}\label{eq:keyfine}
   g_1(\chi_j-\chi_i)+
                    \big(\rho(c_j-c_i)+\ell(\chi_j-\chi_i)\big)/(2Q_1).
\end{equation}
The same identity holds for regular switches with $\Delta X,\Delta C$ in place of the key differences.

At rank zero each coset contains at most one key.
At the second dependence, Lemma~\ref{lem:generic} gives at most $k$ jobs with more than one admissible option. Retain the remaining entries. Each pair of actual assignments differs on at most $O(BL^3)$ jobs including all exceptional jobs.
This gives diameter $O(BL^3)$ in the original key coordinates.
Distinct entries in a coset have distinct keys, since entries with equal original horizontal loads were merged and the keys determine these loads through $\Pi$ in~\eqref{eq:inverse}.
Together with the other coordinate bounds below, lattice counting then gives at most $\Ot_{m,\eps}(B^kW)$ entries at this terminal node.

\subsubsection{Removing the contribution of the original coordinates}

In the dictionary, the prescribed loads locate the surrogate in a small window. For a sample we do not know the prescribed loads of the protected restriction, and the table may contain entries far apart in the original coordinates. We subtract the original components of the actual keys from both representations, then use the sampling estimate to bound the error in each supporting direction.

Call a horizontal coordinate \emph{original} if it is retained from the root up to scalar divisions.
Every combination of supporting rows and every added coordinate is classified as nonoriginal.
Let $\mathcal O_i$ equal $\chi_i$ on the original coordinates and vanish elsewhere, including in the cost coordinate.
Write $\mathcal O_i^x$ for its horizontal part.
Relative to a common reference entry ${i_0}$, put
\begin{equation}\label{eq:correction}
      t_i=\frac{(\chi_i,c_i)-(\chi_{i_0},c_{i_0})-\mathcal O_i+\mathcal O_{i_0}}{B},
             \qquad y_i=\frac{A_i-A_{i_0}-\mathcal O_i+\mathcal O_{i_0}}{B}.
\end{equation}
We maintain the bounds
\begin{equation}\label{eq:invariants}
 \norm{\chi_i-\chi_j-\mathcal O_i^x+\mathcal O_j^x}_\infty\le B,\qquad
 \norm{A_i-A_j-\mathcal O_i+\mathcal O_j}_\infty\le BL^8 .
\end{equation}
The first inequality holds at the root, where all horizontal coordinates are original. We check it for new coordinates below.

For the second inequality, an original coordinate of a surrogate differs from the corresponding actual load only through $O(BL^3)$ exceptional jobs of bounded normalized size.
For every other coordinate the sum of absolute differences in contributions of individual jobs between two surrogates is $O(BL^3)$.
For $C^0$ this follows from the prediction filter, and for $\vartheta$ from its total bound.
For coordinates derived from supporting rows the claim follows from Section~\ref{sec:framework}.
For an added coordinate we verify it when introducing the coordinate below.
Every subsequent change of a surrogate choice contributes at most one unit to that coordinate, and retained coordinates only contract.

Let $a_{ij}$ denote the contribution of job $j$ to $A_i$.
For an admissible unit row $w$, apply the endpoint estimate~\eqref{eq:physical}, to its original components, with the corresponding scalar divisions.
Changing to surrogate assignments costs $O(BL^3)$, since there are $O(BL^3)$ exceptional jobs of bounded normalized size. By the triangle inequality, the absolute sum of the original components of $w(a_{ij}-a_{lj})$ is at most the absolute sum of the full contributions plus the absolute sums of the nonoriginal components, and each of the latter is $O(BL^3)$ by the per-coordinate bound established for the second inequality of~\eqref{eq:invariants}. This gives
\begin{equation}\label{eq:rawsampling}
 |w(\mathcal O_i-\mathcal O_l)|\le
 C_k\lambda_s\left(\sum_{j\in S}|w(a_{ij}-a_{lj})|+O_k(BL^3)\right)
                          +(\lambda_s^{-1}+B_0)L^{O_m(1)}.
\end{equation}
Write $G_i(w)=(h_K(w)-wA_i)/B$.
Comparing the two contributions of each job with its individual maximum bounds the sum on the right by $B(G_i(w)+G_l(w))$.
Also, \eqref{eq:invariants} gives
\[
 |G_i(w)-G_l(w)|\le (k+1)L^8+|w(\mathcal O_i-\mathcal O_l)|/B.
\]
Substitute \eqref{eq:rawsampling} into this last inequality. Since $\lambda_s$ and $(\lambda_s^{-1}+B_0)/B$ decrease polynomially in $p$ by \eqref{eq:scales}, we can absorb the term in $G_l(w)$ into the left side. Substituting the resulting bound on $G_l(w)$ back into \eqref{eq:rawsampling} controls the subtracted term.
For every fixed $c'>0$ and all sufficiently large $p$ this yields
\begin{equation}\label{eq:tail}
  G_l(w)\le 2G_i(w)+L^{10},\qquad
           |w(\mathcal O_i-\mathcal O_l)|/B\le L^{-c'}(1+G_i(w)).
\end{equation}
Taking $H(w)=G_{i_0}(w)$ proves \eqref{eq:cover1} with $a=12$.
In particular, we can neglect the original contribution for any adaptively selected row whose absolute sum in \eqref{eq:rawsampling} is at most $BL^{O(1)}$.

\subsubsection{Certifying strict improvements}\label{sec:certify}

This subsection and the next implement steps~\ref{node:core}--\ref{node:cover} for the table. Apply Lemma~\ref{lem:core}.
In the case of a size decrease, fix the indicated jobs to their base options and partition the keys into cosets as above.
Otherwise partition the entries by $\chi_i\bmod\Gamma_*$. A transfer between two entries in the same core-lattice coset satisfies the lattice condition in \eqref{eq:tau}.
Fix one such coset and choose a reference entry ${i_0}$ in it.

\smallhead{Testing one pair}
For a source $i$ and a target $j$ in this coset, add the load and cost differences between the actual entries to the surrogate vector of $i$. This gives the transfer target
\begin{equation}\label{eq:certificate}
  \tau=A_i+(\chi_j-\chi_i,c_j-c_i)
       =A_{i_0}+B(y_i-t_i+t_j)+\mathcal O_j-\mathcal O_{i_0} .
\end{equation}
Suppose a transfer from $Y^i$ preserves its prescribed choices at exceptional jobs, attains horizontal vector $\tau_x$ and has cost strictly less than $\tau_c$.
Restoring the actual choices at the exceptional jobs of $i$ yields the original horizontal loads of $j$.
In the first phase, \eqref{eq:inverse} shows that the resulting $C^0$ is strictly smaller than $C^0(\sigma^j)$, which also strictly improves the fine cost.
In the second phase the strict improvement follows from \eqref{eq:keyfine}.
This certifies deletion of $j$, including the case $i=j$.

\smallhead{Testing many pairs}
Testing every source against every target would take quadratic time. We group sources and targets into cells so that one extremal source suffices for each pair of cells.
In \eqref{eq:certificate} the source and target appear separately as $y_i-t_i$ and $t_j$, apart from the correction $\mathcal O_j-\mathcal O_{i_0}$. We first omit this correction. Partition $y_i^x-t_i^x$ and $t_j^x$ separately into horizontal grid cells of side at most $\delta/(1000(k+1))$.
By \eqref{eq:invariants} the number of cell pairs is polylogarithmic.

For each pair of nonempty cells take a source $i_*$ maximizing $y_i^c-t_i^c$ in the source cell, and let $b'$ be the sum of the two cell representatives.
For the sorted values $z=t_j^c$ in the target cell test the point
\[
                   v(z)=A_{i_0}+B\big(b',\,y_{i_*}^c-t_{i_*}^c+z\big)
\]
for \eqref{eq:deep}.
This predicate is monotone in $z$ because $K$ contains the upward ray at each of its points. Thus if the test fails for the maximizing source, it fails for every source in the cell.
Find the first success by binary search and apply Lemma~\ref{lem:slice} there.

If \emph{any} cell pair yields a narrow outcome, create one child for the entire core-lattice coset and make no deletions at this step.
Otherwise, for every successful cell pair delete all targets in its target cell at or above the first successful value.
A source can itself be deleted, since the certificate requires only the existence of the improving assignment.

\smallhead{Wide outcome}
Let $v$ be the first successful point for the cell pair. We verify that the margin in \eqref{eq:deep} absorbs both the grid error and the omitted correction for every target marked for deletion.
For $i=i_*$ in \eqref{eq:certificate}, the horizontal target differs from $v_x+\mathcal O_j^x-\mathcal O_{i_0}^x$ by at most $\delta B/(100(k+1))$ in the infinity norm, and $\tau_c\ge v_c$.
For each admissible unit row $w$ put
\[
 a_w=(h_K(w)-wv)/B\ge\delta\norm{w}_1 .
\]
We have $G_{i_0}(w)\le a_w+L^{O(1)}$.
Indeed the horizontal displacement from $A_{i_0}$ is $BL^{O(1)}$ by \eqref{eq:invariants}, while $v_c$ is at least the product minimum, $A_{i_0}^c$ is within $O(BL^3)$ of that minimum and the cost coefficient of $w$ is nonpositive.
By \eqref{eq:tail} with $c'$ sufficiently large, $|w(\mathcal O_j-\mathcal O_{i_0})|/B=o(a_w)$ uniformly.

Use $(\tau_x,v_c-\delta B/10)$ as the requested vector in \eqref{eq:tau}.
Relative to $v$, the evaluation in each such row increases by at most $a_wB/4$.
After division of the displacement by $1-\gamma$, the remaining margin is at least $(\delta B/2)\norm{w}_1$.
The lattice condition holds because the source and target keys lie in the same coset of $\Gamma_*$.
Lemma~\ref{lem:wide} thus certifies a strict improvement for all the indicated targets.

\smallhead{Narrow outcome}
Here we must justify using one extra coordinate for the \emph{entire} core-lattice coset, even though the narrow outcome came from just one pair of cells. The same horizontal bound and lower bound on $v_c$, together with \eqref{eq:supports} and the nonnegative cost coefficient of $g_0$, give $g_0(A_{i_0})\le L^{O(1)}$.
If $g_0$ is nonconstant, let $w=-\nabla g_0/\norm{\nabla g_0}_\infty$.
Then
\[
     g_0(A_i)-\min_K g_0=B\norm{\nabla g_0}_\infty G_i(w).
\]
Since $\min_K g_0\in[0,g_0(A_{i_0})]$, the first bound of \eqref{eq:tail} with reference ${i_0}$ gives
\[
 g_0(A_i)\le g_0(A_{i_0})+B\norm{\nabla g_0}_\infty\bigl(2G_{i_0}(w)+L^{10}\bigr)
        \le 3g_0(A_{i_0})+\kappa_{\rm w} L^{10}/\delta ,
\]
using $B\norm{\nabla g_0}_\infty G_{i_0}(w)=g_0(A_{i_0})-\min_Kg_0$ and the slope estimate $B\norm{\nabla g_0}_\infty\le\kappa_{\rm w}/\delta$ from \eqref{eq:supports}. This bound is $L^{O(1)}$ even when $\norm{\nabla g_0}_\infty$ is tiny and $G_{i_0}(w)$ is large, so it gives \eqref{eq:familyslope} for the entire core-lattice coset.
For a constant $g_0$ this conclusion is immediate.

Append the integer coordinate $Z'$ to $X$ and extend the keys before normalization by
\begin{equation}\label{eq:raw}
             \chi_i^+=\big(\chi_i,\ Z'(Y^i)+
                     \lfloor\lambda(\chi_i-A_i^x)\rceil\big),
\end{equation}
using deterministic nearest-integer rounding and leaving the scalar key unchanged.
Partition the resulting keys into cosets of the new horizontal lattice in $\Gamma\times\Z$, then apply \eqref{eq:newaxis}.
The inverse map to the previous coordinates uses only the first $k$ components.
The new key coordinate equals $(Z'(Y^i)-\lambda A_i^x+O(1))/\omega$.
By Section~\ref{sec:narrow}, choosing $C_*$ sufficiently large gives diameter at most $B/10$ and the required bound on the sum of absolute differences between surrogate contributions.
The added component of $\mathcal O_i$ is zero.
This proves \eqref{eq:invariants} for the enlarged coordinate system before any further restrictions.

\subsubsection{Applying the covering lemma to the surviving entries}

Suppose that no narrow outcome occurs. We have already verified \eqref{eq:cover1}. To prove the pairwise condition \eqref{eq:cover2}, we use the failed depth tests.
For each remaining ordered pair $(i,j)$ the depth test at $v(t_j^c)$ failed.
Some admissible unit row $w$ has loss there less than $\delta B\norm{w}_1$.
Replacing $i_*$ by $i$ can only lower the cost coordinate and thus weakly increase the evaluation in this row.
Accounting for both grid errors and using \eqref{eq:correction} gives
\begin{equation}\label{eq:pruneone}
           G_i(w)\le w(t_j-t_i)+O_k(\delta)+w(\mathcal O_{i_0}-\mathcal O_i)/B .
\end{equation}
The scalar keys need not have bounded spread, so we treat large negative differences separately. If $t_j^c-t_i^c<-L^a$, the row $(0,-1)$ already satisfies \eqref{eq:cover2} since its loss is at most $L^a$.
Otherwise $w(t_j-t_i)$ is bounded above by $O_k(L^a)$, even when $t_j^c-t_i^c$ is arbitrarily large.
Apply \eqref{eq:tail} first to absorb the term containing $\mathcal O_{i_0}-\mathcal O_i$ and obtain $G_i(w)=O_k(L^a)$, then to bound that term by $\eta/2$.
Taking $K_0$ sufficiently large proves \eqref{eq:cover2} for all ordered pairs, including diagonal pairs.

Apply Lemma~\ref{lem:cover} as in Section~\ref{sec:classes}, producing at most \eqref{eq:classcount} classes per core-lattice coset.
For a new normalized horizontal row $v'/b_{v'}$, \eqref{eq:cover3} bounds the diameter of the corrected keys by $B$.
Each generating support, after unit normalization, has loss bounded by a fixed power of $L$.
Hence \eqref{eq:tail} bounds its omitted original contribution by $o(B)$ even after multiplication by the polynomial factors in $L$.
Restore this contribution and divide by the prescribed dimension constant.
The diameter on the new nonoriginal coordinate is then at most $B$.
Retained coordinates can only contract, and a cost restriction that preserves rank leaves all horizontal keys unchanged.
Together with the surrogate estimates above, this proves \eqref{eq:invariants} at every child.

With fixed tie rules, each entry has at most one descendant in a pruning recursion.
After each restriction or change of rank, perform the first-phase compression or second-phase data update used for the dictionary.
Every actual entry has passed the exchange test on real jobs, so the exchange restriction of Section~\ref{sec:exchange} remains valid for all entries of each class, independently of which entry is the protected restriction.

\section{Bounding the number of states}\label{sec:weight}

We prove the same bound $\Ot_{m,\eps}(V_0p^{\Delta/5})$ for the size of the dictionary and for the table at any sample endpoint. At a node of rank $k$, a cube of radius $B$ contains $\Theta_k(B^kW)$ horizontal lattice points. A restriction can split the table into many cosets. At fixed rank, the same index that bounds their number also reduces the lattice density in each child. We first quantify this cancellation, then bound the changes of rank along a path, and finally introduce a weight that also accounts for the branching into classes.

\subsection{Lattice determinants and indices}

Recall that $W=2^k/\det\Gamma$, with $W=1$ at rank zero. There are $k$ independent horizontal switches in the cube of radius $R$.
The determinant bound and rounding in the basis formed by these switches give
\begin{equation}\label{eq:lowerW}
             W\ge c_k R^{-k},\qquad
             \text{covering radius of }\Gamma\text{ in the infinity norm}\le kR .
\end{equation}
Since $R=o(B)$, comparing volumes of translates of nearest-point cells with those of the inner and outer cubes gives $\Theta_k(B^k W)$ lattice points in any cube of radius $B$.
Similarly, for each pair $e$,
\begin{equation}\label{eq:switchcount}
                         m_e\le C_k W(sR)^k .
\end{equation}
Indeed, distinct sums of at most $s$ original switch vectors give distinct sums in the current coordinates by the inverse map, and these lie in a cube of radius $sR$.
At rank zero $m_e=1$.

\smallhead{Unchanged rank}
Let $I'$ be the index of the surviving lattice in the old coordinates.
The table splits into at most $I'$ cosets.
The coordinate transformation of Section~\ref{sec:framework} gives
\begin{equation}\label{eq:unchanged}
                  W'/W\le C_k q/I'.
\end{equation}
For a pure deletion or a cost restriction, use $q=1$ and constant one.
No coset partition is needed for the dictionary.

\smallhead{Rank decrease}
Suppose the rank falls from $k$ to $l<k$. Let $H$ be the surviving span and let $\Gamma'$ be the surviving lattice before projection.
By the maximum-minor choice of projection, $W'$ is within a dimension-dependent factor of the reciprocal determinant of $\Gamma'$ in $H$.
We claim
\begin{equation}\label{eq:drop}
       W'\le C_k R^{k-l}W,\qquad
       \#\{\text{occupied cosets of }\Gamma'\}\le C_k B^{k-l}W/W' .
\end{equation}
For the first inequality, extend a basis of $\Gamma'$ by $k-l$ old switches independent modulo $H$.
The determinant of the resulting sublattice of $\Gamma$ is at most $C_k R^{k-l}\det\Gamma'$.

For the second inequality, first bound the spread of the keys perpendicular to $H$.
Consider a unit row annihilating $H$ and extend it by a zero cost coefficient.
At any job where both old surrogate choices survive, their difference is annihilated by this row.
All remaining jobs are exceptional in at least one of the two assignments before or after the restriction.
Their individual differences on original coordinates are bounded by one.
On the other coordinates the sum of absolute differences over the whole sample is $O_k(BL^3)$.
Thus \eqref{eq:rawsampling}, applied before restriction, gives $o(B)$ for the omitted original contribution in this direction.
The first inequality of \eqref{eq:invariants} now bounds the diameter of the projected keys perpendicular to $H$ by $O_k(B)$.

After a common translation, choose a representative of each occupied coset and subtract a vector of $\Gamma'$ so that its component in $H$ has norm $O_k(R)$.
Translate by each such representative the $\Omega_k(B^l W')$ points of $\Gamma'$ of norm at most $B$.
These translates are disjoint and contained in the old lattice in a common cube of radius $O_k(B)$.
Counting its points gives the second bound in \eqref{eq:drop}.
The bound also covers the single dictionary branch by the first inequality and $R=o(B)$.

\smallhead{Rank increase}
When we add a coordinate, let $I^+$ be the index of the extended lattice before normalization in $\Gamma\times\Z$.
This index is finite by Section~\ref{sec:narrow}, and the keys in \eqref{eq:raw} occupy at most $I^+$ cosets.
The normalization in \eqref{eq:newaxis} gives
\begin{equation}\label{eq:rise}
                      W'/W\le C_k s^2 L^{C_*}/(B I^+).
\end{equation}

\subsection{Depth and dimension of the recursion}

Section~\ref{sec:framework} assumed bounds on both the dimension and the number of operations along a path. We impose provisional limits and show that neither can be reached. Stop a path after $\lceil k_*/2\rceil$ additions of horizontal coordinates or after a sufficiently large constant times $L$ main steps.
Each main step records a bounded number of scores and fixes at most $O(BL)$ jobs explicitly.
The auxiliary compression passes of Section~\ref{sec:compression} record no scores and make no explicit fixings.
They keep the coordinates unless the rank decreases.
At unchanged rank a pass is repeated only if it produces a strict sublattice, in which case $W$ decreases by at least a factor of two.
A final pass may leave the lattice unchanged.

The cardinalities $m_e$ are nonincreasing, and at a size decrease some $m_e$ decreases by a factor of at least $Z$.
By \eqref{eq:me} there are $O(L/\log L)$ such steps.
At unchanged rank a horizontal restriction reduces $W$ by a factor of at least two for sufficiently large $D_{\rm cov}$, while a cost restriction or pure deletion cannot increase $W$.

Each addition increases the rank by one but reduces $W$ as bounded in \eqref{eq:rise}. After $u$ additions, the cumulative rank loss is at most $d+u$.
Up to the provisional stopping point, \eqref{eq:lowerW}, \eqref{eq:drop} and \eqref{eq:rise} therefore give
\[
       -3\alpha_0 k-o(1)\le \log_p W\le
        d+o(1)+3\alpha_0(d+u)-(b-2\alpha_0)u .
\]
These estimates are available under the cap. Since $k_*-\lceil k_*/2\rceil\ge 5(d+1)/b_0-1\ge d$, we have $k\le d+\lceil k_*/2\rceil\le k_*$, so $(C_kR)^k\le p^{3\alpha_0k_*+o(1)}\le p$ and the bounds of Section~\ref{sec:framework} apply.
Using $k\le d+u$, the displayed inequality gives
\[
   (b-8\alpha_0)\,u\le d(1+6\alpha_0)+o(1).
\]
Since $b\ge b_0$ and $\alpha_0\le b_0/10^5$ by \eqref{eq:scales}, this yields $u\le 2(d+1)/b_0<\lceil k_*/2\rceil$ for large $p$.
The cap on additions is thus never attained.
In particular $k\le k_*$, $W\le p^{d+1}$ and $(C_kR)^k\le p$, as required in \eqref{eq:gentrigger}.
Including the factors of two in the preceding estimate now bounds the number of horizontal restrictions and strict sublattice passes by $O(L)$ along a path.
Allowing a final pass per main step suffices.

At unchanged horizontal rank, a cost restriction decreases $\rho$ even if $W$ stays the same. The bounded denominator of the initial cost prevents $\rho$ from becoming arbitrarily small while the cost remains independent. Choose an integer $D_0$ such that the initial costs in each phase have a common denominator at most $p^{D_0}$, which exists by Section~\ref{sec:ties}.
While the cost is independent, let $\widehat W$ be $2^{k+1}$ divided by the determinant of the lattice of joint switches.
Then
\begin{equation}\label{eq:rho}
            c_k R^{-(k+1)}\le\widehat W\le 2p^{D_0}\rho W .
\end{equation}
The lower bound follows from the determinant of independent switches.
For the upper bound, the projection of the joint lattice onto $\Gamma$ has a vertical kernel generated by a vector of length ${\ell_\perp}>0$.
By \eqref{eq:inverse}, $\rho{\ell_\perp}$ is a positive integer multiple of the reciprocal of the phase denominator.
Since $\widehat W=2W/{\ell_\perp}$, this proves \eqref{eq:rho} and implies $\rho\ge p^{-(D_0+d+4)}$.
Each cost restriction that preserves horizontal rank multiplies $\rho$ by $C_kL^{-J_c}$.
Hence there are $O(L/\log L)$ such rescalings per phase, including a possible last rescaling producing dependence.
If the rank drops in the restriction itself, we keep $\rho$ unchanged by the projection rule of Section~\ref{sec:restrictions}. There are at most $d+u\le k_*$ such drops along a path with $u$ additions, so the same asymptotic count holds for all cost restrictions.
Let $r_{\rm all}$ be the product of the factors for the rescalings actually performed along the path, accumulated across both phases. Then
\begin{equation}\label{eq:rall}
             1\ge r_{\rm all}\ge p^{-D_1},\qquad
                                      D_1=2(D_0+d+6).
\end{equation}

The argument is not circular. Each count above, namely $O(L/\log L)$ size decreases, $O(L)$ horizontal restrictions and strict passes, and $O(L/\log L)$ cost restrictions, was derived under the cap, but with constants that do not depend on the cap constant.
Hence the cap on main steps is never reached once its constant exceeds the sum of these constants.
In particular a path has $O(L)$ score records and $O(BL^2)$ explicit fixings, within the assumed bound of $O(BL^3)$.

\subsection{Total weight of the recursion tree}

The quantity $B^kW$ accounts for the split into lattice cosets. To absorb the additional classes, we give $W$ a small extra exponent for horizontal restrictions. We use $r_{\rm all}$ for cost rescalings and $m_e$ for size decreases. Set
\[
   \zeta=\xi_0=\frac{b_1}{1000(m+1)^2},\qquad
                    \zeta_c=\frac{b_1}{1000(D_1+1)}
\]
and assign to each node the weight
\begin{equation}\label{eq:weight}
                \Phi=B^k W^{1+\zeta} r_{\rm all}^{\zeta_c}
                                     \prod_e m_e^{\xi_0}.
\end{equation}
Both $\widehat W$ and $\Phi$ are used solely in the analysis.
By \eqref{eq:lowerW} and \eqref{eq:rall},
\[
    1+W+B^kW\le C_k p^{D_1\zeta_c}R^{k_*\zeta}\Phi .
\]

A size decrease occurs before the partition into core-lattice cosets.
After summing over the at most $I'$ cosets of the surviving lattice, \eqref{eq:unchanged} bounds the ratio of total child weight to parent weight by $C_k L^{-G\xi_0}$.
For an auxiliary restriction the corresponding ratio is at most $(I')^{-\zeta}\le1$.
Hence a sequence of auxiliary passes incurs only an $O(L)$ factor for the sum of intermediate weights within a generation.

For a horizontal or cost restriction, we sum over the initial core-lattice cosets, the covering classes within each, and the cosets of the lattice surviving each restriction.
By \eqref{eq:classcount} and \eqref{eq:index}, the ratios for horizontal and cost classes are respectively at most constant multiples of
\begin{align*}
       &L^{G_1+(a+2)k+D_{\rm cov}+1+(6k-D_{\rm cov})(1+\zeta)+o(1)},\\
       &L^{G_1+(a+2)k+D_{\rm cov}+1-J_c\zeta_c+o(1)} .
\end{align*}
The factor $L^{G_1}$ bounds the number of occupied core-lattice cosets. The factor $I'$ for the cosets of the surviving lattice is absorbed by $(I')^{-(1+\zeta)}$.

Take $a=12$ and choose $G$ sufficiently large, which fixes $G_1$ through Lemma~\ref{lem:core}.
Choose $D_{\rm cov}$ so that the first exponent is below $-3$ for every $k\le k_*$, and then choose $J_c$ to achieve the same for the second exponent.
Fix the accuracy of the covering lemma, take $K_0$ sufficiently large for all comparisons and tolerances, and choose $A>K_0+20$ large enough for \eqref{eq:diameter}.
Finally choose $C_\gamma$ for the interpolation and $C_*$ for \eqref{eq:residual} and the added coordinate.
The covering hypotheses are independent of $C_*$.
For sufficiently large $p$, the total weight of children produced by these main steps is at most half the parent weight.

Count each addition of a coordinate before subsequent restrictions, even if the rank decreases immediately.
Before the split into cosets of the new lattice, there are only polylogarithmically many classes, even counting all deep dictionary points and all occupied core-lattice cosets in the table.
For a decrease from $k$ to $l$, summing over cosets gives a factor at most $C_k R^{(k-l)\zeta}$ by \eqref{eq:drop}, since $B^{l-k}W'/W$ offsets their number.
This bound covers a cost class whose restriction lowers the rank without rescaling the cost. If the rank drops only in a subsequent auxiliary pass, count the preceding rescaling and the rank drop separately.
By \eqref{eq:rise} the corresponding factor for an increase is at most $s^2L^{O(1)}$.
Changing the phase alone does not increase \eqref{eq:weight}.
If an auxiliary pass changes rank, apply the unchanged-rank estimates up to the first such pass.
These passes use a common restriction for all key cosets of a given child, so the bounds can be multiplied across successive operations.

There are at most $k_*$ additions, at most $k_*$ units of rank loss and at most one phase change along a path.
Group paths by the sequence of these events and sum the weights of intervening generations by a geometric series.
This accounts for intermediate nodes as well, up to polylogarithmic factors.
Using $W_{\rm root}\le 2^d V_0$ gives
\begin{equation}\label{eq:nodecount}
            \sum_{\rm nodes}(1+W+B^k W)
                         \le \Ot_{m,\eps}(V_0 p^{\Delta/5}).
\end{equation}
Indeed, the excess exponent of $p$ is at most
\[
  db+d\zeta+2(1+\alpha_0)\binom{m+1}2\xi_0+D_1\zeta_c+
                 (2+6\zeta)\alpha_0 k_*+o(1)<\Delta/5
\]
by \eqref{eq:scales}.

Each terminal dictionary node contributes at most one prediction.
Each terminal sample node retains at most $\Ot_{m,\eps}(B^kW)$ entries.
Thus \eqref{eq:nodecount} proves the cardinality assertion of \eqref{eq:forecastclaim} and the same upper bound on the number of surviving states at each sample endpoint.
The number of proposals in a batch is bounded by the size of the preceding table times the factor in~\eqref{eq:proposals}.
Each proposal follows just one path, so we account for the cost of processing proposals separately from the work shared by all entries of a node.

\section{Implementation and proof of the randomized bound}\label{sec:implementation}

Each surviving state generates up to $O_m(\zmax+\log(2p))$ proposals. Scanning the processing times on each machine for every proposal would introduce a second factor of $\zmax$. Scanning all $N$ jobs would be even more expensive. The implementation separates three kinds of work.
\begin{itemize}
\item \emph{Per node.} Group jobs by their available options and processing times. A short list of boxes describes the groups and supports queries about all their members (Section~\ref{sec:compression}).
\item \emph{Per prediction.} Compute the proposed corrections and the information needed for exchange tests once. All states using that prediction on the batch share these data (Section~\ref{sec:edits}).
\item \emph{Per proposal.} Update only the differences from the prediction. During pruning, use stored sums over subsets of jobs to update the proposal in $\Ot_{m,\eps}(B^4)$ time per node visited (Section~\ref{sec:lines}).
\end{itemize}
Section~\ref{sec:detguard} uses the compact representation to complete the proof of Lemma~\ref{lem:guard}. Section~\ref{sec:computation} accounts for the geometric tests and bit complexity, and Section~\ref{sec:runtime} combines the three costs.

\subsection{A compact representation of admissible sets}\label{sec:compression}

At a node we need to count jobs that admit a given switch and to select a job realizing it. The difficulty is that the current admissible sets depend on all previous restrictions. We use an exchange argument to describe these sets by boxes in the \emph{original} job data. This lets us reuse the same search structure at many nodes.

For the current scale $B$, let
\[
                   J_*=1+W(C_mR)^k ,
\]
The quantities $h$ and $U$, the profiles, groups and thresholds, and the sets $R_G$ and $E$ are defined in Section~\ref{sec:exchange}, which also proves that the exchange restriction is safe. Here we bound the size of the resulting representation and show how to maintain it.

\subsubsection{Counting intersections of regions}

The boxes $R_G$ may overlap. To evaluate the intersection in~\eqref{eq:mask}, we need to count the relevant combinations of groups. The key observation is that a single lattice vector recovers all but one of the processing times in a connected combination. This is where the linear dependence on $\zmax$ enters the representation size.

Consider a family of distinct admissible sets and choose one group per set.
The groups are \emph{compatible} if their prescribed processing times agree on every common machine.
Form a graph on the union of the sets by joining machines that occur in a common set.
If this graph is connected and has at least two vertices, then the number of compatible tuples of groups is
\begin{equation}\label{eq:treecount}
                           O_{m,\eps}(\zmax J_*).
\end{equation}

To prove this bound, fix a rooted spanning tree of the graph.
For each edge take the switch from parent to child in a group containing its endpoints, with coefficient equal to the size of the subtree rooted at the child.
Sum these weighted switches.
Before projection, the coefficient of the prescribed processing time is $1$ at every nonroot machine and minus the number of nonroot machines at the root.
Consequently the original horizontal load change determines every prescribed value except possibly the value at machine $r$.
The weighted sum in the current coordinates belongs to $\Gamma$, has norm $O_m(R)$, and determines that original change by \eqref{eq:inverse}.
By \eqref{eq:lowerW} there are $O_{m,\eps}(J_*)$ such lattice points.
Machine $r$ contributes at most $\zmax$ possibilities, proving \eqref{eq:treecount}.

For two disjoint nonsingleton sets, summing the two tree vectors gives the same bound because their machine sets are disjoint.
For one singleton set there are at most $\zmax$ groups.

We can enumerate these tuples within the same bound up to logarithmic factors.
For a connected family start with a nonsingleton set, then add sets in an order such that each intersects the preceding union.
Index the groups of the next set by their prescribed values on this intersection and combine only tuples with equal values.
Every intermediate family is connected.
For two disjoint nonsingleton sets the bound applies to the entire Cartesian product.

Let $G$ have admissible set $\{i\}$ and prescribed value $a$, and let $H$ have admissible set $S$ with $i\notin S$ and values $b_y$ for $y\in S$.
Suppose both groups have at least $h$ jobs.
For their regions to intersect it is necessary that
\begin{equation}\label{eq:disjoint}
                     a\ge c_{Hi},\qquad b_y\ge c_{Gy}\quad(y\in S).
\end{equation}
In fact, \eqref{eq:disjoint} is impossible on any preserved path.
Indeed, \eqref{eq:disjoint} forces $c_{Hi}$ and every indicated $c_{Gy}$ to be finite. Take the witness of Lemma~\ref{lem:guard} for $(H,i)$ and denote its assigned machine by $y\in S$. Take the witness for $(G,y)$, which is assigned to $i$. They are distinct even though neither need belong to its generating group.
The first takes time $b_y$ on $y$ and at most $c_{Hi}$ on $i$. The second takes time $a$ on $i$ and at most $c_{Gy}$ on $y$. By~\eqref{eq:disjoint} their exchange weakly decreases both loads. At equality both jobs move to their preferred machines.
Either case violates \eqref{eq:swap}.
We can detect \eqref{eq:disjoint} by indexing singleton groups by $a$ and their thresholds and issuing one orthogonal range query per $H$, even when $H$ is also a singleton.

At each job, at most one group for each admissible set can satisfy \eqref{eq:guard}.
A minimal family with empty intersection of its admissible sets either consists of two disjoint sets or is pairwise intersecting and hence connected.
Use the preceding test for disjoint pairs involving a singleton.
For the other families, count jobs in the intersections of the corresponding boxes by range queries on compatible tuples.
There are only $O_m(1)$ possible families of admissible sets.
Thus all consistency checks satisfy \eqref{eq:treecount} up to logarithmic factors.

On $U\setminus E$ enumerate the nonempty compatible families $\mathcal F$ with $\bigcap_{G\in\mathcal F} S_G\ne\varnothing$.
For every nonempty $\mathcal A\subseteq\mathcal F$, assign the signed term
\[
          (-1)^{|\mathcal F|-|\mathcal A|}
          \mathbf 1_{\bigcap_{G\in\mathcal F}R_G}
\]
to the profile with admissible set $\bigcap_{G\in\mathcal A}S_G$ and the common prescribed values there.

At a given job covered by a family $\mathcal H$, the coefficient for $\mathcal A\subseteq\mathcal H$ is the sum over $\mathcal A\subseteq\mathcal F\subseteq\mathcal H$.
It equals one if $\mathcal A=\mathcal H$ and zero otherwise.
This gives exactly \eqref{eq:mask}.

Apply the trimmed score tests once per resulting profile in the common order of Section~\ref{sec:restrictions}. Process the jobs in $E$ individually, starting from their previous profiles and using the same order.
With each box term store its generating family $\mathcal F$, its subfamily $\mathcal A$, and its profile after these tests. This takes $O_m(1)$ additional words per term. Section~\ref{sec:basechanges} uses these data to compute changes of base.
The resulting signed lists of boxes have total length
\begin{equation}\label{eq:terms}
                       \Ot_{m,\eps}(h \zmax J_*).
\end{equation}
Here $J_*$ is evaluated before this application of the restriction.
All differences needed to retest the scores are constant on each resulting profile, even if the scores of eliminated options vary.

\subsubsection{Orthogonal range queries and updates}\label{sec:range}

For each eligibility set, use as coordinates the finite processing-time entries, the permanent job index, and the differences $\vartheta_{yj}-\vartheta_{ij}$ for all eligible machine pairs.
Store option costs as additive weights.
A fixed-dimensional range tree~\cite[Chapter~5]{range} supports box counts and weighted sums in polylogarithmic time after near-linear preprocessing.
Indeed, an interval decomposes into $O(\log N)$ disjoint canonical intervals of a binary tree on the first coordinate.
Storing the lower-dimensional structures recursively at each node gives the bound.
Conversely, for signed boxes containing a query point, use the same canonical decomposition and sum the weights along the ancestor paths of the point.
An additional ordered coordinate allows selection by binary search.

We build static trees for the full job set and the observed subsets that are needed.
For jobs fixed individually and for the local set $E$, subtract counts and sums using separate smaller trees and add individual contributions as appropriate.
Each new representation replaces the preceding local exclusion set.
We extract the first $h$ jobs of each group by binary search on the ordered pairs using signed counts.
This adds a factor of at most $\Ot_m(h)$ to the representation length.
A point query and an explicit check of the exclusions recover the admissible set of a specified job.

Dummy jobs form $O_m(\log(2p))$ groups indexed by machine and size, excluding individually fixed jobs.
In the first phase all remaining copies in one such group have the same admissible set.
In the second phase we can query them by their differences of $\vartheta$-costs.
The real-job exchange test does not apply to dummy jobs.

At the root we use the explicit job list. For each transition, first complete the main step of Section~\ref{sec:restrictions} on the parent representation. In the case of a coordinate addition this includes extending the sample keys by \eqref{eq:raw} before normalization.
In the first phase we then perform an auxiliary pass. Apply \eqref{eq:mask}, rerun the trimmed score tests and update the bases in the incoming coordinates of this pass. Keep these coordinates unless the rank drops, in which case project to the surviving span.
If the pass decreases the rank or produces a proper sublattice at the same rank, repeat the auxiliary pass. The last pass leaves the lattice unchanged and gives \eqref{eq:terms} in the final coordinates, even at rank zero.

At each restriction the sample keys are classified modulo the surviving lattice in the incoming coordinates before any projection or other linear change. Within each coset we update key differences as in Section~\ref{sec:prune}.
The admissible sets, changes of base and coordinate maps are common to all cosets produced by the restriction. Compute these data once for the entire class through the last auxiliary pass, and share them among the resulting children.
Charge the cost of reading each temporary list to the coordinate system in which it was constructed.
Section~\ref{sec:weight} bounds the number of intermediate steps.
In particular, a terminal dictionary assignment at rank zero has a description of length $\Ot_{m,\eps}(h \zmax)$.

\subsubsection{Representation after changing the objective}\label{sec:seconddata}

At the first dependence, Lemma~\ref{lem:generic} gives a stronger bound even if the rank is positive.
At most $2k$ slots occur in nonsingleton admissible sets. Since each nonsingleton profile is specified by a subset of these slots, there are only $O_{m,\eps}(1)$ such profiles, in addition to $O_m(\zmax)$ singleton profiles.
Each family used in the inclusion--exclusion formula has a common machine.
If the family contains a nonsingleton profile, its nonsingleton profiles come from the constant-size list, and any singleton in the family has a prescribed value at that common machine.
There are only $O_{m,\eps}(1)$ such families. Each remaining family consists of one profile with a singleton admissible set.
Counting the excluded jobs as well, we obtain the improved bound
\begin{equation}\label{eq:terminalterms}
                         \Ot_{m,\eps}(h \zmax).
\end{equation}
To obtain this representation, perform the final sequence of auxiliary passes starting with the active-slot check of Section~\ref{sec:switchphase}. Restriction cannot introduce a new active slot. If the rank decreases, repeat the check with the smaller rank before the next pass.
These are the last applications of Lemma~\ref{lem:guard}.

When the objective changes to $\vartheta$, retain this representation as the initial partition for all subsequent restrictions.
Within each initial profile, horizontal changes for a given pair remain constant, including after coordinate additions.
The original slot-cost differences are also constant.
By \eqref{eq:inverse}, a current cost difference for a pair $i,y$ is affine in $\vartheta_{yj}-\vartheta_{ij}$, as is each earlier cost difference from this phase.
Hence a trimmed score test is a Boolean combination of comparisons of individual pair differences with thresholds.
For each initial profile, collect the thresholds for all records on the current path, all machine pairs and all possible admissible-set sizes.
Treat each equality as a separate cell.
Since the dimension is fixed, the resulting product grid has $L^{O_{m,\eps}(1)}$ cells per profile.
For each possible remaining option set, every test has a fixed outcome on a cell. Thus we can replay the deletions once per cell in the order of Section~\ref{sec:restrictions}, keeping individual arithmetic fixings separate.
Reconstructing the grid from the initial partition at every node avoids multiplying the numbers of cells along a path.
Singletons remain singletons.

To optimize a linear function over the expanded options, compare their scores within each cell.
The lifted vectors are fixed there, and the difference of two costs is affine in the difference of the corresponding $\vartheta$-costs because the common base cancels.
Choose the lexicographically first maximizing pair $(x,y)$ in~\eqref{eq:expand}, using the same label order for every job. The resulting choices partition each cell into $O_m(1)$ boxes.
Counts and sums of individual costs give the optimum, a maximizing vector and the required sums over subsets.
The same procedure minimizes $f$ in \eqref{eq:supports}.
For rank and dependence tests, use one switch for each profile and machine pair and determine the extreme cost differences among its occurrences.
If the extrema coincide, one vector suffices. Otherwise the two vectors also span the vertical direction over the rationals.
The profile switches generate the horizontal lattice, and the joint lattice of \eqref{eq:rho} is needed only in the analysis.
These operations take time bounded by \eqref{eq:terminalterms} up to logarithmic factors and the cost of processing the short explicit lists.
In particular, each terminal prediction from either phase admits a representation of this size grouped by assigned machine and processing time.
The exact indicator identities and the deterministic choice of options ensure that it describes a full assignment.

\subsubsection{Summing changes of base}\label{sec:basechanges}

Write $Y_j^-$ and $Y_j^+$ for the sets before and after a restriction, $a_j^\pm=\min Y_j^\pm$ for their bases, and $v^-_{xj}$ for the old joint vector of option $x$.
To express a sum over a job subset $U'$ relative to the new bases, we must subtract
\[
       D(U')=\sum_{j\in U'}\bigl(v^-_{a_j^+,j}-v^-_{a_j^-,j}\bigr).
\]
We use the whole job set for the dictionary and the subsets of Section~\ref{sec:lines} for the sample table.
At the explicit root we can compute the sum directly. In the first phase, score tests alone determine the new base from the old profile, so one scan of its signed terms suffices. For an exchange restriction, jobs of the same old profile can acquire different bases.

Handle individually fixed jobs and jobs in either local exclusion list separately by point queries, subtracting their union from the range counts. Treat dummy jobs by their machine and size.
On the remaining real jobs, let $I^-_P$ and $I^+_Q$ denote the signed representations of the old and new profile indicators. Discard profiles of total count zero, whose indicators vanish pointwise.
Only pairs with $\varnothing\ne S_Q\subseteq S_P$ and identical prescribed times on $S_Q$ can occur, since options only disappear.
For such a pair let $d_{PQ}$ be the old joint change from $\min S_P$ to $\min S_Q$. It is constant on profile $P$ by Section~\ref{sec:compression}.
The contribution of these real jobs to $D(U')$ is therefore
\[
                \sum_{P,Q} d_{PQ}\sum_{j\in U'} I^-_P(j)I^+_Q(j).
\]
Expand each product by intersecting boxes and multiplying their signs. Each resulting term needs one range count on $U'$ with the exclusions removed.

For a term with generating family $\mathcal F$, let $V(\mathcal F)=\bigcup_{G\in\mathcal F}S_G$. The group prescriptions give one time on each machine of this union. The graph on the union used in \eqref{eq:treecount} is connected, since the sets in $\mathcal F$ have nonempty common intersection. The term's profile set is contained in $V(\mathcal F)$, even after trimming.
Thus the two unions for a contributing pair meet on at least $S_Q$, and the two prescriptions must agree on their entire overlap for the boxes to intersect.

Group the terms in each list by $V(\mathcal F)$. For each of the $O_m(1)$ pairs of intersecting machine sets, sort the two corresponding lists by the prescribed times on their overlap and enumerate only matching pairs. For each match the combined graph is connected. Apply \eqref{eq:treecount} in the coordinates in which the older list was constructed, writing $J_{\rm old}$ for $J_*$ at that time. All switches in the newer generating groups were available then, since the admissible sets only shrink. Repeated machine sets from the two lists have the same prescribed times and can be identified for the count.
For fixed times, the choices of the two families, their labeling subfamilies and the box pieces contribute a factor $O_m(1)$. Hence there are $O_{m,\eps}(\zmax J_{\rm old})$ matches even before filtering by the profile sets. For a one-machine union there are at most $\zmax$ choices of the time.

The same count in the older coordinates bounds the number of groups generating either list, so the two exclusion lists together have size $O_{m,\eps}(h\zmax J_{\rm old})$.
Including sorting, point queries and range counts, the work per subset is $\Ot_{m,\eps}(h\zmax J_{\rm old})$. We perform it once for the class, even when an intermediate pass produces a proper sublattice.

In the second phase, take the common refinement of the old and new threshold grids on each initial profile of Section~\ref{sec:seconddata}. The union of the thresholds still gives $L^{O_{m,\eps}(1)}$ cells per profile. Both bases are fixed on each cell, so counts give the horizontal changes and weighted sums give the affine cost changes. By \eqref{eq:terminalterms} this takes $\Ot_{m,\eps}(h\zmax)$ time per subset.

\subsection{Constructing witnesses for the exchange restriction}\label{sec:detguard}

We now prove the witness assertion of Lemma~\ref{lem:guard}, first for the dictionary and then for the sample table. The argument uses only the incoming bounds of Section~\ref{sec:invariants} and the witnesses from earlier passes, so its late position in the paper creates no circularity.

In the dictionary we can generate all the relevant lists before choosing colors, so we balance the colors on these lists directly. This is not possible in the sample table, where the lists can depend on the colors through earlier assignments and restrictions. There we balance the colors on original boxes and use the structure of the prediction to control the effect of earlier restrictions.

\smallhead{Choosing colors before completing the dictionary}
Run the first phase of the dictionary in Section~\ref{sec:dict}, stopping branches at rank zero or just before changing to $\vartheta$. In each exchange pass, including the last pass at a dependence, save the selected lists of Section~\ref{sec:exchange} for every finite threshold. Save these lists before testing for disjoint groups and empty intersections as in Section~\ref{sec:compression}, and discard a branch on a failed test. This computation uses $C^0$ and is independent of the colors. In particular, choose all bases and resolve all ties during this phase independently of $\vartheta$. The first phase has the same size bound even before proving preservation, since the representation and weight estimates use the structural tests, and a failed test only shortens a branch.

In the processing times and permanent index, working separately for each eligibility set, use rank coordinates and include all nonempty products of dyadic intervals in these coordinates, together with the saved lists, in a family $\mathcal A$.
The dyadic boxes have $\Ot_m(N)$ total incidences, and the list incidences are already charged to the dictionary.
We choose $f_j\in[m]$ so that for $A\in\mathcal A$ and all distinct $a,b\in[m]$,
\begin{equation}\label{eq:detcolor}
 |A_a|\le 3|A_b|+O_m(L),\qquad
                 A_c=\{j\in A:f_j=c\}.
\end{equation}
We color the jobs one at a time. For each ordered pair and set use the potential $(4/3)^{n_a}2^{-n_b}$, where $n_c$ counts the already colored jobs in $A$ of color $c$.
For an incident set the average multiplier over the $m$ choices is $1-1/(6m)$.
Choose a color that does not increase the sum of incident potentials.
The total starts polynomially bounded and never increases, so taking logarithms gives~\eqref{eq:detcolor}.
This costs only polylogarithmic time per incidence, and Appendix~\ref{app:precision} shows that $O(L)$ bits of precision suffice.

Each saved list of size $h_0=\lceil B_0^2\rceil$ has $\Omega_m(h_0)$ jobs of each color.
This exceeds the dictionary bound on the number of exceptional jobs.
Thus for every finite threshold $(c_{Gy},t_{Gy})$ some selected job of color $y$ is regular in the assignment being preserved. Its assigned machine lies in $S_G$, so it is a witness. In particular, the exchange argument of Lemma~\ref{lem:guard} preserves every regular choice of the canonical optimum along its dictionary path. The consistency tests of Section~\ref{sec:compression} cannot discard that path. For example, in the disjoint case~\eqref{eq:disjoint}, witnesses in opposite directions would be distinct since their assigned machines belong to disjoint sets. Exchanging them weakly decreases both loads, and at equality both move to their preferred machines. This contradicts~\eqref{eq:swap}.

We now resume the dictionary using these colors. They determine the fine cost. We can trace the path of any fine-cost minimizer through the previously constructed part of the dictionary, since every relevant list was saved and balanced. This argument works for every choice of the final comparison order.

When choosing samples after completing the dictionary, include the dyadic boxes restricted to each color among the sets to be balanced. The only sampling estimate needed here is~\eqref{eq:detcolsample} for these boxes.
By~\eqref{eq:detcolor} and disjoint dyadic decomposition, counts of any two colors in $S$ on any original box are within a constant factor of one another up to an additive $(1+D_s)L^{O_m(1)}$.
Taking the common refinement in fixed dimension gives the same conclusion for a union of polylogarithmically many boxes.
This use of separate counts for each color permits the construction of $S$ to depend on the completed dictionary.

\smallhead{A local description of each prediction}
For the rest of this subsection, use the Hamming bounds $H_0,H_2$ of Section~\ref{sec:params}. We need one further filter in the dictionary construction. At the last auxiliary pass in the first phase, perform the active-slot check of Section~\ref{sec:switchphase} at its incoming rank, including at rank zero. This bounds the number of nonsingleton groups before that pass by $O_{m,\eps}(1)$, as explained in Section~\ref{sec:seconddata}. When the root already has rank zero, apply a single pass to its singleton groups.
For this pass only, filter each terminal prediction by requiring that, except for at most $H_0$ jobs of its exclusion list $E$, the predicted machine of each job of $E$ belong to all $S_G$ with $j\in R_G$.
The prediction following the optimum passes, since the optimum satisfies Lemma~\ref{lem:guard} on this dictionary path and the prediction differs from the optimum at most $H_0$ times by~\eqref{eq:forecastclaim}. Here the distance proof in Section~\ref{sec:dict} uses only the dictionary exchange argument above.
The test uses point queries on the boxes of this pass, retaining a separate count for each machine omitted by a box. It takes $\Ot_{m,\eps}((1+h_0)\zmax)$ time per prediction.

Fix a real slot $(i,a)$.
Except for $\Ot_{m,\eps}(h_0+H_0)$ jobs, all jobs predicted at that slot belong to a constant number of original box regions on each of which the prediction is a function only of $f_j$ and a polylogarithmic partition of the permanent index into intervals.
On each region the possible predicted machines have fixed processing times there.
More precisely, partition the jobs outside the individual fixings and $E$ by the exact family of regions $R_G$ containing the job in the last pass.
If the prediction uses $i$, all these groups contain $i$ and prescribe $a$ there. There is at most one such singleton group and there are only $O_{m,\eps}(1)$ nonsingleton groups.
The family is nonempty, since the job belongs to its own region. Apart from the excluded jobs, its intersection of machine sets must be nonempty.
To describe the family, first test membership in every nonsingleton region. If some of these contain the job, their common machines have prescribed processing times. Test the singleton regions at these slots. Any further singleton region containing the job would make the intersection empty or disagree with a prescribed processing time. If no nonsingleton region contains the job, it suffices to test the singleton $(i,a)$, since the disjoint-group test rules out the simultaneous presence of another singleton.
Thus a constant number of original boxes suffices to describe the family outside the exclusions.
For jobs of $E$ meeting such a description, membership in at least one generating $R_G$ is required. Except at the $H_0$ filter violations, the predicted option belongs both to this $S_G$ and to the admissible set of the job's own pre-pass group.
Consequently its pre-pass group either is nonsingleton or is one of the constantly many singletons at a prescribed slot of $G$. Each such group contributes $O_m(h_0)$ exclusions.
Also the jobs of $E$ actually predicted at $(i,a)$ come from groups containing that slot.
The individually fixed jobs contribute $O(B_0L^3)$ more exceptions.
These arguments give the claimed local error bound even though the entire exclusion list may be much larger.

Within a fixed family, the post-pass profile is determined by the family and the score tests.
In the second phase the comparisons in Section~\ref{sec:seconddata} are threshold tests on pair differences of $\vartheta$.
For each fixed value of $f_j$ these differences are polynomials of bounded degree in $j$ by the choice of job--option numbers.
Every comparison thus has a bounded number of sign intervals, including equality cases.
Refining the polylogarithmically many tests over all colors gives the claimed interval partition.
The partition is used only in the analysis, so the algorithm requires no root finding.
We use only the resulting description on the sampled jobs. An entry sent to pruning in Section~\ref{sec:observe} differs from its prediction on at most $H_2$ sampled jobs, so these edits are included among the local errors.

\begin{proof}[Proof of Lemma~\ref{lem:detsampleguard}]
We prove the assertion at the current pass under the incoming bounds of Section~\ref{sec:invariants} and the witness assertion for earlier passes. The earlier witnesses already give the exchange conclusion for all preceding passes by the swap in Lemma~\ref{lem:guard}. Once the current witnesses are established, the same two-witness argument as in the dictionary excludes~\eqref{eq:disjoint}.

Consider the $h=\lceil B^2\rceil$ selected jobs of a finite list.
All but $O(BL^3)$ are regular.
Some $i\in S_G$ is assigned to $\Omega_m(h)$ of them, all at the same slot $(i,a_i)$.
Use the local description for that slot.
After ignoring the local errors and refining into boxes and index intervals, some box $\mathcal Q$ contains at least $h/L^{O_{m,\eps}(1)}$ of these jobs with a common color $\alpha$.
Intersect $\mathcal Q$ also with the requirements on processing times in $S_G$ and with $(b_{yj},j)\le(c_{Gy},t_{Gy})$, separating equality into a distinct box as necessary.
Retain one of the resulting boxes containing at least $h/L^{O_{m,\eps}(1)}$ selected jobs of color $\alpha$, and continue to denote it by $\mathcal Q$. Take the two populations to be \emph{all} sampled real jobs in $\mathcal Q$ of colors $\alpha$ and $y$, respectively.
On $\mathcal Q$ the predicted machine for $\alpha$ is $i$, and for color $y$ it is some $x$.
These are fixed slots throughout $\mathcal Q$.
Balance ensures that the color-$y$ population is also at least $h/L^{O_{m,\eps}(1)}$, since
\[
  (1+D_s+h_0+H_0+H_2+BL^3)L^{O_{m,\eps}(1)}=o(h).
\]
If $x\in S_G$, any uncorrupted member of this second population is the required witness.
Suppose henceforth that $x\notin S_G$, so $x\ne i$ and $\alpha\ne y$.

From both populations remove the local errors, all jobs individually fixed so far, and every job whose actual option had score greater than one when any previous or current record was made while that job was regular.
By~\eqref{eq:scoretotal} these last removals cost $O(BL)$ jobs.
The remaining sets $A$ and $C$ consist of jobs assigned to $i$ and $x$, respectively.
All remain regular, by induction for exchanges and because trimmed scores decrease.
In every subbox $\mathcal Q'$ of $\mathcal Q$ we have in both directions
\begin{equation}\label{eq:detpair}
 |A\cap \mathcal Q'|\le O_{m,\eps}(1)|C\cap \mathcal Q'|+E_*,
 \qquad E_*=(1+D_s+h_0+H_0+H_2+BL^3)L^{O_{m,\eps}(1)}.
\end{equation}
We show that all but $O_m(E_*)$ jobs of $A$ still admit $x$, and symmetrically all but $O_m(E_*)$ jobs of $C$ still admit $i$.

We first bound the losses caused by exchanges. Consider any job $u\in A$ losing $x$ by an earlier intersection of regions.
Take a region $R_H$ responsible for this loss.
Regularity gives $i\in S_H$, and $x\notin S_H$.
Its threshold for $x$ is finite since $b_{xu}$ is finite.
The induction hypothesis supplies a witness $w$ assigned to some $s\in S_H$ with $f_w=x$ and
\[
 b_{iw}=b_{iu},\qquad b_{sw}=b_{su},\qquad
                (b_{xw},w)\le (b_{xu},u).
\]
For each fixed $s$ occurring here there is just one possible value $a'$ of $b_{su}$ among all these losses over all earlier exchanges.
For $s=i$ it is fixed on $\mathcal Q$.
For $s\ne i$, a witness with a larger value, assigned to $s$, could be swapped with an $i$-assigned job $u$ having a smaller value. This strictly decreases the load of $s$ and preserves that of $i$, contradicting~\eqref{eq:swap}.

Let $b_x$ denote the common time on $x$ in $\mathcal Q$.
If any such witness for $s$ has $b_{xw}<b_x$, no job of $C$ can have $b_{sj}=a'$, by the strict swap with $w$.
Otherwise take the smallest witness index $w$ for this $s$.
Every lost job under consideration has index at least $w$.
No job of $C$ with $b_{sj}=a'$ can have index at least $w$, since it is distinct from $w$ and the equal-time swap moves the earlier witness to its preferred machine $x$.
In either case all the lost jobs for $s$ lie in one subbox of $\mathcal Q$ empty of $C$.
Equation~\eqref{eq:detpair} bounds their number by $E_*$.
Summing over $s$ bounds all losses of $x$ by earlier exchanges on $A$.
The reverse argument bounds losses of $i$ on $C$.

It remains to rule out losses caused by score tests. If a score test has separated these two slots on either population, consider the first such deletion, including retests.
At that moment there are jobs on both sides retaining both options, since exchange losses were bounded above and both populations are much larger.
Suppose $x$ is deleted at a job of $A$.
Its trimmed score there exceeds $M_2$, whereas the score of $i$ is at most one.
The difference of the two scores depends only on the pair of slots in this first phase, even for a retest, since the common maximum cancels.
At a job of $C$ retaining both options this would give score greater than $M_2-1>1$ to its actual option $x$, a contradiction.
The same argument excludes deletion of $i$ on $C$.
Thus the only losses are the exchange losses already counted.

After the removals, $A$ still contains at least $h/L^{O_{m,\eps}(1)}$ selected jobs of $G$, and none admits $x$.
This contradicts the bound $O_m(E_*)$ and proves the claim.
\end{proof}

This completes the witness assertion of Lemma~\ref{lem:guard} for the table, and hence the exchange step of the induction in Section~\ref{sec:invariants}.

\smallhead{Cost of choosing colors and filtering predictions}
The extra work for the colors is charged to the list incidences in Section~\ref{sec:compression} and the $\Ot_m(N)$ incidences of original dyadic boxes. The last-pass filter takes $\Ot_{m,\eps}((1+h_0)\zmax)$ work per prediction, since there are $O_m(\zmax)$ singleton groups and $O_{m,\eps}(1)$ nonsingleton groups, each with $O_m(h_0)$ exclusions. The representation of Section~\ref{sec:range} gives the required point queries. Pausing and resuming the dictionary therefore preserves the bound in Section~\ref{sec:runtime} up to logarithmic factors.

\subsection{Maintaining the dynamic programming table}\label{sec:edits}

After the first lookup, each table entry is represented by the index of a prediction and a list of at most $H_2$ edits, one for each job on which the actual assignment differs from that prediction. There are three operations to implement. Within a stage we append one batch at a time. Between stages we change the prediction underlying the list. During pruning we update the coordinates of the entry as the admissible sets shrink.

\subsubsection{Single-job changes, exchange tests and ties}\label{sec:rankties}

For each prediction, use the range queries of Section~\ref{sec:range} on the new batch to find one minimum per triple as in Section~\ref{sec:observe}.
Let $t=\lceil H_2\rceil+1$.
On the enlarged sample, compute the predicted loads and costs, the first $t+1$ exchange keys for each assigned group and alternative machine, and the exchange counts described below.
With $h=\lceil B_0^2\rceil$ in \eqref{eq:terminalterms}, this preprocessing costs $\Ot_{m,\eps}((t+1)h \zmax)$ per prediction.
A proposed extension adds at most one change to the previous list.

Consider two real-job groups $(i,a)$ and $(y,b)$ with $i\ne y$, where the first coordinate is the assigned machine and the second the processing time there.
Let $(c,\theta)$ be the minimum key $\kappa_{iy}$ in the first group and $(d',\phi)$ the minimum key $\kappa_{yi}$ in the second, which uses the reverse orientation.
A forbidden exchange in \eqref{eq:swap} exists between these groups if and only if
\begin{equation}\label{eq:conflict}
       c\le b,\qquad d'\le a,\qquad
                   (c<b\ \text{or}\ d'<a\ \text{or}\ \theta<-\phi).
\end{equation}
The two minimum keys witness an exchange if a load comparison is strict.
At equality they minimize the sum of the changes in the fine tie-breaking terms.
An infinite processing time cannot satisfy the two weak inequalities.

For each unordered machine pair fix one orientation and store the opposite groups at points $(b,d',-\phi)$.
For each $(i,a)$ count conflicts by the three disjoint range queries
\[
   \{c<b,\ d'\le a\},\qquad
   \{c=b,\ d'<a\},\qquad
   \{c=b,\ d'=a,\ \theta<-\phi\}.
\]
Given the minima, counting all conflicts in the prediction costs $\Ot_m(\zmax)$.

An edit changes the group a job leaves and the group it joins. Thus $t$ edits affect at most $2t$ assigned groups.
For each affected group, the stored $t+1$ keys and the explicitly added jobs suffice to recompute its minimum, since at most $t$ jobs can leave.
Subtract all previous conflicts incident to affected groups and add the new ones.
For interactions with unaffected groups, query the original data structure and subtract the explicitly listed affected groups.
Compare pairs of affected groups directly.
The update costs $\Ot_m((t+1)^2)$ per proposal, even when the prediction itself fails the exchange test.
The same edit list updates the original loads, both objectives and the subset sums at the root defined below.
Sort proposals by actual horizontal loads, resolving ties first by fine cost and then by the lexicographic order of Section~\ref{sec:observe}.

At the start of a stage, give the surviving assignments on $S$ their lexicographic ranks. This is immediate on the first job. Store the rank of the starting assignment with each of its descendants. Different ranks decide a comparison immediately, since all jobs of $S$ precede every new job in the comparison order. Equal ranks mean that the two proposals descend from the same assignment and hence use the same reference. They can differ on the new jobs only in the union of their two edit lists. Store both the predicted and actual labels at each edit. A scan of this union in permanent index order finds the first difference in $\Ot_m(1+H_2)$ time. Sorting the survivors at the end of the stage therefore supplies the ranks for the next stage within the same bound per survivor, up to logarithmic factors.

\subsubsection{Randomized prediction lookup}\label{sec:randomlookup}

Fix the sample $S$ at the start of a stage. Draw $\lceil CL\rceil$ independent test sets, each including every job of $S$ independently with a common probability chosen as an inverse power of two,
$1/(8H_0)\le\theta\le 1/(4H_0)$. Use fresh randomness independent of the job order. For each test, group the predictions by their restrictions to the test set. Offer each query the first prediction in a fixed dictionary order whose restriction agrees with the query there, if one exists. In test order accept the first offer at distance at most $H_1$ on $S$, listing its disagreements. Discard a query if no offer passes. The answer for a given assignment depends only on that assignment, $S$, the dictionary and the tests, irrespective of the other queries or the order of the remaining jobs.

Condition on the chain of stage boundaries and the initial queries of this stage before drawing the tests. Include also the hypothetical query $\sigma^\star|_S$ whenever the protected assignment exists. A prediction within $H_0$ of a query agrees on one test with probability at least $1-H_0\theta\ge3/4$. Each prediction at distance greater than $H_1$ agrees with probability at most $\exp(-\theta H_1)$. By~\eqref{eq:scales}, $H_1/H_0$ grows faster than any fixed power of $L$. Hence with probability at least $1/2$ on one test a specified close prediction agrees and no far prediction does. In this case even the first matching prediction passes. Repetition and a union bound over the polynomially many queries and stages give the required lookup guarantee except with probability at most $p^{-11}$ for sufficiently large $C$.

Draw one independent array of weights per test and one additional array shared by all intervals of permanent indices in $S$. In each array give the job--option pairs independent uniform weights from $\{1,\ldots,2^{\lceil C' L\rceil}\}$. All weights are independent of the test sets and earlier choices. The fingerprint on a set is the sum of the corresponding weights of the chosen options. For two fixed assignments differing on the set, equality of the sums has probability at most $2^{-\lceil C'L\rceil}$ by conditioning on all but one differing weight. Condition on the chain, the test sets and the initial queries, including the hypothetical protected query when defined. Take a union bound over all query--prediction and prediction--prediction pairs on every test and every interval. There are polynomially many such comparisons, even including intervals never examined. Thus for large enough $C'$ the probability of any false equality over all stages is at most $p^{-11}$. This argument may be applied stage by stage up to the first error. It covers the adaptive interval queries below. Together the two error bounds give the promised failure probability of at most $p^{-10}$.

Sort the predictions by test fingerprint to implement the offers. To check an offer, compare the two fingerprints on $S$ and descend a balanced binary tree of index intervals, skipping equal subtrees. Stop after $\lfloor H_1\rfloor+1$ disagreements or when all have been listed. This uses $O((1+H_1)L)$ interval comparisons. When distinct restrictions have distinct fingerprints, this gives exactly the stated lookup rule. At a differing leaf recover both labels by point queries, correcting for the stored edits.

Use the fingerprints as additive weights in the range trees of Section~\ref{sec:range}, with zero weights outside the relevant set. A scan of the signed terms~\eqref{eq:terminalterms} evaluates a prediction fingerprint on a test or an interval in $\Ot_{m,\eps}((1+B_0^2)\zmax)$ time. For a query, use its previous prediction and correct for its at most $H_2$ edits, indexed once by prefix sums of the weight changes in permanent order. The initial single-job queries are explicit. For $M$ states the total lookup cost at a stage is at most
\begin{equation}\label{eq:randlookupcost}
 \Ot_{m,\eps}\bigl(N+(|\cD|+M)\zmax(1+B_0^2)(1+H_2)\bigr).
\end{equation}
Within the stage the edit list itself gives the distance.

\subsubsection{Updating sums for a single table entry}\label{sec:lines}\label{sec:implsums}

A restriction can change many bases, and adding a coordinate requires rounding at every job. To implement these operations, we store sums on two families of subsets. The first family identifies jobs with large scores. Intersections with the second family recover the sums of the new integer coordinates. The guarantees hold for every admissible choice of the rows and vectors, including those determined by previous queries.

Fix a pruning call with $B=\lceil p^{b_1}\rceil$. Choose a prime $Q_s$ between $C_sB$ and $2C_sB$. Encode the permanent indices by distinct polynomials over $\mathbb F_{Q_s}$ using their base-$Q_s$ digits. Let $D_s'$ bound their degrees. We can take $D_s'=O_{m,\eps}(1)$ using only $Q_s\ge B$ and then choose $C_s>8D_s'$. For each evaluation point take each fiber of the evaluation on the sample and, for each bit of the index, the part of this fiber with that bit set. Include the entire sample as well. This gives $\Ot_{m,\eps}(B^2)$ subsets.

Let $K=\lceil k_*/2\rceil$ bound the number of additions of a coordinate on a path by Section~\ref{sec:weight}. Choose a prime $Q_a$ between $p^\nu$ and $2p^\nu$ for $\nu=b_1/(4K)$ and encode the indices in the same way over $\mathbb F_{Q_a}$ with degree bound $D_a=O_{m,\eps}(1)$. Denote the fiber at argument $x$ with value $y$ by $F_{xy}$. Initially include, for each subset above, its intersections with all sequences of at most $K$ such fibers, with repetitions allowed. The number of subsets, counting all descriptions, is at most
\[
 \Ot_{m,\eps}\left(B^2\sum_{l=0}^K Q_a^{2l}\right)
                  =\Ot_{m,\eps}(B^3).
\]
After $l$ additions, retain the descriptions using at most $K-l$ fibers. The empty sequence always retains the original subsets.

For entry $i$ with surrogate $Y^i$ and each retained subset $U'$, store the exact sums in the current zero-base coordinates
\begin{equation}\label{eq:bucket}
         A_i(U')=(A_i^x(U'),A_i^c(U'))=\sum_{j\in U'}v_{Y_j^i,j},
\end{equation}
together with the sums of actual $\vartheta$-costs. Also store the keys and list of exceptional jobs of the entry.
At the root, evaluate these sums once per prediction using its signed representation. Correcting them for at most $H_2+1$ edits takes $\Ot_{m,\eps}(B^4)$ time per proposal. At any node, one scan of the signed terms per subset suffices to sum the individual maxima of a given support and the individual minimum residuals. Compute changes of base by Section~\ref{sec:basechanges}. All cosets of a class share these computations. Building the static range trees on the subsets takes $\Ot_{m,\eps}(NB^3)$ time per endpoint.

At the creation of a support record let $u_j$ be the score of the actual choice at a regular job and set $u_j=0$ on previously exceptional jobs. Then $u_j\ge0$ and $\sum_j u_j\le B$ by~\eqref{eq:scoretotal}. To get the sum of the $u_j$ on a subset $U'$, compute the surrogate score sum
\begin{equation}\label{eq:scorebucket}
       \frac{1}{b_w}\left(\sum_{j\in U'}\max_{a\in Y_j}wv_{aj}
                                           -wA_i(U')\right)
\end{equation}
and subtract the contributions of the previously exceptional jobs, which are known explicitly.

For any fixed $j$, the total score of the other jobs in its fiber averaged over the $Q_s$ evaluation points is at most $D_s'B/Q_s<1/8$, since two distinct polynomials agree at at most $D_s'$ arguments. Thus for every job of score greater than one, some fiber contains it with other score less than $1/2$. In that fiber, the bit-subset sums exceeding $1/2$ identify precisely its one bits. Decode one candidate per fiber and check its index, fiber membership, regular status and score directly. After removing duplicates store the at most $B$ verified jobs for this record and entry.

At every subsequent restriction test the saved lists of all records and the individually fixed jobs. If a trimmed score causes a job to become exceptional, its score on the actual option exceeded $M_2\ge1$ when that record was created while the job was regular. Lemma~\ref{lem:guard} ensures that the exchange restriction preserves regular choices. This identifies every new exceptional job. Use the permanent index to recover the admissible set and the prediction and edits to recover the actual option.

For each subset $U'$ subtract the common translation $D(U')$ of Section~\ref{sec:basechanges} from \eqref{eq:bucket}.
At every job that is exceptional after the restriction, subtract the remaining difference between its previous surrogate option and the new base.
Its new surrogate contribution is zero.
Every remaining term is now a difference between two surviving options.
The linear change of coordinates therefore gives the new sums exactly, including when the rank decreases.
At a change of objective, use the stored actual $\vartheta$-cost sums, subtract the common new base $\vartheta$-cost sums, and set the contributions of exceptional jobs to zero by subtracting their actual differences.
Update the key by \eqref{eq:restart}.
Even scanning all subsets for each exceptional job takes $\Ot_{m,\eps}(B^4)$ time per entry.
Evaluating one switch requires only polylogarithmic time by replaying the stored transformations on its switch vector, using nearest-integer rounding at each coordinate addition.

\smallhead{Recovering sums of a new integer coordinate}
For the update in \eqref{eq:raw}, write the individual contributions to $f$ in \eqref{eq:supports} as
\[
       f_j(x)=Z'_{xj}-\lambda X_{xj}+\xi C_{xj},\qquad
          f_j^-=\min_{x\in Y_j} f_j(x),\qquad
          z_{ij}=f_j(Y_j^i)-f_j^- .
\]
The residual bound \eqref{eq:residual} at the sample scale $b=b_1$ bounds the oscillation at each job, and \eqref{eq:familyslope} bounds the total excess above the minimum, since $\sum_j f_j^-\ge\beta$ in the chosen coordinates.
For some fixed $C_2$, we obtain
\[
       0\le z_{ij}\le p^{-b_1/2},\qquad
                                   \sum_j z_{ij}\le L^{C_2}.
\]
The average over the $Q_a$ evaluation points satisfies
\[
 \frac{1}{Q_a}\sum_x\sum_y
       \left(\sum_{j\in F_{xy}}z_{ij}\right)^2
 \le \sum_j z_{ij}^2+\frac{D_a}{Q_a}\left(\sum_j z_{ij}\right)^2
 \le p^{-b_1/2}L^{C_2}+D_a L^{2C_2}/Q_a=o(1).
\]
For some $x$ every fiber therefore has total residual less than $1/2$. The same holds on every subset of each such fiber by nonnegativity.

For any subset $V$ whose sums are stored before this addition let
\[
    R_i(V)=\lambda A_i^x(V)-\xi A_i^c(V)+\sum_{j\in V}f_j^- .
\]
For every subset $U'$ to be retained after the addition we have
\begin{equation}\label{eq:roundgroup}
   \sum_{j\in U'} Z'_{Y_j^i,j}
    =\max_{x\in\mathbb F_{Q_a}}\ \sum_{y\in\mathbb F_{Q_a}}
                  \left\lceil R_i(U'\cap F_{xy})\right\rceil .
\end{equation}
Indeed, on any set $V$ the integer sum minus $R_i(V)$ equals $\sum_{j\in V}z_{ij}\ge0$. Every ceiling is therefore a lower bound for the integer sum on its set. For the evaluation with small fiber residuals every ceiling attains the corresponding integer, and the fibers partition $U'$. The maximizing evaluation may vary with the entry and the coordinate. The maximum itself requires only the stored sums. These integer sums determine the new key by \eqref{eq:raw} and the normalized subset sums in the next coordinate system.

In \eqref{eq:roundgroup} each required intersection was stored before the addition. A description with an extra final fiber is used just once for its prefix, so all new sums are recovered in $\Ot_{m,\eps}(B^3)$ time per entry. Even scanning every retained subset for each of the $O(BL^3)$ exceptional or explicitly fixed jobs costs only $\Ot_{m,\eps}(B^4)$. This also covers testing the candidate lists and the coordinate changes. Thus each proposal costs $\Ot_{m,\eps}(B^4)$ per visited node beyond the common work of the class, independently of $\zmax$.

\subsection{Arithmetic and bit complexity}\label{sec:computation}

The dimension of each linear algebra problem depends only on $m$ and $\eps$. We still need to control the bit length of its coefficients and the number of vectors on which we operate. The next lemma states the bounds we use. Its proof is routine apart from the construction of the lifted spaces, where enumerating all relations among at most $2s$ switches would be too expensive. There we subdivide the switch vectors into boxes and combine two boxes at a time.

By \eqref{eq:switchcount}, the total number of switch vectors satisfies
\begin{equation}\label{eq:msum}
 M_{\rm sum}=1+\sum_e m_e\le C_{m,\eps}\bigl(1+W(sR)^k\bigr).
\end{equation}

\begin{lemma}[Cost of the geometric computations]\label{lem:arith}
At a node of either recursion the following hold.
\begin{enumerate}
\item All geometric tests, including the construction of supporting rows and lattice bases, use polylogarithmically many support queries and polylogarithmic additional work per query. The stored coordinates, rows and keys have polylogarithmic bit length.
\item Once the spaces of Lemma~\ref{lem:switches} are available, the tests, temporary deletions, lattice checks and selection of jobs in Lemma~\ref{lem:core} take $\Ot_{m,\eps}((1+B)^2s^6 M_{\rm sum})$ time in addition to the profile scans.
\item The spaces of Lemma~\ref{lem:switches} can be constructed deterministically in $\Ot_{m,\eps}(s^{k_*+11} R^{k_*} W)$ time.
\end{enumerate}
\end{lemma}

Appendix~\ref{app:arith} proves the three parts in order.

\subsection{Running time and success probability}\label{sec:runtime}

\begin{proof}[Proof of Proposition~\ref{th:random}]
Consider one trial of load minimization. After Lemma~\ref{lem:reduced}, use enumeration for $N\le1$ or bounded $p$, since~\eqref{eq:length} then bounds $N$ by a constant. Otherwise apply Section~\ref{sec:dp}.

We first show that the optimum survives. Suppose some feasible assignment has reduced cost at most $B_c$. Lemma~\ref{lem:reduced} gives a reduced optimum satisfying this bound. The canonical fine-cost minimizer $\sigma^\star$ minimizes the load of $r$ by~\eqref{eq:charged}, and each restriction is canonical at its own horizontal loads. Equation~\eqref{eq:forecastclaim} gives a prediction within $H_0$ of $\sigma^\star$.

Assume the events of Lemma~\ref{lem:randomprefix}, the error separation in Section~\ref{sec:separation} and the successful lookups of Section~\ref{sec:randomlookup}. Begin with all options on the first job. If the protected restriction is present at the start of a stage, its reference makes at most $H_2$ errors on the enlarged sample and at most one per new batch. Thus Section~\ref{sec:observe} generates the protected extension at each batch, provided its predecessor survives.

That proposal passes the distance and exchange tests. The canonical tie rule protects it when entries at equal loads are merged. Lemma~\ref{lem:detsampleguard} applies by the sample counts \eqref{eq:detcolsample}, and Lemma~\ref{lem:randomprefix} supplies \eqref{eq:physical} for all comparisons at the endpoint. Section~\ref{sec:prune} thus certifies a strict improvement at the same loads for every deletion. The exact updates of Section~\ref{sec:implsums} implement those tests. The protected restriction therefore survives every pruning step. Induction over the stages gives $\sigma^\star$ at $T$. Restoring the fixed jobs preserves optimality by Lemma~\ref{lem:reduced}.

We next bound the running time, beginning with the cost shared by the entries of a node. Apart from the explicit root list, the work per node, including preparation of its structural children, is at most
\begin{equation}\label{eq:nodebudget}
   \Ot_{m,\eps}\!\left(
    \zmax(1+W)(1+B)^{14}s^{k_*+16}R^{k_*}\right).
\end{equation}
The representation in~\eqref{eq:terms}, including the explicit exclusion lists, has size $\Ot_{m,\eps}(B^2\zmax J_*)$. The switch lists are formed by sorting $O_m(1)$ records per group. Selecting the first $h$ jobs of a group incurs at most another factor $O(B^2)$, and scanning the subsets or performing the temporary deletions incurs at most a further factor $\Ot_{m,\eps}(B^4)$.

For an exchange restriction, Section~\ref{sec:basechanges} bounds the work on the $\Ot_{m,\eps}(B^3)$ subsets by $\Ot_{m,\eps}(B^5\zmax J_{\rm old})$. For a list inherited from a completed first-phase compression, $J_{\rm old}=J_*$ at the parent since the final pass preserved the lattice and coordinates. For intermediate lists we charge each comparison to the pass that built the older list. We share this work across all cosets produced by the restriction. The number of passes on a path is polylogarithmic by Section~\ref{sec:weight}. The corresponding second-phase updates take $\Ot_{m,\eps}(B^5\zmax)$ time in total per restriction.

Beyond these scans, Lemma~\ref{lem:arith} bounds the arithmetic cost by
\[
     \Ot_{m,\eps}\!\left((1+B)^2s^6 M_{\rm sum}
                                  +s^{k_*+11}R^{k_*} W\right).
\]
Using~\eqref{eq:msum} and $J_*=1+W(C_mR)^k$ gives~\eqref{eq:nodebudget}. Each geometric test uses polylogarithmically many scans and each node makes polylogarithmically many such tests. Sorting the entries and evaluating the common losses take additional polylogarithmic time per entry.

At the root use the explicit list of $N$ jobs for all scans, including the first changes of base. By~\eqref{eq:length} this adds at most $\Ot_{m,\eps}(N(1+B)^{14})=\Ot_{m,\eps}(\zmax V_0(1+B)^{14})$ once for the dictionary and once per endpoint.

Write $D_{\max}=V_0p^{\Delta/5}$. By \eqref{eq:nodecount}, the dictionary has $\Ot_{m,\eps}(D_{\max})$ predictions. The same bound applies to the number of surviving states at any endpoint and to the sum of $1+W$ over a single recursion. Selecting the preferred machines and applying the terminal filter in Section~\ref{sec:detguard} are covered by the list and scan bounds above. To generate the permutation, sort independent uniform $4L$-bit keys on the $N$ jobs and abort the trial if any two coincide. This takes $\Ot_m(N)$ time. The probability of a tie is at most $N^2 2^{-4L}$, and conditional on distinct keys the permutation is uniform.

At each endpoint the static subset trees cost $\Ot_{m,\eps}(NB^3)$ to build. Computing the corrections, exchange data and initial subset sums from the signed terms takes $\Ot_{m,\eps}(\zmax(1+B)^6)$ time per prediction by \eqref{eq:terminalterms} and Section~\ref{sec:edits}. At the start of each stage use~\eqref{eq:randlookupcost} with $M=\Ot_{m,\eps}(D_{\max})$ queries. Since $H_2=o(B)$ and $B_0\le B$, this fits within the same bound summed over all predictions and states, plus $\Ot_m(N)$.

Each surviving state generates $\Ot_m(\zmax)$ proposals per batch by \eqref{eq:proposals}. Processing one proposal and each of its visits to a pruning node takes $\Ot_{m,\eps}(B^4)$ time by Section~\ref{sec:edits}. Each proposal follows a single path of polylogarithmic length. Ranking the survivors by the rule of Section~\ref{sec:rankties} costs $\Ot_{m,\eps}(1+H_2)$ per survivor. In particular, the factor $\zmax$ from generating proposals occurs only once.

There are $O(LF_0)$ endpoints. For later use we allow up to $\Ot_{m,\eps}(p^{34\kappa})$ endpoints, since $24\kappa<34\kappa<b_1$. Using \eqref{eq:length}, \eqref{eq:nodecount}, \eqref{eq:nodebudget}, $s=\lceil p^{\alpha_0}\rceil$ and $R\le p^{3\alpha_0}$, we bound the total time, including preprocessing and recovery, by
\begin{equation}\label{eq:totaltime}
    \Ot_{m,\eps}\!\left(n+
        \zmax V_0 p^{\Delta/5+30b_1+(4k_*+20)\alpha_0}\right).
\end{equation}
The excess exponent in~\eqref{eq:totaltime} is smaller than $\eps$ by~\eqref{eq:scales}.

\smallhead{Failure probability and search}
Abort if a test is undefined or the work or path bounds are exceeded. Check eligibility and horizontal capacities on the original instance before returning any assignment. Under the promise, distinct permutation keys, successful lookups, the prefix estimates and error separation ensure success within these bounds. The total failure probability is $o(1)$, hence at most $1/3$ for large $p$.

For each candidate makespan run $O_{m,c}(\log(2np))$ independent trials. Test the best verified assignment against the capacity of $r$. An infeasible bound is never accepted. A feasible bound is rejected only if every trial fails. With fresh randomness this holds conditionally on all earlier tests. A union bound over the $O_m(\log(2np))$ tests of Section~\ref{sec:reduction} gives error probability at most $(2n\pmax)^{-c}$ for a sufficiently large repetition constant. Report failure if no schedule is found. Repetition adds only logarithmic factors.
\end{proof}

\clearpage
\addtocontents{toc}{\protect\newpage}
\section{Derandomizing the dynamic program}\label{sec:derand}

The proof of Proposition~\ref{th:random} used randomness in two places. A random permutation gave the samples and separated the prediction errors, and random tests and fingerprints found a reference for each state. The prices, the construction of the dictionary, the tests for a strict improvement and the bound on the number of states were already deterministic. In particular, the random walk in Section~\ref{sec:cover} served only to prove existence.

\subsection{Which guarantees must be preserved?}

The two uses of the permutation require different guarantees. Pruning compares \emph{all} admitted entries at an endpoint, so the load estimate~\eqref{eq:physical} must hold for every pair of predictions, with arbitrary allowed edits, at every endpoint we use. The argument in Section~\ref{sec:separation}, by contrast, needs to separate the errors of only \emph{one} prediction per stage. The difficulty there is that we do not know which prediction it is.

We therefore allow several sequences of batches from $S$ to $U$. Each must support pruning, but for any possible error set it suffices that one sequence separates it. The reference of each state is fixed before the sequences are tried. Since we can separate every possible error set, the lookup may now depend on the entire initial table, and we need only its coverage and distance guarantees from Section~\ref{sec:observe}.

We run each sequence from the same initial table, then merge the final tables by original loads and prune once at $U$. Only the resulting table is passed to the next stage, so the numbers of sequences add across stages instead of multiplying.

For the rest of the proof the last lexicographic comparison uses the permanent job order, which does not depend on the sequence. Lemma~\ref{lem:fine} and the dictionary guarantee~\eqref{eq:forecastclaim} apply to this order, although the protected minimizer may differ from the one selected in a random trial.

\begin{lemma}[Deterministic samples and batch sequences]\label{lem:physical}
For $N\ge2$, suppose the nonempty filtered dictionary is given by the tree in Lemma~\ref{lem:edit-tree}. Let $\mathcal E$ be one plus its representation size. In $\Ot_{m,\eps}(\mathcal E p^{3b_1})$ time one can construct a chain from a nonempty bottom sample of size at most $\lceil p^{7\kappa}\rceil$ to all $N$ jobs, with a family of batch sequences for each enlargement. There are $\Ot_{m,\eps}(p^{34\kappa})$ endpoints in total, counting repetitions and the initial singleton steps. The following hold simultaneously.
\begin{enumerate}
\item At each enlargement $S\subset U$ above the bottom sample, every pair of dictionary words satisfies~\eqref{eq:lookupbound}. For every set of at most $H_2$ jobs in $U\setminus S$, at least one sequence puts them in distinct batches.
\item The counts of preferred machines satisfy~\eqref{eq:detcolsample} at every endpoint.
\item The load estimate~\eqref{eq:physical} holds at every endpoint for all rows and all pairs of assignments specified in Lemma~\ref{lem:randomprefix}.
\end{enumerate}
\end{lemma}

Sections~\ref{sec:edit-tree}--\ref{sec:stages} prove this lemma, and the proof ends in Section~\ref{sec:physical}.

\smallhead{Why these guarantees suffice}
On the bottom sample, start with all choices for one job and add the remaining jobs in singleton batches, with one reference per initial state. Even the full bottom sample has at most $H_2$ jobs, so the distance test rejects nothing there. The lookup on the first job succeeds for the protected choice by~\eqref{eq:forecastclaim}. At a later enlargement, suppose the table contains $\sigma^\star|_S$. Its lookup must succeed by~\eqref{eq:forecastclaim} and the lookup requirement in Section~\ref{sec:observe}. By the same triangle inequality as in Section~\ref{sec:separation}, the returned prediction makes at most $p^{7\kappa}+H_0\le H_2$ errors on $U$. One sequence separates them. Along that sequence the single-change proposals generate the protected restriction at every batch, and the exchange tests and canonical merges preserve it. By the last two parts of the lemma, the pruning proof applies also to the other sequences and to the final merge, where every entry still has a reference with at most $H_2$ edits even though the entries come from different sequences.

\subsection{How to avoid comparing every pair}

In the proof of Lemma~\ref{lem:randomprefix}, a union bound over the dictionary pairs was enough. A deterministic algorithm cannot simply go through these pairs, since listing them could already exceed the target running time. Even listing the full assignment of each prediction could be too expensive.

Section~\ref{sec:edit-tree} first builds a tree in which the total number of changes between predictions is small. Section~\ref{sec:shortstars} then covers close pairs by stars. For binary words $D,D'$ with center $D_0$ we have $D-D'=(D-D_0)-(D'-D_0)$, so controlling the two edges controls the pair. For distant words we must instead preserve evidence of their distance, since a sample missing most of their disagreements could lead to a bad reference. Section~\ref{sec:one} therefore reserves witnesses of disagreement while balancing signed differences. Section~\ref{sec:stages} uses this construction on successively smaller sets and proves Lemma~\ref{lem:physical}. Finally, Section~\ref{sec:finish} uses the stars a second time to replace the randomized lookup and completes the proof of Theorem~\ref{th:R}.

\section{A dictionary with a short tree of edits}\label{sec:edit-tree}

To compare many predictions without expanding them, we charge the changes between predictions to the same lattice volumes that bound the number of states.

Represent the predictions by a rooted tree. Its root stores an explicit assignment. Each edge lists the jobs on which the child assignment differs from its parent, giving both the old and new choices. After empty subtrees are removed, the leaves store the predictions, and auxiliary vertices may store other assignments. We measure the size of this description by the root length, the number of vertices and the total number of listed changes.

\begin{lemma}[Tree representation]\label{lem:edit-tree}
From the dictionary of Section~\ref{sec:dict} we can build a tree of this form, discarding some predictions in the process. The retained predictions still satisfy~\eqref{eq:forecastclaim}, and retain their original compressed descriptions and the filter of Section~\ref{sec:detguard}. The height is $O_{m,\eps}(L)$. The size is bounded by
\[
 \Ot_{m,\eps}\bigl(N+\zmax V_0 p^{\Delta/5} B_0 R^{k_*}\bigr).
\]
The additional time beyond the dictionary construction is bounded by the same expression times $1+B_0^2$. As in Section~\ref{sec:dict}, the distance guarantee is conditional on feasibility with the reduced-cost promise. The size and time bounds hold also when no prediction survives.
\end{lemma}

The idea is to solve a fractional reference problem at each dictionary node. Along the protected path its rounded solution is close to $\sigma^\star$, and this proximity limits the jobs on which later words still need to change. Section~\ref{sec:noderef} proves this proximity, and Section~\ref{sec:buildtree} uses it to prove Lemma~\ref{lem:edit-tree}.

\subsection{A fractional reference at each node}\label{sec:noderef}

We use the main dictionary nodes after completing their incoming auxiliary passes, and call the explicit root a main node as well. Work at a main node of horizontal rank $k$ with the current regular options, horizontal coordinates $X$ and lattice $\Gamma$. Write
\[
        W=2^k/\det\Gamma,\qquad J_*=1+W(C_mR)^k
\]
with a sufficiently large constant depending on the fixed dimension bound. Put $W=1$ at rank zero. Choose a fractional horizontal vector $\widehat x$ of the regular product in the horizontal part of the dictionary window~\eqref{eq:dictwin}. If none exists, discard this branch. Among fractional assignments with $X=\widehat x$, minimize the \emph{original numerical fine cost} $C^{\rm fine}$, in either phase of the recursion. Use the original costs of the options and the same base translations in $X$ as in the window. The reference problem does not impose the window on the cost.

Writing $X_{ij}$ for the current horizontal vector of option $i$ of job $j$, take an exact optimal dual row $g$. Every optimal fractional assignment uses only minimizers of
$C^{\rm fine}_{ij}-gX_{ij}$ over its regular options.

\begin{lemma}[Few tied jobs]\label{lem:fewties}
At most $k$ jobs have two or more minimizers of $C^{\rm fine}_{ij}-gX_{ij}$ over their regular options.
\end{lemma}
\begin{proof}
Otherwise, take one switch between minimizers at each of $k+1$ distinct tied jobs. A minimally dependent sublist of the horizontal changes has a nonzero integer relation with coefficients bounded by $p^{d+3}$. To see this, extend all but one of the changes in this sublist to a basis of the current horizontal space using available switches. Divide the Cramer determinants by $\det\Gamma$ as in Section~\ref{sec:generic} and use~\eqref{eq:gentrigger}, or use the single zero change at rank zero. The same relation holds on the fine costs. On multiplication by $2Q_1Q_2$, all terms except the combination of individual prices are multiples of $4(NM_p+1)$. The absolute value of that combination is at most $n_{\rm mom}Au(T_*)<M_p$ in the notation of Lemma~\ref{lem:moment}. The moment argument then forces the formal combination of the job--option differences to be zero, which is impossible because the switches come from distinct jobs.
\end{proof}

Mark all jobs tied at this dual row, including any that happen to be integral. Round the marked jobs by a fixed choice among the minimizing options and write $D^{\rm ref}$ for the resulting assignment. On every unmarked job the dual minimizer is unique.

\begin{lemma}[Proximity in the current coordinates]\label{lem:local-lp}
On the path preserving $\sigma^\star$,
\[
        \ds(D^{\rm ref},\sigma^\star)\le H
         := \left\lceil C_{m,\eps} B_0 L^9 J_*\right\rceil .
\]
\end{lemma}
\begin{proof}
The surrogate of $\sigma^\star$ witnesses feasibility of the window test. Ignore the marked jobs and those exceptional for $\sigma^\star$, at most $k+O(B_0L^3)$ jobs in all. On each remaining job where the choices differ, form the horizontal change from $D^{\rm ref}$ to $\sigma^\star$. Its norm is at most $R$. No nonempty sublist sums to zero. To see this, note that each change strictly increases the dual reduced cost, so the fine-cost changes in a sublist with zero total horizontal change would have a positive sum. Reversing the sublist in the actual $\sigma^\star$ would then preserve its original horizontal loads by~\eqref{eq:inverse} and strictly decrease its fine cost. This contradicts optimality, even though $\widehat x$ need not equal the horizontal vector of the protected surrogate.

Before rounding, the horizontal vector of a fractional optimum and that of the protected surrogate are within $2B_0L^8$ in infinity norm by~\eqref{eq:dictwin}. Each ignored job changes the comparison by at most $R$ when using the fractional reference and the protected \emph{surrogate}. Thus the sum of the listed changes has norm $O_{m,\eps}(B_0L^8 R)$. Append $O_{m,\eps}(B_0L^8)$ auxiliary vectors of norm at most $R$ whose sum negates this total. They need not be lattice vectors. The Steinitz rearrangement lemma used in Section~\ref{sec:proximity} puts all partial sums in a cube of radius $O_k(R)$.
Between consecutive auxiliary vectors, and before the first and after the last, the partial sums in each run lie in one translate of $\Gamma$ and are distinct by the zero-sum argument. The covering-radius estimate~\eqref{eq:lowerW} bounds the number of points per run by $O_{m,\eps}(J_*)$, by enlarging the cube by the covering radius and comparing volumes. The same bound holds at rank zero directly. Summing over runs and restoring the ignored jobs proves the result.
\end{proof}

We use this bound to shorten the list of jobs passed down the tree. At any node let $J$ be a supplied list of jobs. We need the values of $D^{\rm ref}$ only on $J$.
For each triple $(i,a,y)$ take the first $H$ real jobs of $J$ with $D^{\rm ref}(j)=i$, $b_{ij}=a$ and $y\ne i$ eligible, ordered by~\eqref{eq:keypair}, or all if fewer. Include $y$ even when it has been removed from the regular options. For dummy jobs in $J$ take the first $H$ for each machine, size and direction of change, ordered by the change in $\vartheta$. Let $J'$ be the union.

\begin{lemma}[Short candidate lists]\label{lem:candidates}
The list $J'$ satisfies
\[
         |J'|=O_m\bigl((\zmax+\log(2p)) H\bigr).
\]
On the path preserving $\sigma^\star$, the word $D^{\rm ref}$ agrees with $\sigma^\star$ at every job of $J\setminus J'$.
\end{lemma}
\begin{proof}
There are $O_m(\zmax)$ lists of real jobs and $O_m(\log(2p))$ lists of dummy jobs, each of at most $H$ jobs. This gives the size bound. For the second assertion, consider a disagreement from $i$ to $y$ at a real job omitted from $J'$. At least one of the first $H$ jobs in the same list is unchanged, by Lemma~\ref{lem:local-lp}. Exchanging the two jobs gives~\eqref{eq:swap} in the complete optimum, a contradiction. For dummy jobs the load changes cancel and the individual prices give a strict improvement. These tests need only the jobs in $J$, since the proximity bound controls \emph{all} disagreements.
\end{proof}

\subsection{Constructing the tree}\label{sec:buildtree}

\begin{proof}[Proof of Lemma~\ref{lem:edit-tree}]
We first finish the original dictionary, including the choice of colors, and keep its geometric nodes and terminal filters. The pass described next changes none of its regular option sets, lattices, windows or geometric restrictions. It starts with an arbitrary eligible root word and all jobs in $J$.
At a nonterminal dictionary node replace the inherited word on $J$ by $D^{\rm ref}|_J$, leaving the rest unchanged. Store the changes on one edge, compute $J'$ and pass the resulting word and $J'$ to every child. The word is maintained by changes and reversals, without copying all $N$ choices at an edge. The lists $J$ and $J'$ affect only the word, so the reference LP at every node still includes all jobs. By Lemma~\ref{lem:candidates} and induction, along the protected path the inherited word agrees with $\sigma^\star$ outside $J$.

At a terminal node with prediction $D'$, first write $D'|_J$ on $J$ by point queries, leaving the inherited choices elsewhere. Compare the resulting word with $D'$ on the entire reduced instance. If they differ on more than $\lceil H_0\rceil$ jobs, discard this leaf. Otherwise record the remaining changes on a final edge, so the leaf word is exactly $D'$. The protected leaf passes because outside $J$ the inherited word agrees with $\sigma^\star$ and $\ds(D',\sigma^\star)\le H_0$. In particular this additional filter leaves the sample exchange proof unchanged.

\smallhead{Oracles and work}
The reference LP uses the fixed-dimensional optimization and separation procedures of Appendix~\ref{app:oracles} on the sum of the convex hulls of the pairs $(X_{ij},C^{\rm fine}_{ij})$. As described there, one can find a point in the horizontal window, minimize cost above it, and find a dual supporting row at the optimum with a polylogarithmic number of support calls. The existence of the row follows from LP duality, also on a boundary fiber. Explicitly, if $\widehat c$ is the optimum at $\widehat x$, find $g$ with
\[
 c-gx\ge \widehat c-g\widehat x
 \quad\text{for every $(x,c)$ in this convex sum}.
\]
Minimizing the left side gives a separation oracle. The bit bounds of Appendix~\ref{app:oracles} apply since the numerical fine costs have a polynomially bounded common denominator.
On a profile in the first phase, $X$ differences and $C^0$ differences are constant, so the comparisons for maximizing a support are affine threshold tests on the individual $\vartheta$ differences. The same statement holds on the refined cells in the second phase. The range trees of Section~\ref{sec:compression} thus evaluate each support by a scan of the signed terms with a polylogarithmic overhead, just as in Section~\ref{sec:seconddata}. Use the static trees for all jobs with both costs as weights, and auxiliary trees on the explicit exclusions to subtract their counts and weights. Build a point-query structure on the signed terms of the node by the canonical decomposition in Section~\ref{sec:range}. After finding $g$, one point query, the stored coordinate maps and a constant number of comparisons per requested job give its rounded choice. We need no explicit fractional decomposition. Sorting the supplied jobs and forming $J'$ take nearly linear time in $|J|+1$.

Traverse the tree in depth-first order, storing the current word by indicator weights for each assigned machine on the original range trees. A change and its reversal take polylogarithmic time. At a terminal comparison the number of agreements in any interval of indices is the sum, over the labels, of the corresponding indicator weights on the matching signed terms of $D'$, with the explicit exclusions corrected and the dummy groups treated separately. For each leaf build a temporary range tree weighted by the current labels on the union of its exclusions and explicit fixings. Subtract its counts in each box query and count agreements on these explicit jobs separately by prefix counts. These data are fixed until all differences for that leaf are listed. The point-query structure on the signed terms also supplies the values $D'|_J$ and the new choices at the reported differences. By~\eqref{eq:terminalterms} the setup, apart from writing $J$, takes $\Ot_{m,\eps}((1+B_0^2)\zmax)$ time. Binary search on successive suffixes therefore reports the final changes or detects failure in $\Ot_{m,\eps}((1+H_0)(1+B_0^2)\zmax)$ time per leaf. In fact one can first count agreements on the entire instance and skip failed leaves.

The explicit root is charged once. The incoming list at a nonroot node has size at most the output bound at its parent. There are only polylogarithmically many structural children per dictionary node by the grid bound and~\eqref{eq:classcount}, with no branching on lattice cosets. By~\eqref{eq:terms} and~\eqref{eq:terminalterms}, every nonroot LP scan and point-query setup costs
$\Ot_{m,\eps}(\zmax(1+B_0^2)J_*)$ at the current node. In particular no LP scan is repeated separately for each member of the supplied list. Using~\eqref{eq:nodecount},
\[
 \sum_{\text{main nodes}} J_*
  \le O_{m,\eps}(R^{k_*})\sum_{\text{main nodes}}(1+W)
  \le \Ot_{m,\eps}(R^{k_*} V_0 p^{\Delta/5}).
\]
Thus the total edge length is
\[
 \Ot_{m,\eps}\bigl(N+\zmax B_0 R^{k_*} V_0 p^{\Delta/5}\bigr).
\]
The extra work including terminal comparisons is
\[
 \Ot_{m,\eps}\bigl(N+\zmax B_0(1+B_0^2) R^{k_*} V_0 p^{\Delta/5}\bigr).
\]
Both estimates fit within the slack of~\eqref{eq:totaltime}. The recursion has depth $O_{m,\eps}(L)$, and there are at most two additional edges per terminal, which gives the height bound.
\end{proof}

\section{Covering close pairs of predictions by stars}\label{sec:shortstars}

We next cover close pairs of predictions by stars. A star consists of one center word and a set of other words, called leaves. Its radius is the largest Hamming distance from the center to a leaf. We require every close pair to occur together in some star. This lets us compare a pair by adding or subtracting just two comparisons with the center. We use the same construction for lookup in Section~\ref{sec:exactlookup}.

In this section all input cardinalities are bounded by $p^{C_0}$ for a fixed $C_0$.
For any integer $1\le h\le p^{b_1/4}$ put
\[
 q=\lceil hL^4\rceil,\qquad F=qL^3,\qquad r=\lfloor F/2\rfloor .
\]
The words considered here may use all machine and dummy labels,
or any fixed projection of these labels, including a binary one.
We assume $p$ sufficiently large.

\begin{lemma}[A family of partitions]\label{lem:starpart}
There is a deterministic family of partitions of the coordinates
into $q$ labeled buckets each. Buckets may be empty. A test consists
of one partition and one bucket. Write $A(b,c)$ for the fraction
of all tests on which words $b,c$ agree throughout the bucket.
Every pair agrees on an empty bucket.
There are $\Ot(h^4)$ tests, with
\begin{equation}\label{eq:starfar}
 \ds(b,c)\ge r\quad\Longrightarrow\quad
 A(b,c)=O(L^{-2})\le 1/16.
\end{equation}
Every pair of distance at most $h$ disagrees on at most $h$
buckets of any one partition.
\end{lemma}
\begin{proof}
Take a prime $Q$ between $FL^3$ and $2FL^3$,
found by sieving. Use the base-$Q$ digits of each permanent
coordinate index $j$ as coefficients of a polynomial $P_j$
over $\mathbb F_Q$. These polynomials are distinct and have
degree at most $n_{\rm deg}=O(L)$. Split the field into $q$
intervals with sizes differing by at most one, in the order
of its integer representatives. Each triple $(x,u,v)\in\mathbb F_Q^3$
partitions the coordinates by the interval containing
$uP_j(x)+v$. We count all $q$ buckets even when $u=0$ and the map is constant. Thus there are $Q^3q$ tests.

Fix $r$ disagreements. Averaging over $x$, the expected number
of pairs of these indices with equal evaluations is at most
$n_{\rm deg}\binom r2/Q$. The fraction of $x$ yielding fewer than $r/2$
distinct evaluations is therefore $O(n_{\rm deg}r/Q)=O(L^{-2})$.
Otherwise the affine images of the distinct evaluations are
pairwise independent and uniform under uniform $(u,v)$.
In any fixed interval their count has mean at least $r/(4q)$
and variance at most the mean. The probability of zero occupancy
is at most $4q/r$ by Chebyshev's inequality. This proves
\eqref{eq:starfar}. The last claim follows because each coordinate
belongs to a single bucket. All averages here are over enumerated
finite sets.
\end{proof}

\begin{lemma}[Removing a large neighborhood]\label{lem:starpeel}
In a group $G$ of words call $b\in G$ a pivot if
\[
                  \sum_{c\in G} A(b,c)\ge |G|/8.
\]
For a pivot, at least a fraction $1/16$ of the group
is within Hamming distance $r$ of it. Form the star centered
at the pivot with all other members within distance $r+h$ as
leaves. Remove the members at distance at most $r$, including
the pivot. Every pair of distance at most $h$ in $G$ that loses
an endpoint in this step is covered by this star.
\end{lemma}
\begin{proof}
By \eqref{eq:starfar}, the contribution from partners at distance
greater than $r$ is at most $|G|/16$. Each remaining
partner contributes at most one. The covering assertion follows
by the triangle inequality. The star has radius at most
$r+h\le F$.
\end{proof}

\begin{lemma}[Parallel lists of stars]\label{lem:shortstars}
Given $M$ words on $n'$ coordinates, one can construct a list
of stars with centers and leaves from the input. Every edge has
Hamming length at most $F$. Every two words of Hamming distance
at most $h$ occur together in some star. Each word occurs in
$\Ot(h)$ stars.
Suppose a rooted tree $T$ supplies an initial word and a list
of label changes on each edge, of total length $N_{\rm edit}$. Mark the
vertices that supply the input words. The construction, including
the lists of differing coordinates and their two labels for every
star edge, takes
\[
          \Ot\big((1+n'+|T|+N_{\rm edit}+M)h^{6}\big)
\]
time. Equivalently the words may be given by an initial word,
a sequence of single-coordinate changes and markers.
\end{lemma}

\begin{proof}
Empty input is immediate. Repeated words may be given distinct
markers. Let
\[
        k=\lceil(2C_0+b_1+3)L\rceil,\qquad N_{\rm list}=kh+1 .
\]
For large $p$ we have $N_{\rm list}\le q$.
Maintain $N_{\rm list}$ separate lists of groups, numbered from $0$ to $N_{\rm list}-1$.
Within each list the groups are disjoint. Initially each list
contains the whole input as one group. A round has two parts.

\smallhead{Removing large neighborhoods}
Apply Lemma~\ref{lem:starpeel} to each group until no pivot remains,
outputting its stars. This uses at most $O(\log(2M))$
passes per initial group of the round, since every removal reduces
the group by at least the indicated fraction. Each word therefore
occurs in $O(kN_{\rm list}\log(2M))$ stars altogether.

\smallhead{One partition for all the lists}
Let $\Psi$ be the sum of $|G|^2$ over the remaining groups of
\emph{all} lists. Choose one partition common to all the lists
and a single cyclic shift $s\in\{0,\ldots,q-1\}$.
In list $l$, split each group by the restriction of its words to
bucket $(s+l)\bmod q$. The average new sum of squares over a
uniform partition and a uniform shift is at most
\[
  \sum_G\ \sum_{c,c'\in G} A(c,c')\le \Psi/8 .
\]
Indeed the sum of squares counts agreeing ordered pairs within
each group, and each list marginally uses a uniform test.
Enumerate the choices and take one attaining the bound. This
finishes the round. After $k$ rounds the sum of squares is at
most $N_{\rm list}M^2\,8^{-k}<1$, so there are no groups.

Fix an input pair at distance at most $h$ not yet covered.
In each list where the pair is still together, no pivot removal
can have separated it. In one splitting step, at most $h$ of
these lists can separate it, since the lists inspect distinct
buckets of the \emph{same} partition. Therefore after $k$ rounds
an uncovered pair would still be together in at least
$N_{\rm list}-kh=1$ list, a contradiction. The number of lists stays $N_{\rm list}$
regardless of the number of rounds.

\smallhead{Exact operations on words}
Traverse $T$ in depth-first order, undoing changes on return.
This gives at most $2N_{\rm edit}$ changes. Build a persistent binary
interval tree on the coordinates of the initial word, padding
to a power of two. Use the label as the identifier of a leaf.
At each depth, assign a unique identifier to each distinct ordered
pair of child identifiers, using a balanced search tree. Store
both children with the identifier. A change affects at most one
root path. Thus all marked versions are built in
$\Ot(1+n'+|T|+M+N_{\rm edit})$ time.
Equality of identifiers at the same interval is equivalent to
equality of the corresponding strings, by induction.
Descending only into unequal children lists the first $l$
disagreements, or certifies that there are fewer, in
$\Ot(1+l)$ time. The two labels at each disagreement are read at
the leaves. In comparisons against a pivot stop after $r+h+1$
disagreements, so the cost is $\Ot(1+F)$ per tested word.

For a given bucket, ignore changes outside it and use a common
fixed symbol for all coordinates outside it in the initial word.
The resulting root identifiers at markers are exact names for the
restrictions. Compute these names once for every test. For each
group and test, sorting the names gives both the sum of squared
frequencies and, for each word, its number of agreeing partners.
Summing the latter over tests computes all pivot scores.
To evaluate the splitting choices, sum the squared frequencies
of the test prescribed in each list over the groups of that list.
No operation enumerates pairs of words.
There are $Q^3q=\Ot(h^4)$ tests and shift choices.
Including the $N_{\rm list}$ lists, all rounds and pivot passes, and even
charging the capped comparison cost for every incidence and
every test, gives the stated bound.
\end{proof}

We will apply the lemma to the restrictions of the words to several sets $V$ of coordinates. If each coordinate belongs to at most $L^{O(1)}$ sets, the same time bound holds up to logarithmic factors for all nonempty sets together. Here we need the star assertion for every pair of restricted words, and allow intermediate words as extra vertices. Traverse $T$ once
and distribute the initial labels and the individual changes to
all incident sets in traversal order, applying any specified label
projection. In each set record one marker initially and one after
each change. All genuine restricted words occur among these
versions. The total number of initial positions, changes and
markers is $\Ot(n'+N_{\rm edit})$, since every nonempty set contains a
coordinate. This proves the claim using the sequence version of
Lemma~\ref{lem:shortstars}. The time to list the sets and their
incidences is additional.

\section{Simultaneous control of signed sums and Hamming distances}\label{sec:one}

We now give the deterministic sampling step, which Section~\ref{sec:stages} applies to successive sets of remaining jobs. The step has a nominal rate $x$, which we distinguish from the actual fraction of jobs selected. All coordinates, boxes and pairs of words use the same nominal rate.

\subsection{The sets to be controlled}
We first list the words and sets on which the sample must be accurate. For each real eligibility pattern take all nonempty canonical dyadic boxes of processing times and permanent index, using ranks to handle ties. Take the corresponding boxes for dummy jobs, separately by machine. Generate the boxes by enumerating the tuples of dyadic ancestors of each job and sorting by tuple. For each box and each subset $I$ of the option labels $\{0,\ldots,m\}$ project a prediction $D$ to the bits $\mathbf1_{\{D(j)\in I\}}$ on the box. The size of a dummy job is part of the job data, not of the label. We call the resulting family of words a \emph{binary system}. For distance estimates we also include the full unprojected words on the whole job set. In each system build a balanced binary tree of its job indices down to singletons and include the restrictions to all its nodes. Each job is in $L^{O_m(1)}$ systems including these restrictions. The trees can be fixed once, then intersected with any current set of jobs. As additional counting constraints take all the sets needed for \eqref{eq:detcolsample}, and the whole job set.

Write $\mathcal E$ for one plus the size of the tree in Lemma~\ref{lem:edit-tree}. In each system we use the sequence of versions obtained at the end of Section~\ref{sec:shortstars}. Its markers include the restrictions of all predictions, possibly with extra words. The sum over systems of their domain sizes, numbers of markers and numbers of changes is $\Ot_{m,\eps}(\mathcal E)$. Fix the markers for the entire sampling step, even as some positions are removed. Every version at a parent node restricts to a version at each child, since they come from the same traversal. We need not identify which marker represents each prediction in each system, since it suffices that every relevant pair is present when the constraints are proved.

For a pair in a system write $d_Z$ for its Hamming distance on positions in $Z$, and in a binary system let $a_Z$ be the sum of the first word minus the second on those positions. Define
\[
 f=\frac1{\lceil p^\kappa\rceil},\qquad t=\lceil p^{5\kappa}\rceil,\qquad
 \lambda_s=p^{-b_1/10},\qquad \eta=\frac{L^{-A_*}}{\lceil p^{b_1/10}\rceil}.
\]
Here $A_*$ is a sufficiently large fixed integer chosen in Section~\ref{sec:stages}. In this section and the next, $O(1)$ in an exponent of $L$ stands for an absolute constant, independent of $m$, $\eps$ and $A_*$. The explicit powers of $L$ that remain are choices of parameters.

\begin{lemma}[One sampling step]\label{lem:sample}
Given a set $Y$ of jobs and a rational rate $f\le x\le1/2$ of polylogarithmic bit length, one can choose $Y_x\subseteq Y$ deterministically such that, for an absolute constant $c_0$, simultaneously
\begin{align}
 x d_Y &\le L^{c_0}(d_{Y_x}+t),\label{eq:below}\\
 d_{Y_x} &\le L^{c_0}(x d_Y+\eta^{-2}),\label{eq:above}\\
 |a_{Y_x}-xa_Y| &\le L^{c_0}(\eta x d_Y+\eta^{-1}).\label{eq:signedstep}
\end{align}
The distances in these inequalities are computed for an arbitrary pair in any system. The third bound applies to the binary systems. For every counting constraint $C$ we also have
\begin{equation}\label{eq:countstep}
 \big|\,|C\cap Y_x|-x|C\cap Y|\,\big|
       \le L^{c_0}\bigl(1+\sqrt{x|C\cap Y|}\bigr).
\end{equation}
The time is $\Ot_{m,\eps}(\mathcal E p^{3b_1})$. The same claims at $x=1$ hold by taking $Y_x=Y$.
\end{lemma}

The two distance bounds play different roles. The lower bound \eqref{eq:below} allows a prediction chosen on the sample to be used on the larger set. The upper bound \eqref{eq:above} controls how much signed error a new piece can contribute before it has been completely processed.

The rest of this section proves Lemma~\ref{lem:sample}. The construction has three steps. We first build the fixed lists of Section~\ref{sec:static}. In each round of Section~\ref{sec:mandatory}, we then add the pivot lists for the current residual set, balance all lists when choosing offsets, select a partition and reserve its indicated buckets. After the last round we fill from the remaining jobs. The following rounding procedure is used both for the offsets and for this fill.

\subsection{Balancing listed sets}\label{sec:rounding}
All uses below share one rounding procedure. In a single round let each available job have an independent uniform field offset. For every specified test, membership of a job is determined by its offset, with the same probability $\theta$ for every available job. This probability can depend on the test. A test on a list $C$ of distinct available jobs counts the members selected by it. We can deterministically impose on all polynomially many list--test combinations
\begin{equation}\label{eq:round}
       |X-\mu|\le L^2(1+\sqrt{\mu}),\qquad \mu=\theta|C|.
\end{equation}
We will also use a single independent Bernoulli decision per job of rational mean $\theta$, with the same conclusion.

We make the decisions by the method of conditional expectations. For $\mu>0$ let $b=\lceil\sqrt\mu\rceil$, take $u=\lceil\mu+L^2 b/2\rceil$, $l=\lfloor\mu-L^2 b/2\rfloor$ and $\delta=1/(4b)$. Use $(1+\delta)^{X-u}$ and $(1-\delta)^{X-l}$ as upper and lower estimators. A violation of \eqref{eq:round} makes one at least one. Their expectations are at most $\exp(-\Omega(L^2))$, since $\mathbb E(1\pm\delta)^X=(1\pm\theta\delta)^{|C|}$, $\mu\delta^2\le1/16$ and $|\log(1\pm\delta)\mp\delta|\le\delta^2$. Zero means are immediate. We minimize the sum of conditional expectations one job at a time. Only the terms incident to the job are needed. For each of them we store the selected and undecided counts, so that its current value is a product of powers of two positive rational bases. The average over the next decision equals the old value. Initially the total is less than $1/4$ for large $p$. Appendix~\ref{app:precision} shows that $O(L)$ bits of precision suffice to keep it below one.

The work is polylogarithmic per incidence and possible value of the offset.

A round takes a subset of the remaining jobs. Suppose we use $O(L)$ rounds, then one final fill. If the chosen tests have rates $\theta_i$, write $z=1-\prod_i(1-\theta_i)$ for the combined rate. For a list of $n'$ jobs available when it is introduced, suppose every round from then on obeys \eqref{eq:round} on its still available positions. Its final count differs from $z n'$ by at most
\begin{equation}\label{eq:multi}
                   L^5(1+\sqrt{z n'}),
\end{equation}
where $z$ uses only the rounds starting at its introduction. To see this, note that each round multiplies the preceding error by $1-\theta_i$ and adds a new error of at most $L^2(1+\sqrt{z n'})$, since $\theta_i\le z$. This calculation holds for adaptively chosen tests. In particular it uses their exact rates even when interval sizes in a field partition differ by one.

\subsection{Static lists for signed differences}\label{sec:static}
To control signed differences, we apply Lemma~\ref{lem:shortstars} in each system to the words restricted to $Y$, with
\[
                       h=\lceil\eta^{-2}/x\rceil .
\]
For sufficiently large $p$, $h\le p^{b_1/4}$, since $b_1/5+\kappa<b_1/4$. Put the disagreement set of each star edge on the list of constraints, splitting the disagreements into the two signs in a binary system. Include the counting constraints at the start. We will ensure \eqref{eq:multi} with $z=x$ for all these lists.

The edge lengths are at most $F\le 2hL^7$. Thus each sign has error at most $L^{O(1)}\eta^{-1}$ and the observed length of an edge is at most $L^{O(1)}\eta^{-2}$. For any two words at distance at most $h$ on $Y$ in the system, subtract their signed comparisons with a common center. This bounds the signed error by $L^{O(1)}\eta^{-1}$. The triangle inequality bounds the observed distance by $L^{O(1)}\eta^{-2}$.

We reduce an arbitrary pair to close pairs by splitting its positions. Start at the specified node of its job tree and split a node if the distance of the pair there on $Y$ exceeds $h$. At any depth at most $d_Y/h$ nodes split, so there are at most $1+O(L)d_Y/h$ terminal nodes. Their position sets are disjoint. Sum the close-pair bounds on these nodes, using $1/h\le x\eta^2$. This proves \eqref{eq:above} and \eqref{eq:signedstep}. Equation~\eqref{eq:countstep} follows directly from \eqref{eq:multi}. It remains to realize the list estimates together with \eqref{eq:below}.

\subsection{Reserving positions to witness large distances}\label{sec:mandatory}
We must still ensure that distant words remain distant on the sample. To this end we construct $Y_x$ by first reserving some positions and then filling from the remainder. All systems share the choices of positions. We prove at each node the implication
\begin{equation}\label{eq:hit}
        d_{Y_x}\le t\quad\Longrightarrow\quad d_Y\le 11r_0+t,
\end{equation}
with $r_0=O((t/x)L^{15})$ as specified below. The proof uses the same parallel lists as the star construction, except that the inspected buckets now become part of the sample. If two words differ on few sampled positions, some list keeps them together until one of them is removed with a pivot, and this will force them to be close.

Choose $K=\lceil C_1 L\rceil$ with $C_1$ a sufficiently large fixed constant, $N_{\rm list}=Kt+1$, and set
\[
 q=\lceil (t/x)L^6\rceil,\qquad r_1=q L^3,\qquad
 q_0=q L^6,\qquad r_0=q_0 L^3.
\]
Thus $r_0=O((t/x)L^{15})$.
Use a prime $Q$ in $[r_0 L^3,2r_0 L^3]$. The proof of Lemma~\ref{lem:starpart} gives the following more general estimate at either number $q'$ of buckets. Use $x'P_j(x')+c_j$ in place of $P_j(x')$, where $x'$ is the evaluation point and $c_j$ is any fixed offset. Omit the affine multipliers $u=0$. For distances at least $r'$ the agreement fraction is
\begin{equation}\label{eq:arbhash}
             O\bigl(L r'/Q+q'/r'\bigr).
\end{equation}
Indeed two evaluation polynomials have a nonconstant difference before the offsets, so no offsets can make them identical. The degree is $O(L)$. Conditioning on $u\ne0$ costs at most a factor $Q/(Q-1)$. In particular for $(q',r')=(q_0,r_0)$ or $(q,r_1)$ the bound is at most $1/16$.

In every system start $N_{\rm list}$ lists, each with the whole set of markers as one group. Initially no jobs are reserved. We repeat the following round $K$ times, writing $Z$ for the positions of $Y$ that remain at its start. Distances and tests during the round use only $Z$ in the corresponding system.

\smallhead{First identify the constraints}
In each group use the auxiliary $q_0$-bucket family with zero offsets. While a pivot has agreement sum at least $|G|/8$, remove every word at distance at most $r_0$ from it. At least $|G|/16$ are removed by \eqref{eq:arbhash}. \emph{Before} removing them, for each member of the current group record the first $\min(d,10r_0)$ differences from the pivot, where $d$ is its distance on $Z$. Add these lists to the counting requirements of this and every subsequent round, including the fill. They are lists of positions still available at their introduction.

In a remaining group, fewer than $|G|/4$ partners of any member have distance at most $r_1$. Indeed such partners agree in at least a $1-r_1/q_0\ge1/2$ fraction of auxiliary tests. Consequently for the $q$-bucket family, \emph{whatever its offsets}, the sum of agreement fractions over partners of each word is at most $(1/4+1/16)|G|$. This separation of the two families is what permits the next choice of offsets to depend on the new lists.

\smallhead{Then choose a common partition}
For each available job choose a fresh offset $c_j$ by Section~\ref{sec:rounding}. Impose \eqref{eq:round} on the remaining part of every list already specified, for every triple $(x',u,v)$ with $u\ne0$ and every cyclic block of $N_{\rm list}$ consecutive buckets among the $q$ buckets. For a fixed triple and block, independent uniform offsets give independent membership with probability equal to the block's number of field elements divided by $Q$. This works for the whole block in one test.

For these fixed offsets, choose a single triple and cyclic shift minimizing the sum of squared group sizes after splitting, summed over \emph{all systems and lists}. As in Lemma~\ref{lem:shortstars}, list $l$ splits on the names of the restrictions to bucket $(s'+l)\bmod q$ for the chosen shift $s'$. The sum of squares drops by a factor at least two by averaging, because each list marginally uses a uniform test. Reserve all jobs in the resulting block of $N_{\rm list}$ buckets on $Z$, whatever lists are empty. These jobs leave $Z$ for all systems. The groups already formed by the splits are retained. The initial sum of squares is polynomial in $p$, so the choice of $C_1$ ensures that no group remains after $K$ rounds.

\smallhead{Fill to the nominal rate}
Each reservation has nominal rate at most $2N_{\rm list}/q$. Thus the combined reserved rate $z_0$ is at most $2KN_{\rm list}/q=O(x/L^4)<x/4$. After the last round, use \eqref{eq:round} on all lists for a Bernoulli fill with rate $(x-z_0)/(1-z_0)$, choosing the decisions deterministically. The combined rate from the start is exactly $x$. Its value from the introduction of any additional list lies in $[x/2,x]$. All these rates have polylogarithmic bit length.

\smallhead{Why a close observed pair was close before sampling}
Fix a pair in one system with $d_{Y_x}\le t$. In any round where they are together at a pivot removal and one is removed, its distance from the pivot on the then available jobs is at most $r_0$. Its list has at most $2xr_0$ selected positions by \eqref{eq:multi}. If the other member had distance at least $10r_0$ from the pivot there, its list would have at least $4xr_0$ selected positions. Indeed $xr_0\ge tL^{15}$, so the error in \eqref{eq:multi} is $o(xr_0)$. The triangle inequality on the selected positions of that residual set would give distance at least $2xr_0>t$. Therefore the other distance is less than $10r_0$. By the triangle inequality the pair has at most $11r_0$ differences on the then available positions. The jobs reserved before that round contribute at most $t$ further differences.

Such a removal must occur in some list. Otherwise each round can separate the pair in at most $t$ lists since all the distinct buckets used by the lists are included in $Y_x$. At least $N_{\rm list}-Kt=1$ list would still contain the pair, contradicting exhaustion. This proves \eqref{eq:hit}.

Finally split the binary tree of positions only at nodes where the distance on $Y_x$ exceeds $t$. As before there are at most $1+O(L)d_{Y_x}/t$ terminal nodes. Summing their bounds gives \eqref{eq:below}.

\smallhead{Cost of the step}
Let $a=\lceil t/x\rceil\le O(p^{6\kappa})$. The field sizes, radii, bucket counts and number $N_{\rm list}$ of parallel copies in the reservation procedure are all $\Ot(a)$. At the start of each round rebuild restriction names on the residual sets using the fixed markers. This also works for the auxiliary tests. By the frequency computations in Lemma~\ref{lem:shortstars}, the group operations take $\Ot_{m,\eps}(\mathcal E a^6)$ time, including the choice minimizing the global sum of squares. The static edge lists have $\Ot_{m,\eps}(\mathcal E h^2)$ total incidences, and the pivot lists have $\Ot_{m,\eps}(\mathcal E a^2)$, since there are logarithmically many removals per group per round. For offsets we pay at most $Q^3q$ tests and $Q$ possible values per incidence. Thus the complete cost is at most
\[
   \Ot_{m,\eps}\bigl(\mathcal E(h^6+a^6+(1+h^2+a^2)a^5)\bigr)
     \le \Ot_{m,\eps}(\mathcal E p^{3b_1}).
\]
Empty sets require no constraints. Every nonempty count list is also charged to its incidences. This completes the proof of Lemma~\ref{lem:sample}.\qed

\section{Constructing the samples and batch sequences}\label{sec:stages}
We now prove Lemma~\ref{lem:physical}, combining the estimates of this section in Section~\ref{sec:physical}. We construct the samples from largest to smallest and process them in the opposite order. The lower bound on observed distances in~\eqref{eq:below} loses a polylogarithmic factor, so we use only a constant number of nested stages. Within each stage we add pieces at increasing sampling rates. This lets us measure the error at a partial prefix using the disagreements already observed.

\subsection{Nested samples and pieces}
Start with all jobs. At any current set $U$ of size greater than $\lceil p^{7\kappa}\rceil$, apply Lemma~\ref{lem:sample} at rate $f$ to form a smaller set $S$. The whole-set count guarantees
\[
              f|U|/2\le |S|\le 2f|U|.
\]
Recurse on $S$. The number of these stages is at most $J_0=\lceil 4(m+2)/\kappa\rceil$ for large $p$, since $N\le p^{m+2}$ and $2f\le p^{-\kappa/2}$. For a nonempty bottom set start the dynamic program with one job and append the others individually. No sampling claim is needed for an empty instance.

For each step $S\subset U$ regard $S$ as the first piece, sampled at rate $f$, and partition $U\setminus S$ into further pieces as follows. On the remaining jobs $Y$ take successive rates $2f,4f,\ldots$ while they are at most $1/4$, using Lemma~\ref{lem:sample} at each step, and take the final remainder at rate one. We include empty pieces in the analysis. There are $O(L)$ pieces, and each rate after the first is at most eight times its predecessor. This bounded growth will allow us to bound the distance on a new piece by distances already observed.

For the full, unprojected words the first piece gives
\[
 d_S\le H_0+H_1\quad\Longrightarrow\quad
 d_U\le L^{c_0}(H_0+H_1+t)/f < p^{7\kappa}.
\]
This proves~\eqref{eq:lookupbound}. Only this first piece is used when choosing a reference prediction for the stage.

\subsection{Batches and their prefixes}
Fix a prime $Q_b$ between $p^{17\kappa}$ and $2p^{17\kappa}$. Using the base-$Q_b$ polynomial $P_j$ of each permanent job index, assign job $j$ of a piece after the first to field value
\[
                        w P_j(w)+c_j\quad\text{in }\mathbb F_{Q_b}.
\]
For each evaluation $w$, process the pieces after the first in order, grouping the jobs of each piece by field value. The nonempty groups in field order form the batches of the ordered partition in Section~\ref{sec:observe}. The table skips empty groups, but the prefix estimates below count every field value, including those with empty groups. The evaluation is common to all pieces of a stage. Whatever the offsets, any two distinct jobs collide at only $O_{m,\eps}(1)$ evaluations. Thus for any specified set of at most $H_2$ errors some evaluation separates all of them, since $O_{m,\eps}(H_2^2)<Q_b$. There are $\Ot_{m,\eps}(p^{34\kappa})$ endpoints over all sequences and stages, including the bottom single-job steps.

For a piece $Y_x$ choose its offsets simultaneously for every evaluation and prefix of field values. Write $V\subseteq Y_x$ for such a prefix and $y$ for its fraction of field values. Independent offsets make the membership probability $y$. Use Section~\ref{sec:rounding} on all the original counting constraints and on the signed star lists built on $Y_x$ at $h=\lceil\eta^{-2}\rceil$. As in Section~\ref{sec:static}, the error on one sign of an edge is at most $L^{O(1)}\eta^{-1}$, using $y\le1$. Splitting the trees where $d_{Y_x}>h$ and increasing $c_0$ if necessary, we obtain for every prefix
\begin{align}
 |a_V-y a_{Y_x}|&\le L^{c_0}(\eta d_{Y_x}+\eta^{-1}),\label{eq:prefix}\\
 \big|\,|C\cap V|-y|C\cap Y_x|\,\big|&\le L^2(1+\sqrt{y|C\cap Y_x|}).\label{eq:prefixcount}
\end{align}
The $Q_b^2$ evaluation--prefix pairs and $Q_b$ possible values per offset cost at most $\Ot_{m,\eps}(\mathcal E p^{3b_1})$ in total, since the stars cost $\Ot_{m,\eps}(\mathcal E h^6)$ and the lists have $\Ot_{m,\eps}(\mathcal E(1+h^2))$ incidences per piece. The number of pieces and stages is absorbed by the suppressed factors.

\subsection{Propagation of the signed and counting estimates}
The errors of successive samples and pieces accumulate, so we compare every endpoint directly with the full job set. For each endpoint $Z$ let $\rho_Z$ be its nominal rate relative to all jobs. The full set has rate one. At a stage $S\subset U$ the first piece has rate $\rho_S=f\rho_U$. For a later piece $Y_x$ taken at rate $x$ from $Y=U\setminus S^+$, where $S^+$ is the union of earlier pieces, give its prefix endpoint $Z=S^+\cup V$ the rate
\[
                    \rho_Z=(1-yx)\rho_{S^+}+yx\rho_U .
\]
In particular completed pieces use $y=1$ and the last completion has rate $\rho_U$. Rates are common to the systems and the counting constraints. When empty groups or pieces give the same endpoint several times, each prefix retains its own nominal rate.

\begin{lemma}\label{lem:prop}
Put $D_*=C(J_0+2)$ for a sufficiently large absolute constant $C$. Then for every binary system, pair of predictions and endpoint $Z$ above the bottom steps, with $[N]$ the set of all reduced jobs,
\begin{equation}\label{eq:fromroot}
    |a_Z-\rho_Z a_{[N]}|\le L^{D_*}(\eta d_Z+\eta^{-1}).
\end{equation}
Every counting constraint $C$ satisfies
\begin{equation}\label{eq:globcount}
     \big|\,|C\cap Z|-\rho_Z|C|\,\big|
       \le L^{D_*}(1+\sqrt{\rho_Z|C|}).
\end{equation}
\end{lemma}
\begin{proof}
Let $E_Z=a_Z-\rho_Z a_{[N]}$. Initially $E_{[N]}=0$. At a nested step,
\[
 |E_S|\le f|E_U|+L^{c_0}(\eta f d_U+\eta^{-1}),
       \qquad f d_U\le L^{c_0}(d_S+t).
\]
Since $t\le\eta^{-2}$, a bound of the form $L^{\varsigma}(\eta d_U+\eta^{-1})$ at $U$ gives one with exponent at most $\varsigma+O(1)$ at $S$. This is the only iteration in which a loss in the coefficient of the previous signed bound needs to be compounded.

For a later piece, let the preceding piece have rate $x'$ on a set $Y'$ and result $Y'_{x'}$. We have $Y\subseteq Y'$ and $Y'_{x'}\subseteq S^+$. By \eqref{eq:below},
\begin{equation}\label{eq:comparable}
 x d_Y\le8x'd_{Y'}\le8L^{c_0}(d_{S^+}+t),\qquad
 x d_U\le d_{S^+}+x d_Y,\qquad
 d_{Y_x}\le L^{O(1)}(d_{S^+}+\eta^{-2}),
\end{equation}
where the last bound uses \eqref{eq:above}. Put $e_{Y_x}=a_{Y_x}-xa_Y$ and $e_V=a_V-ya_{Y_x}$. The exact identity
\begin{equation}\label{eq:interpolate}
      E_Z=(1-yx)E_{S^+}+yx E_U+y e_{Y_x}+e_V
\end{equation}
uses $a_Y=a_U-a_{S^+}$. The last two terms are bounded in absolute value together by $L^{O(1)}(\eta d_{S^+}+\eta^{-1})$ by \eqref{eq:signedstep}, \eqref{eq:prefix} and \eqref{eq:comparable}. If the nested bounds use exponent $\varsigma$ at both $S$ and $U$, the term $yxE_U$ is at most $L^{\varsigma+O(1)}(\eta d_{S^+}+\eta^{-1})$. The coefficient on $E_{S^+}$ is at most one. Iterate over completed pieces and then apply the identity once to the queried prefix. This adds only $O(L)$ errors and $d_{S^+}\le d_Z$ throughout. Each of the at most $J_0$ nested stages thus increases the exponent by $O(1)$, so the asserted $D_*$ suffices.

For the count estimate write $c_Z=|C\cap Z|$ and use $E_Z=c_Z-\rho_Z|C|$. At a nested step \eqref{eq:countstep} gives
\[
 |E_S|\le f|E_U|+L^{c_0}(1+\sqrt{f c_U}).
\]
If the bound at $U$ uses exponent $\varsigma\ge0$, then $c_U\le 3L^{\varsigma}(1+\rho_U|C|)$ and the next exponent can be $\varsigma+O(1)$. For pieces the same identity \eqref{eq:interpolate} holds for counts. By \eqref{eq:countstep} and \eqref{eq:prefixcount}, the two local errors together are bounded by
\[
 L^{O(1)}(1+\sqrt{yx c_U}),
\]
using $c_{Y_x}\le x c_Y+L^{c_0}(1+\sqrt{x c_Y})$ and $c_Y\le c_U$. Now $yx\rho_U\le\rho_Z$, and the rates of earlier completed endpoints are at most $\rho_Z$. Sum the errors as above. This proves \eqref{eq:globcount}.
\end{proof}

From \eqref{eq:globcount}, using $ab\le(a^2+b^2)/2$, we obtain \eqref{eq:detcolsample} with $\lambda_Z=\rho_Z$ and a polylogarithmic additive error. During bottom steps take rate zero and additive error $\lceil p^{7\kappa}\rceil$. Both errors are below $B^{3/2}$.

It remains to sharpen \eqref{eq:fromroot}, because its exponent $D_*$ depends on $\eps$ through $J_0$, whereas the logarithmic exponent in~\eqref{eq:physical} may depend only on $m$. Let $c_1\ge2c_0+4$ be an absolute constant such that every factor $L^{O(1)}$ in \eqref{eq:comparable} and in the bound on the last two terms of \eqref{eq:interpolate} is at most $L^{c_1}$, as is the resulting factor in $x d_U\le L^{c_1}(d_{S^+}+t)$. The proofs above allow $c_0=30$ and $c_1=100$. Apply the preceding argument with $A_*=D_*+4c_1$, and include on the \emph{same} samples a second set of static stars for
\[
                        \eta_c=\frac{L^{-3c_1}}{\lceil p^{b_1/10}\rceil}.
\]
This adds only a second list of constraints in Section~\ref{sec:static} and in the construction of the prefixes. The reservations, fill and prefix choices are made just once with both sets of lists. Thus \eqref{eq:above}, \eqref{eq:signedstep}, \eqref{eq:prefix} and \eqref{eq:comparable} hold also with $\eta_c$. The lower bound \eqref{eq:below} is unchanged.

We first show that every nested sample $S$ satisfies the stronger additive estimate
\begin{equation}\label{eq:uniformnest}
             |E_S|\le \lambda_s L^{-2c_1+1}d_S+L^{4c_1+1}\lambda_s^{-1}.
\end{equation}
For the inherited term, use \eqref{eq:fromroot} on $U$ at the finer accuracy $\eta$. It gives
\[
 f|E_U|\le L^{-3c_1}\lambda_s(d_S+t)+\lambda_s^{-1},
\]
since $D_*+c_0-A_*\le-3c_1$ and $fL^{D_*}\eta^{-1}\le\lambda_s^{-1}$ for sufficiently large $p$. This is where the polynomial decrease of the nominal rate between nested samples is useful. For the new local error use \eqref{eq:signedstep} with $\eta_c$ and \eqref{eq:below}. This contributes at most $\lambda_s L^{-2c_1}(d_S+t)+2L^{4c_1}\lambda_s^{-1}$. Since $t\le\lambda_s^{-2}$, the two estimates prove \eqref{eq:uniformnest}. It also holds on the full set.

At an intermediate endpoint use \eqref{eq:uniformnest} for both nested endpoints $U,S$. By \eqref{eq:comparable}, $yx|E_U|$ is at most $\lambda_s L^{-c_1+1}(d_{S^+}+t)+L^{4c_1+1}\lambda_s^{-1}$. The two local errors in \eqref{eq:interpolate} are bounded together by $L^{c_1}(\eta_c d_{S^+}+\eta_c^{-1})$, which is at most $\lambda_s L^{-2c_1}d_{S^+}+2L^{4c_1}\lambda_s^{-1}$. Summing over at most $O(L)$ completed pieces and the requested prefix gives
\begin{equation}\label{eq:uniform}
           |a_Z-\rho_Z a_{[N]}|\le\lambda_s d_Z+L^{5c_1}\lambda_s^{-1}.
\end{equation}
The work bounds are unchanged, since $\lceil\eta_c^{-2}/x\rceil\le\lceil\eta^{-2}/x\rceil$ and we add only one extra family of stars.

\subsection{The load inequality in every direction}\label{sec:physical}
\begin{proof}[Conclusion of the proof of Lemma~\ref{lem:physical}]
It remains to prove~\eqref{eq:physical}. Fix an endpoint $Z$, two assignments on $Z$ as in Lemma~\ref{lem:physical}, and a row $v$ with $\norm{v}_\infty\le1$. Recall that $[N]$ is the set of all reduced jobs.
For the corresponding unedited predictions $D,D'$, write $u_j$ for the difference of their normalized original horizontal contributions at job $j$. On an arbitrary box within one eligibility pattern and job category, use the difference of the two bits for a subset $I$ of labels. Disjoint dyadic decomposition and \eqref{eq:uniform} bound the absolute discrepancy of the signed sum from its nominal value by
\[
       \lambda_s\sum_{j\in Z\text{ in the box}}
        |\mathbf1_{\{D(j)\in I\}}-\mathbf1_{\{D'(j)\in I\}}|
                     +\lambda_s^{-1}L^{O_m(1)} .
\]
The coefficient of the distance does not increase in this decomposition, because the boxes are disjoint.

Let $x_{aj}$ be the normalized horizontal vector of option $a$ at job $j$. For any $v$ as stated and $s'\in[-1,1]$, the jobs with
\[
                     \{a:v x_{aj}\ge s'\}=I
\]
form a box within a category. Each horizontal option has just one processing-time coordinate, and a zero contribution gives a constant test. For fixed $s'$ the sets partition the jobs. Sum the signed estimates and integrate in $s'$. For two numbers in $[-1,1]$ the integral of their threshold-indicator difference is their difference, and the integral of its absolute value is their absolute difference. Hence
\[
 \left|\sum_{j\in Z}v u_j-\rho_Z\sum_{j\in [N]}v u_j\right|
 \le \lambda_s\sum_{j\in Z}|v u_j|+\lambda_s^{-1}L^{O_m(1)}.
\]
The full-load filter of Section~\ref{sec:dict} bounds the full signed sum by $2dH_0$. The edits change both sums on $Z$ by $O(H_2)$, with $H_2=o(\lambda_s^{-1})$. During the bottom single-job steps the trivial bound $2|Z|$ suffices. This proves~\eqref{eq:physical} for all directions, including those selected after the endpoint table is built.

The first part of the lemma follows from the nested samples and the polynomial evaluation batches, and~\eqref{eq:globcount} gives the second part as shown above. We use Lemma~\ref{lem:sample} only $O_{m,\eps}(L)$ times and construct the prefixes within the same total time bound up to polylogarithmic factors. Thus the entire construction takes $\Ot_{m,\eps}(\mathcal E p^{3b_1})$ time.
\end{proof}

\section{Completing the derandomization}\label{sec:finish}

It remains to remove the random tests and fingerprints of Section~\ref{sec:randomlookup}. A state is a prediction with a short list of edits, so we can attach the states themselves to the tree of predictions. The stars of Section~\ref{sec:shortstars} will then locate a close prediction for each state that needs one.

\subsection{Deterministic prediction lookup and comparisons}\label{sec:exactlookup}

At the start of a stage, restrict the edit tree of Lemma~\ref{lem:edit-tree} to the initial sample $S$. Attach each current state to its previous prediction by an edge carrying its edits, subdividing the edge into single changes if needed. Mark the vertices of the predictions and of these queries. Initially the at most $m$ assignments on one job can be attached to any prediction. If there is no prediction, report failure for this target.

Apply Lemma~\ref{lem:shortstars} with $h=\lceil H_0\rceil$. In each star containing a prediction, offer the first such prediction in a fixed order to every query in that star. Keep one offer per query and discard queries without offers. A query within $H_0$ of a prediction receives an offer. Every offer is at distance at most $2F=O(H_0 L^7)\le H_1$, as required in Section~\ref{sec:observe}. Retrieve the exact disagreements by descending into unequal children in the persistent binary tree of Section~\ref{sec:shortstars}. With $\mathcal E$ as in Section~\ref{sec:one}, the total time for $M$ queries is
\begin{equation}\label{eq:lookupcost}
     \Ot_{m,\eps}\bigl((\mathcal E+M(1+H_2))(1+H_0)^6+M(1+H_1)\bigr).
\end{equation}
The resulting reference is stored once per initial state and used in every sequence of this stage. Within a sequence the length of the edit list gives the distance directly.

The same kind of tree resolves ties at merges. For any fixed endpoint, build the persistent binary tree on the predictions restricted to the sample, with positions ordered by permanent index. Store the root identifier of every prediction. An edited proposal needs only $O((1+H_2)L)$ new tree nodes. The first disagreement of two distinct proposals is found by descending to the leftmost unequal leaf. This implements lexicographic comparisons in polylogarithmic time after $\Ot_{m,\eps}(\mathcal E)$ common work and $\Ot_{m,\eps}(1+H_2)$ work per proposal. At the common endpoint use a single set of identifiers for the surviving entries from all sequences, rebuilding their roots from the predictions and edits if necessary.

\subsection{Correctness and running time}

\begin{proof}[Proof of Lemma~\ref{lem:load} and Theorem~\ref{th:R}]
Use the reduction and the direct treatment of small instances in Section~\ref{sec:runtime}. Build the dictionary of Section~\ref{sec:dict} and its tree of edits. If no prediction remains, report failure. Otherwise construct the samples of Lemma~\ref{lem:physical} and run the algorithm of Section~\ref{sec:derand} with the exact lookup and comparison rule of Section~\ref{sec:exactlookup}.

Under the reduced-cost promise, Lemma~\ref{lem:reduced} preserves a minimizer and Lemma~\ref{lem:edit-tree} retains a prediction within $H_0$ of the canonical optimum. In particular the dictionary is nonempty. The argument following Lemma~\ref{lem:physical} now gives the protected restriction at every stage boundary by induction. Indeed, each successful sequence uses the same single-change rule as in Section~\ref{sec:observe}. The count estimate gives the witnesses of Lemma~\ref{lem:detsampleguard}, and~\eqref{eq:physical} justifies the subtraction in~\eqref{eq:rawsampling}. Thus every deletion is certified by the same strict improvement as in Section~\ref{sec:prune}. At the full sample we recover the assignment at $T$ and restore the fixed jobs. It minimizes $\widehat L_r$ subject to the horizontal capacities. As before, we verify any returned assignment and report failure if a required test is undefined or the proved bounds are exceeded. The preceding argument and the bounds below exclude these failures under the promise.

Recall $D_{\max}=V_0p^{\Delta/5}$ from Section~\ref{sec:runtime}. By Lemma~\ref{lem:edit-tree} and~\eqref{eq:length}, the representation size and the extra time to build it satisfy
\[
 \mathcal E=\Ot_{m,\eps}(\zmax D_{\max} B_0 R^{k_*}),\qquad
 T_{\rm tree}=\Ot_{m,\eps}(N+\zmax D_{\max} B_0^3 R^{k_*}).
\]
Lemma~\ref{lem:physical} costs $\Ot_{m,\eps}(\mathcal E p^{3b_1})$. Each stage starts with $M=\Ot_{m,\eps}(D_{\max})$ states by~\eqref{eq:nodecount}. Substituting $H_0=B_0L^6$ and $H_1,H_2\le B$ into~\eqref{eq:lookupcost} bounds the lookup time per stage by
\[
      \Ot_{m,\eps}\bigl((\mathcal E+D_{\max})(1+B)^7\bigr).
\]
At each endpoint the comparison trees take $\Ot_{m,\eps}(\mathcal E)$ common work and $\Ot_{m,\eps}(1+H_2)$ time per proposal. The latter fits in the $\Ot_{m,\eps}(B^4)$ allowance. For the merge at $U$, charge each input entry to the final table of its sequence. Each follows one pruning path, and the shared cost of the extra pruning call is covered by counting one more endpoint per stage.

The shared node bound~\eqref{eq:nodebudget} and the rest of the accounting in Section~\ref{sec:runtime} are unchanged. There are $\Ot_{m,\eps}(p^{34\kappa})$ endpoints, as allowed in~\eqref{eq:totaltime}. Even charging the lookup bound at every endpoint gives at most $\Ot_{m,\eps}(\zmax D_{\max}p^{9b_1}R^{k_*})$, since $B_0\le B$ and $34\kappa<b_1$. This also covers the tree and sample constructions. Thus~\eqref{eq:totaltime} holds deterministically, with the original input size $n$ entering only additively up to logarithmic factors.

This proves Lemma~\ref{lem:load}. Applying the reduction of Section~\ref{sec:reduction} with this deterministic subroutine proves Theorem~\ref{th:R}.
\end{proof}

\section{Uniformly related machines}\label{sec:related}

We prove Theorem~\ref{th:special}\,\ref{part:Q}. For $\Qm$, write $p=\max\{2,\pmax\}$ and measure loads and capacities in units of work. Then $\widehat L_i(\sigma)=s_iL_i(\sigma)$ and $\sum_i\widehat L_i(\sigma)=\psum$ for every assignment $\sigma$.

After padding with unit jobs, we can prescribe exact loads. For few distinct sizes we apply Lemma~\ref{lem:load} directly. For many distinct sizes we record loads exactly on machines with small targets and modulo a common integer $q$ on the others. We then use reserved jobs to turn a solution of the congruences into a schedule with the prescribed loads.

\subsection{Exact loads and the case of few distinct sizes}\label{sec:few}

For a candidate makespan $\bar C$, define the capacities and total slack by
\[
    U_i=\min\{\psum,\lfloor s_i\bar C\rfloor\},\qquad S=\sum_i U_i-\psum.
\]
For speeds given by long rationals, the binary search of Section~\ref{sec:reduction} computes $U_i$ on the integer interval $[0,\psum]$ using comparisons $t/s_i\le\bar C$.
If $S<0$, the bound $\bar C$ is infeasible. If $S\ge m(p-1)$, assign the jobs in any order, always choosing a machine with sufficient remaining capacity. If some job could not be assigned, every machine would have residual capacity at most $p-1$, so the residual capacities would sum to at most $m(p-1)\le S$. Yet they sum to $S$ plus the total size of the unassigned jobs, a contradiction.

In the remaining case, add $S$ auxiliary jobs of size one and require load exactly $T_i=U_i$ on each machine, as in the reduction to exact loads in~\cite{roh}. Any feasible assignment of the original jobs extends to one attaining the prescribed loads by filling its unused capacities. Deleting the auxiliary jobs gives the converse. The number of jobs increases by $O_m(p)$ and the number $z'$ of distinct sizes after this step is at most $z+1$. The padded instance has total work $\psum^{\prime}=\psum+S=\sum_iT_i$.

Set $P_i=p$ and $\alpha_i=1/m$ for every machine, and choose $r=m$. Every job has the same price on all machines. An assignment attaining the prescribed loads therefore has cost zero in~\eqref{eq:charged}. Apply Lemma~\ref{lem:load} with $B_c=0$ and capacities $T_1,\ldots,T_{m-1}$. If an exact assignment exists, the algorithm minimizes $\widehat L_m$, so the returned assignment has $\widehat L_m\le T_m$. Conversely, any assignment meeting all $m$ capacities must attain them exactly, since the total work is $\psum^{\prime}=\sum_iT_i$. This gives a deterministic running time of
\begin{equation}\label{eq:few}
       \Ot_{m,\eps}\!\left(n+z'p^{m-1+\eps}\right).
\end{equation}
This bound holds for every number of distinct sizes. Here and below the additional $O_m(p)$ jobs are absorbed by the second term.

\subsection{Reserving jobs when many sizes occur}

Recall that ${L_p}=10+\lceil\log_2(2\pmax)\rceil$ from the introduction. We may assume that $p$ is sufficiently large in terms of $m$. For bounded $p$, the proximity reduction of Section~\ref{sec:short} with equal prices leaves $O_m(1)$ jobs by~\eqref{eq:length}. Exhaustive enumeration after this reduction gives a deterministic $\Ot_m(n)$ algorithm. For the construction below suppose
\begin{equation}\label{eq:densecase}
    z'\ge p^{\,1-1/m}{L_p}^3.
\end{equation}
Some dyadic interval $(M/2,M]$, with $M=p/2^j$ for an integer $j\ge0$, contains $w\ge z'/{L_p}$ distinct sizes. Choose one job of each such size and denote the resulting set of sizes by $A$. We identify each element of $A$ with its chosen job. Put
\[
     \rho=M/w,\qquad {\bar h}=p/w.
\]
Then $1\le\rho\le {\bar h}$ and
\begin{equation}\label{eq:density}
      \frac{w}{{\bar h}^2{L_p}}=\frac{w^3}{p^2{L_p}}\ge p^{1-3/m}{L_p}^5.
\end{equation}
In particular, ${\bar h}^2{L_p}=o(w)$ for fixed $m\ge3$, which leaves enough jobs to construct several disjoint sets even after some jobs have been assigned.

Chen, Mao, and Zhang~\cite{apwit} give constructive results for long arithmetic progressions in subset sums, including recovery of witnesses. Here the order of the choices matters. We need the common difference $q$ to build the table, but we learn which jobs are available for the reserved sets only after recovering a table entry. The next lemma lets us fix $q$ in advance.

\begin{lemma}[Reserved jobs]\label{lem:dense}
There is an integer $1\le q\le8\rho$, determined by $A$ alone, with the following property.
After any $O_m({\bar h}{L_p})$ jobs of $A$ have been deleted, one can choose a set of $O({\bar h}{L_p})$ remaining jobs of total size at most $c\rho p{L_p}$ for an absolute constant $c$. Its total size is divisible by $q$, and its subset sums contain every multiple of $q$ in an interval of length at least $2qp$ whose endpoints are multiples of $q$.
For any fixed number of repetitions, the sets can be chosen disjointly. The sets, their intervals, and a subset for any one requested multiple in each interval can be found deterministically in $\Ot_m(p)$ time.
\end{lemma}

\begin{proof}
We first use pairs of jobs with a common gap $g$ to construct a progression of step $g$. A second set of jobs will supply the missing residues modulo $g$, reducing the step to a divisor $q$ of $g$.

Sort $A$ and pair consecutive elements disjointly. The sum of the gaps within the pairs is at most $M$. At least $w/4$ pairs have gap at most $8\rho$ for sufficiently large $w$, so some integer gap $g\le8\rho$ occurs in $\Omega(w/\rho)$ pairs. A residue modulo $g$ is frequent if it occurs at least $w/(8g)$ times in $A$. Write $F$ for the set of frequent residues, let ${r_F}=|F|$, and set
\[
                 q=\gcd\bigl(g,\{a:a\in F\}\bigr).
\]
At least $7w/8$ elements of $A$ have frequent residues, all of which are multiples of $q$. Thus ${r_F}\le g/q$. By~\eqref{eq:density}, both the number of gap-$g$ pairs and the size of each frequent residue class exceed any fixed multiple of ${\bar h}{L_p}$ for large $p$. This remains true after the allowed deletions and the choices made below.

Select $\lceil64\rho\rceil+q$ available pairs of gap $g$. While at least $q$ pairs remain, extract a nonempty group whose lower endpoints sum to zero modulo $q$. Such a group exists because two of the $q+1$ partial sums of any $q$ lower endpoints, including the empty sum, agree modulo $q$.
Keep the extracted groups and release the fewer than $q$ unused pairs. The lower endpoints of the kept pairs sum to a multiple of $q$, and so do their upper endpoints.
Choosing the upper endpoint of exactly $k$ pairs increases the sum of lower endpoints by $kg$. Varying $k$ gives a progression of step $g$ and width $\Upsilon\ge64\rho g$.

All subsequent pairs use frequent residue classes. While $\Upsilon<M$, partition $(0,M]$ into at most $2M/\Upsilon$ intervals of length at most $\Upsilon$. At least $w/2$ unused elements have frequent residues. Some interval contains at least $\Upsilon/(4\rho)$ of them, and one frequent residue occurs there at least $\Upsilon/(4\rho g)$ times. The extreme elements in this class have a difference $\delta$ divisible by $g$ with
\[
                \Upsilon/(8\rho)\le\delta\le \Upsilon.
\]
Either endpoint can be added to every sum already obtained. Since $g\mid\delta$ and $\delta\le \Upsilon$, the two translates form a single progression of width $\Upsilon+\delta$. After $O(\rho {L_p})$ additions the width is at least $M$.

Set $t=\lceil3g/(q{r_F})\rceil$. We will allow the residue correction to change the sum by up to $tM$ in either direction. Until $\Upsilon\ge2tM+4qp$, choose the extreme elements of a largest remaining frequent class. Each new pair increases the width by at least $gw/(4{r_F})$ and at most $M\le \Upsilon$. Since $t\le4g/(q{r_F})$ and $q\le g/{r_F}$, the required width is at most $12gp/{r_F}$. Thus $O({\bar h})$ additional pairs suffice.
Write the resulting progression as $a+\{0,g,\ldots,\Upsilon\}$, where $q\mid a$.

The set $F\cup(-F)$ generates the group $q\Z/g\Z$. Every element can be reached from zero in at most $t$ steps in its Cayley graph. Indeed, along a shortest path, the translates of $\{0\}\cup F\cup(-F)$ centered at every third vertex are pairwise disjoint. Each translate has at least ${r_F}$ elements and the group has $g/q$ elements. Breadth-first search provides the required paths.

For each frequent residue choose $2t$ further jobs. Initially include $t$ of them in a subset and exclude the other $t$. Let $b$ be the size of this subset. For a positive generator add an excluded job of the corresponding residue, and for a negative generator remove an included job. Using a fresh job at each step, we can change $b$ to any residue in the group at a total change in size of at most $tM$. These additional jobs number $2{r_F}t\le8g/q$.

For any multiple $x$ of $q$ in $[a+b+tM,a+b+\Upsilon-tM]$, choose the modified sum $b'$ so that $x-b'\equiv a\pmod g$. Then $a\le x-b'\le a+\Upsilon$, so the pairs realize the remainder. Rounding the interval endpoints inward to multiples of $q$ leaves length at least $2qp$. The total size of all chosen jobs is divisible by $q$ and is $O({\bar h}{L_p}M)=O(\rho p{L_p})$. Previously chosen sets count as deletions in subsequent repetitions.

To recover a subset, trace the extensions of the progression in reverse order, choosing the lower endpoint whenever the preceding progression contains the remainder. Otherwise choose the upper endpoint. For the initial pairs, the requested sum determines the number of upper endpoints.

For each added pair, one scan of the sorted list locates a suitable interval or a largest frequent class. Counts and extreme elements can be maintained by residue, resetting only those encountered in each interval. The $O({\bar h}{L_p})$ scans cost $O(w{\bar h}{L_p})=O(p{L_p})$ time. The initial extraction of zero-sum groups and the breadth-first search together take $O({\bar h}^2)$ time, since $q\le g\le 8{\bar h}$. By~\eqref{eq:density}, ${\bar h}^2\le w\le p$. Including sorting and reconstruction, the total time is $\Ot_m(p)$.
\end{proof}

\subsection{Replacing exact load constraints by congruences}

Choose ${K_\rho}=\lceil C_m\rho {L_p}\rceil$, where $C_m>10m(c+8)$ and $c$ is as in Lemma~\ref{lem:dense}. Call machine $i$ \emph{small} if $T_i<{K_\rho}p$, and \emph{large} otherwise. Let $\mathcal S$ and $\mathcal L$ be the two sets of machines, of cardinalities $b$ and $u=m-b$, respectively. At least one machine is large, since $\psum^{\prime}>wM/2$ whereas $m{K_\rho}p=O_m({\bar h}{L_p}M)=o(wM)$. Fix a large machine $r$.

The Boolean table records the exact load on each small machine and the load modulo $q$ on each large machine except $r$. Its index set is
\begin{equation}\label{eq:residuetable}
     \prod_{i\in\mathcal S}\{0,\ldots,T_i\}
         \ \times\ (\Z/q\Z)^{u-1}.
\end{equation}
Each job contributes its size to one small machine, its residue modulo $q$ to one large machine other than $r$, or zero if it is assigned provisionally to $r$.
We query the entry with exact loads $T_i$ on $\mathcal S$ and residues $T_i\bmod q$ on $\mathcal L\setminus\{r\}$. An assignment attaining all prescribed loads clearly gives this entry.

The converse is the key point. We can turn \emph{any} assignment realizing this entry into one with the prescribed loads, even if some large machines initially exceed their targets.

Leave the assignments on the small machines unchanged. The provisional load on $r$ has the correct residue by conservation of total size. On each large machine, including $r$, repeatedly remove a nonempty subset of at most $q$ jobs of total size divisible by $q$ until fewer than $q$ jobs remain. Whenever at least $q$ jobs are present, two of the first $q+1$ partial sums agree modulo $q$, so such a removal is possible. Fix those remaining jobs and return all removed jobs to a common pool.
Every residual target on a large machine is now divisible by $q$. Since each job of $A$ has size greater than $M/2$, the number of fixed jobs from $A$ is at most
\[
       2m{K_\rho}p/M+mq=O_m({\bar h}{L_p}).
\]
Treat these fixed jobs as deletions from $A$ and apply Lemma~\ref{lem:dense} to choose a disjoint reserved set for every large machine except $r$.

The jobs in the pool outside the reserved sets have total size divisible by $q$. Partition them into groups of at most $q$ jobs, each of total size divisible by $q$ and at most $qp$. This follows from the same partial-sum argument, since the last group of fewer than $q$ jobs also has total size divisible by $q$.
Both grouping and the preceding removals can be implemented in linear time plus $O_m(q)$ by maintaining a stack of jobs and their partial sums modulo $q$. Whenever a residue repeats, pop the intervening group. The remaining partial sums are distinct, and each job is pushed and popped at most once.

Each large machine has a residual target of at least ${K_\rho}p-qp$, which exceeds the total size of all reserved sets by the choice of $C_m$. In particular, the residual target on $r$ alone covers this total. Thus the total size of the unreserved groups is at least the sum of the residual targets on the other large machines.

For each large machine $i\ne r$, assign groups until its residual target first falls to or below the upper endpoint of its reserved interval. Each step preserves divisibility by $q$ and decreases the target by at most $qp$. The interval has length at least $2qp$, so the stopping value lies in it. Fill the remaining load with a subset of the jobs reserved for $i$. Assign all unused jobs to $r$. Its load is correct because the prescribed loads sum to $\psum^{\prime}$.

\subsection{Deterministic computation with exact loads and residues}\label{sec:mixed}

We adapt Chan's halving method for subset sum~\cite[Section~2]{chanhalver} to assignments of disjoint sets of jobs to several machines. Balancing a separate witness for each machine could use the same job twice. We construct representatives for all machines jointly, preserving the exact loads and the residues in a single replacement.

All products below combine tables on disjoint job sets. Encode the coordinates by mixed radices large enough to accommodate the sums of the two input ranges without carries. Compute the ordinary Boolean convolution, reduce the residue coordinates modulo $q$, and discard entries outside the prescribed exact ranges. For fixed $m$ the padding increases the volume of a common bounding box by only a constant factor. Boolean convolution takes quasilinear time in the padded volume, for example by packing the coefficients for integer multiplication~\cite{hvh}. We also need a pair of input entries for \emph{every} positive output. The deterministic witness algorithm of Lingas and Persson~\cite[Proposition~3.1]{lpw} supplies all these pairs in the same time up to polylogarithmic factors. If several entries coincide after reduction, keep any one of their pairs.

\begin{lemma}[Assignments with a bound on the number of selected jobs]\label{lem:mixed}
Suppose $b\ge1$, $u\ge1$ and $b+u=m$. Let $x,q,k$ be positive integers. Consider $N$ jobs of positive integer sizes at most $x$. Each job may go to one of $b$ exact coordinates, to one of $u-1$ coordinates modulo $q$, or to the unrecorded machine $r$. Call a job \emph{selected} if it goes to a recorded coordinate. One can deterministically compute a table on
\[
          \{0,\ldots,kx\}^b\times(\Z/q\Z)^{u-1}
\]
that contains every vector realizable with at most $k$ selected jobs. Every returned vector has a realizing assignment, possibly with more than $k$ selected jobs. The time, including recovery of an assignment for any one requested entry, is
\[
                      \Ot_m\bigl(N+(kx)^bq^{u-1}\bigr).
\]
\end{lemma}

\begin{proof}
Put $L=10+\lceil\log_2(2+N+kx+q)\rceil$ and $B=L^8$. In this lemma the suppressed factors are polynomial in $L$.
We may assume that $L$ is sufficiently large in terms of $m$, since otherwise enumeration suffices. A recursive call has a job set $Y$ and a budget $h$ for the number selected, initially all jobs and $h=k$. Its table satisfies the lemma with $h$ in place of $k$. The empty job set gives just the zero vector.

\smallhead{Representatives on intervals of the sorted list}
Order $Y$ by size, breaking ties by job index. Form a binary tree by repeatedly bisecting the list into consecutive sublists of nearly equal lengths down to individual jobs. This auxiliary tree is used to choose the partition for the recursive calls.

For every node $I$ of the tree put $a_I=\min_{j\in I}p_j$ and $\ell_I=\max_{j\in I}p_j-a_I$. Consider all assignments on $I$ selecting at most $B$ jobs. For each recorded machine $i$ store the count $c_i$ of jobs assigned to it and the offset
\[
       v_i=\sum_{j\in I:\,\sigma(j)=i}(p_j-a_I),
\]
taken exactly on the $b$ exact coordinates and modulo $q$ on the other $u-1$. For each attainable tuple $(c_i,v_i)_{i\ne r}$ retain one representative assignment, listed by its selected jobs and their destinations. The recorded load on $i$ is $v_i+c_i a_I$ in the corresponding domain.

At a leaf enumerate the $m$ choices. To combine the children of $I$, first change each child $J$ to the parent's origin by adding $c_i(a_J-a_I)$ to its offset on $i$, reducing modulo $q$ where appropriate. Convolve the two tables with witnesses and discard tuples with $\sum_i c_i>B$. Concatenating the two selected lists gives a representative of each surviving tuple. This computes all tuples because the counts are nonnegative and the children are disjoint.

If $\ell_I>0$, the table and its construction cost $\Ot_m(\ell_I^b q^{u-1})$ since every count is at most $B$ and every exact offset is at most $B\ell_I$. If $\ell_I=0$, all offsets vanish, including those on the residue coordinates. In this case store only counts and spend $\Ot_m(1)$ time. At each depth the sorted sublists have size ranges with disjoint interiors, so $\sum_I\ell_I\le x$. Since $b\ge1$, we have $\sum_I\ell_I^b\le x^b$. The total time to build the tree and list all its representatives is therefore
\begin{equation}\label{eq:mixedreps}
                       \Ot_m\bigl(|Y|+x^bq^{u-1}\bigr).
\end{equation}
In particular, repeated sizes incur only additive work up to logarithmic factors.

\smallhead{Balancing the selected jobs of the representatives}
If $h\le B$, use the auxiliary root table directly. Keep only tuples with $\sum_i c_i\le h$, restore the loads, and project away the counts.

For $h>B$, let $\mathcal C$ contain the sets of selected job indices of all the representatives at all nodes. We choose signs $s_j\in\{-1,1\}$ on $Y$ so that
\begin{equation}\label{eq:mixeddisc}
            \left|\sum_{j\in C}s_j\right|=O_m(L^5)
                         \qquad (C\in\mathcal C).
\end{equation}
Put $\eta=L^{-3}$. For each $C$ and $\tau\in\{-1,1\}$ start an integer counter $H_{C,\tau}$ at one. Process the jobs in order. For each possible sign $s$ of job $j$, the proposed update for every $C$ containing $j$ is
\[
            H'_{C,\tau}(s)=\left\lceil H_{C,\tau}(1+\tau s\eta)\right\rceil .
\]
Choose the sign minimizing the sum of the proposed counters, breaking ties in favor of $+1$, and apply its updates. The average over the two signs before rounding equals the old counter. Thus the sum of all counters never exceeds $2|\mathcal C|+2\sum_{C\in\mathcal C}|C|$, which is polynomial in $2+N+kx+q$ by~\eqref{eq:mixedreps}. List the sets containing each job in advance. Only these incidences are processed when choosing its sign, and the updates use $O_m(L)$-bit integers.

Rounding is upward, so $\ln(1+t)\ge t-t^2$ for $|t|\le1/2$ gives at termination
\[
  O_m(L)\ \ge\ \ln H_{C,\tau}
       \ \ge\ \tau\eta\sum_{j\in C}s_j-|C|\eta^2 .
\]
Using both signs of $\tau$ and $|C|\le B$ proves~\eqref{eq:mixeddisc} within the time bound~\eqref{eq:mixedreps}.

We now check that splitting $Y$ by these signs loses no required vector. Let $Y_+$ and $Y_-$ be the two sign classes. Consider any assignment selecting at most $h$ jobs of $Y$. Starting at the auxiliary root, descend to both children whenever the current interval contains more than $B$ selected jobs. This gives a partition into at most $1+O(Lh/B)$ terminal intervals, since at most $h/B$ intervals are split at each depth.

In each terminal interval replace the assignment by the representative of its tuple. These replacements preserve all exact loads, residues and destination counts. They use disjoint jobs because their intervals are disjoint. By~\eqref{eq:mixeddisc} the difference between the numbers selected in the two sign classes is at most
\[
             O_m\bigl((1+Lh/B)L^5\bigr)=O_m(h/L^2).
\]
Consequently each class contains at most $h'=\lceil h/2+h/L\rceil$ selected jobs of the new assignment.

Recurse on $Y_+$ and $Y_-$ with budget $h'$. Convolve the returned tables, truncating each exact load at $hx$. The preceding replacement proves by induction that every required vector survives. Conversely, every product combines two actual assignments on disjoint jobs. We can therefore omit the counts in the recursive products. The budget serves only to guarantee coverage, and a witness using more jobs still realizes its recorded vector.

\smallhead{Cost of the recursion}
A call costs $\Ot_m(|Y|+(hx)^bq^{u-1})$ outside its children by~\eqref{eq:mixedreps} and the convolution bound. While $h>B$ we have $h'\le (1/2+2/L)h$. The depth is $O(L)$, and the budget at depth $j$ is at most $k2^{-j}(1+4/L)^j=O(k2^{-j})$. The job sets at one depth are disjoint. Summing over at most $2^j$ calls gives
\[
    \Ot_m\bigl(N+2^{j(1-b)}(kx)^bq^{u-1}\bigr)
          \subseteq \Ot_m\bigl(N+(kx)^bq^{u-1}\bigr)
\]
per depth. Following the stored pairs to the base cases recovers the selected lists. Assign all other jobs to $r$. This proves the lemma.
\end{proof}

\subsection{Computing the table for the padded jobs}\label{sec:applymixed}

Put $U={K_\rho}p$ and let $n'=n+S$ be the number of jobs after padding. The deterministic time to compute the attainable entries of~\eqref{eq:residuetable} and recover a witness for the queried entry is
\begin{equation}\label{eq:mixedcost}
 \begin{cases}
   \Ot_m(n'+U^bq^{u-1}) & \text{if } b\ge1,\\
   \Ot_m(n'+q^m) & \text{if } b=0.
 \end{cases}
\end{equation}

Suppose first that $b=0$, so that every coordinate is a residue. Group the jobs by their size modulo $q$. For each residue $a$, let $c_a$ be its multiplicity and form the Boolean table of vectors
\[
   (ak_i\bmod q)_{i\ne r},
   \qquad 0\le k_i<q,\quad \sum_{i\ne r}k_i\le c_a .
\]
Here $k_i$ is the number of jobs of residue $a$ assigned to $i$, and the rest go to $r$. Reducing any count by $q$ and moving those jobs to $r$ preserves all recorded residues. Thus the table is exact, and we can store one realizing tuple of counts per entry. Forming the $q$ tables by enumeration takes $O_m(n'+q^m)$ time.

Combine the tables by Boolean convolution on $(\Z/q\Z)^{m-1}$. Each product and the recovery of a requested decomposition take $\Ot_m(q^{m-1})$ time by Section~\ref{sec:mixed}. Tracing back the counts and distributing actual jobs of each residue gives a witness in total time $\Ot_m(n'+q^m)$. For $q=1$ we simply assign all jobs provisionally to $r$.

Now suppose $b\ge1$. For every attainable entry of~\eqref{eq:residuetable}, there is a realizing assignment in which each recorded large machine has fewer than $q$ jobs. To obtain it, move groups of total size divisible by $q$ from that machine to $r$ by the partial-sum argument above, which leaves the recorded vector unchanged.

Partition the padded jobs into size classes $(x/2,x]$, where $x$ runs through powers of two from $1$ to $2^{\lceil\log_2 p\rceil}$. For the class with upper endpoint $x$ put
\[
                k_x=\lceil 2bU/x\rceil+(u-1)(q-1).
\]
The assignment just described selects at most $k_x$ jobs in this class. The small machines have total capacity at most $bU$ and every selected job on them in this class has size greater than $x/2$. The other recorded machines use at most $(u-1)(q-1)$ jobs over \emph{all} classes. Since $x\le2p$, $q\le K_\rho$ and $U=K_\rho p$, we have
\[
                      k_x x\le 2bU+x+(u-1)qx=O_m(U).
\]

Apply Lemma~\ref{lem:mixed} separately to each nonempty class with budget $k_x$. Combine the resulting tables by convolution, discarding exact loads above $T_i$ on each small machine $i$. All exact contributions are nonnegative, so no part of a required assignment is lost. Conversely, every returned entry combines actual assignments on disjoint classes. Thus the product gives precisely the attainable entries of~\eqref{eq:residuetable}, including a witness for the queried entry when present.

The numbers of jobs in the classes sum to $n'$. Each of the $O(\log(2p))$ calls and products costs $\Ot_m(U^bq^{u-1})$ beyond the input term, which proves~\eqref{eq:mixedcost}.

\begin{proof}[Proof of Theorem~\ref{th:special}\,\ref{part:Q}]
Fix a candidate makespan. If Section~\ref{sec:few} detects infeasibility or constructs a greedy schedule, the test takes $O_m(n)$ time. Otherwise the padded instance has $n'=n+O_m(p)$ jobs and $z\le z'\le z+1\le 2z$ distinct sizes.

If $z'<p^{\,1-1/m}{L_p}^3$, use~\eqref{eq:few}. The deterministic running time is $\Ot_{m,\eps}(n+zp^{m-1+\eps})$. Even when $(p/z)^{m-1}<z$, the ratio between the two factors satisfies
\[
     \frac{z}{(p/z)^{m-1}}=\frac{z^m}{p^{m-1}}<{L_p}^{3m}.
\]
For fixed $m$ this is a polylogarithmic factor, so the claimed minimum applies throughout this case.

Now suppose~\eqref{eq:densecase} holds. The choice of the dyadic interval gives $w\ge z'/{L_p}$, so
\[
      {\bar h}=\frac p w\le\frac{p{L_p}}{z'}\le\frac{p{L_p}}{z}.
\]
Since $q\le8\rho\le8{\bar h}$ and ${K_\rho}=O_m({\bar h}{L_p})$, the residue coordinates have modulus $q=\Ot_m(p/z)$ and the exact coordinates are bounded by $U={K_\rho}p=\Ot_m(p^2/z)$. For $b\ge1$, we have $b+u=m$ and $b\le m-1$ because at least one machine is large. Thus for a constant $C'_m$ the numerical term in~\eqref{eq:mixedcost} satisfies
\[
   U^b q^{u-1}
      \le C'_m {L_p}^{2(m-1)}p^b\left(\frac pz\right)^{m-1}
      \le C'_m {L_p}^{2(m-1)}\left(\frac{p^2}{z}\right)^{m-1}.
\]
For $b=0$, the threshold in~\eqref{eq:densecase} gives ${\bar h}\le p^{1/m}/{L_p}^2$, so $q^m=O_m(p)$.

Constructing the reserved sets and completing the assignment from the table witness take $\Ot_m(n+p)$ time by Lemma~\ref{lem:dense} and the grouping procedure. Since $z\le p$ and $m\ge3$, we have $(p^2/z)^{m-1}\ge p$. The total time in the many-size case is therefore
\[
       \Ot_m\!\left(n+\left(\frac{p^2}{z}\right)^{m-1}\right).
\]
Here $z\ge z'/2\ge p^{1-1/m}$, so $(p/z)^{m-1}$ attains the minimum in the theorem. If the original instance satisfies $z\ge p^{1-1/m}{L_p}^3$, then every test requiring padding falls in this case.

Finally, remove the auxiliary jobs from each returned schedule and verify the original capacities. All tests are deterministic. The search in Section~\ref{sec:reduction} adds only a logarithmic factor. Since $\min\{z,(p/z)^{m-1}\}\le p^{1-1/m}$, the worst-case running time is $\Ot_{m,\eps}(n+p^{m-1/m+\eps})$.
\end{proof}

\section{Identical machines}\label{sec:identical}

We prove Theorem~\ref{th:special}\,\ref{part:P} and Corollary~\ref{cor:denseP}. On identical machines the target loads after padding are equal. This lets us use residues on every machine at a lower threshold for the number of distinct sizes than in Section~\ref{sec:related}.

Fix $m\ge3$, set $d=m-1$ and write $p=\max\{2,\pmax\}$. For $\Pm$, $\psum$ is the total processing time of the original jobs. The average load lower bound and list scheduling give
\[
    \left\lceil\frac{\psum}{m}\right\rceil
    \le C_{\max}^\star
    \le \left\lceil\frac{\psum}{m}\right\rceil+\pmax .
\]
For each integer makespan bound $\bar C$ tested in this interval, add $m\bar C-\psum$ jobs of size one as in Section~\ref{sec:few}. The original instance admits a schedule of makespan at most $\bar C$ exactly when the padded jobs can be assigned with load $\bar C$ on every machine. In this section $n$ and $z$ count jobs and distinct sizes \emph{after} padding. They increase by $O_m(p)$ and at most one, respectively.

When many sizes occur, we choose a divisor $Q$ and assign only the jobs whose sizes are not divisible by $Q$ in a joint table. These exceptional jobs have so little total work that all remaining targets are close to the average. We deterministically split the divisible jobs into $m-1$ groups so that each group can supply \emph{every} multiple of $Q$ in the required interval. We take one subset from each group and give the remaining jobs to the last machine.

\subsection{A central interval of subset sums}

Write $\norm{t}_{\R/\Z}=\min_{a\in\Z}|t-a|$ and set ${L_n}=10+\lceil\log_2(2np)\rceil$.
Alon and Freiman~\cite{af} use Fourier analysis to study central subset sums of sets of integers. We need a version that allows repeated sizes. The next lemma gives a necessary condition for a gap in the middle of the subset sums. To rule out this condition, the algorithm only needs to count multiples of integers.

\begin{lemma}[Central interval]\label{lem:central}
Let $x_1,\ldots,x_\ell$ be positive integers at most $M$, where $\ell\le n$ and $1\le M\le p$ is an integer. Put $\Sigma=\sum_j x_j$ and fix $0<\beta_0<1/2$.
If some integer in $[\beta_0 \Sigma,(1-\beta_0)\Sigma]$ is missing from the subset sums, there is a reduced fraction $u/q$ with
\[
    1\le u<q,\qquad 2\le q\le 8M,\qquad
    \sum_j \norm{u x_j/q}_{\R/\Z}\le C_{\beta_0} {L_n}^{17}.
\]
\end{lemma}

We defer the proof to Section~\ref{sec:centralproof}. To see how the lemma will be applied, observe that each $x_j$ not divisible by $q$ contributes at least $1/q$ to the sum of distances. A gap therefore implies that all but $O_{\beta_0}(q{L_n}^{17})$ of the sizes are divisible by $q$, counting multiplicities.

\subsection{Choosing the divisor}

Bringmann and Wellnitz~\cite{bw} remove almost divisors to reduce dense subset sum to an instance with a central interval of attainable sums. Here we use two counts. The number of exceptional \emph{jobs} controls the work left for the residue table. The number of \emph{distinct sizes} that remain controls how large the divisor can be.

Set $\beta_0=1/(4m)$ and ${K_Q}=B_m {L_n}^{18}$ with $B_m$ a sufficiently large integer depending only on $m$. Consider the case
\begin{equation}\label{eq:manyidentical}
                         z>1000m\sqrt{p{K_Q}}.
\end{equation}
The other case will follow directly from~\eqref{eq:few}. For a positive integer $a$, let $E(a)=\{j:a\nmid p_j\}$. Choose
\begin{equation}\label{eq:maxdivisor}
 Q=\max\{a\in\Z:1\le a\le 2p/z,\quad |E(a)|\le 2{K_Q}(a-1)\}.
\end{equation}
The set contains $a=1$, so $Q$ is well defined. A histogram of the job sizes gives all the counts by summing multiplicities at multiples of each $a$, in $O(n+p\log(2p))$ time.

Let $E=E(Q)$, and let $A$ consist of all jobs outside $E$. Write $x_j=p_j/Q$ for $j\in A$, $M=\lfloor p/Q\rfloor$, $\Sigma=\sum_{j\in A}x_j$, and $U=\sum_{j\in E}p_j$. Since $|E|\le 2{K_Q}(Q-1)\le 4{K_Q}p/z<z/4$, at least $3z/4$ distinct sizes remain in $A$. Summing distinct positive integers gives the lower bound on $\Sigma$ below, and $U\le p|E|$ gives the bound on the exceptional work. Thus
\begin{equation}\label{eq:exceptionwork}
      \Sigma\ge z^2/8,\qquad U/Q\le 2{K_Q}p\le \Sigma/(4m^2),
                    \qquad m\bar C=Q\Sigma+U .
\end{equation}

\subsection{A deterministic partition of the divisible jobs}\label{sec:splitgroups}

We divide $A$ into $d=m-1$ groups. Each group should have slightly more work than one machine needs and enough distinct sizes to rule out large denominators in Lemma~\ref{lem:central}. For each smaller denominator $q$, it suffices to distribute a short list of jobs whose scaled sizes are not divisible by $q$. One list handles all numerators coprime to $q$.

\begin{lemma}[Deterministic partition]\label{lem:splitgroups}
Under~\eqref{eq:manyidentical}, one can partition $A$ into $A_1,\ldots,A_d$ in deterministic time $O_m(n+p\log(2p))$ so that, writing $\Sigma_i=\sum_{j\in A_i}x_j$, for every $i$ and every reduced fraction $u/q$ with $1\le u<q$ and $2\le q\le 8M$,
\begin{equation}\label{eq:centralgroups}
 \left|\Sigma_i-\frac \Sigma d\right|\le\frac{\Sigma}{4md},\qquad
 \sum_{j\in A_i}\norm{u x_j/q}_{\R/\Z}>\frac{K_Q}{2d}.
\end{equation}
\end{lemma}

\begin{proof}
Write $K=K_Q$ and $q_{\max}=\lfloor 4dM/z\rfloor$.

We first describe the partition up to a choice of cyclic shifts. Put one job of each distinct scaled size in one list and all remaining jobs of $A$ in another. Sort both lists in nonincreasing order and divide each into consecutive blocks of $d$ jobs, padding the last block with zeros if necessary. Within each block assign one position to each group by a cyclic shift. We will choose the shifts below and discard the padding.

Every choice of shifts gives each group at least $\lfloor 3z/(4d)\rfloor\ge z/(2d)$ distinct sizes from the first list. In each block the difference between a group's contribution and the block average is at most the largest size minus the smallest. These differences in size sum to at most $M$ in each sorted list. Thus
\[
    |\Sigma_i-\Sigma/d|\le 2M\le \Sigma/(4md)
\]
by~\eqref{eq:manyidentical} and~\eqref{eq:exceptionwork}.

The number of distinct sizes already rules out large denominators, whatever the shifts. Suppose some group has sum of distances at most $K$ for a reduced $u/q$ with $q_{\max}<q\le 8M$. Put $\gamma=\sqrt{K/M}$. At most $K/\gamma$ distinct sizes contribute more than $\gamma$ each. For positive distances at most $\gamma$, multiplication by $u$ permutes the residues modulo $q$, leaving at most $2\lfloor q\gamma\rfloor$ possible nonzero residues. Each contains at most $1+M/q$ sizes. Including multiples of $q$, the group therefore has at most
\[
   \frac Mq+\frac K\gamma+2q\gamma(1+M/q)
       \le \frac Mq+19\sqrt{MK}<\frac{z}{2d}
\]
distinct sizes, a contradiction. Here $M/q<z/(4d)$ and~\eqref{eq:manyidentical} gives $19\sqrt{MK}<z/(4d)$.

For small denominators we use lists of nonmultiples. For every $2\le q\le q_{\max}$, choose a set $F_q$ of $Kq$ jobs of $A$ with $q\nmid x_j$. To see that enough jobs exist, first suppose $Qq\le 2p/z$. By maximality in~\eqref{eq:maxdivisor} and $E(Q)\subseteq E(Qq)$,
\[
   |E(Qq)\setminus E(Q)|>2K(Qq-1)-2K(Q-1)
       =2KQ(q-1)\ge Kq .
\]
If $Qq>2p/z$, fewer than $z/2$ distinct scaled sizes are multiples of $q$, since $M/q<z/2$. This leaves more than $z/4$ distinct nonmultiples in $A$, and $Kq\le 4dKM/z<z/4$ by~\eqref{eq:manyidentical}.

The sets may overlap. Their total size satisfies
\begin{equation}\label{eq:witnesslists}
       \sum_{q=2}^{q_{\max}} |F_q|\le Kq_{\max}^2
              \le 16d^2 Kp^2/z^2=O_m(p).
\end{equation}
For each $q$, scan the occupied sizes in the histogram, skipping multiples of $q$ and taking jobs of the other sizes until $F_q$ is full. At most $M/q$ occupied sizes are skipped. With a list of job indices at each size, all these scans together cost $O_m(p\log(2p))$ time.

It remains to choose the shifts so that each group receives more than $Kq/(2d)$ jobs of every $F_q$. Maintain an integer $h_{qi}$ initially equal to one for each $q\in\{2,\ldots,q_{\max}\}$ and $i\in\{1,\ldots,d\}$. Process the blocks in order. For a block meeting $F_q$ in $k_q$ positions, let $I_{qi}(s)$ indicate whether shift $s$ gives one of those positions to group $i$. The proposed update is
\begin{equation}\label{eq:shiftupdate}
   h'_{qi}(s)=
       \left\lceil \frac{2d\,h_{qi}}{(2d-k_q)\,2^{I_{qi}(s)}}\right\rceil .
\end{equation}
Leave all other counters unchanged. Choose a shift minimizing the sum of the updated counters over the affected pairs, breaking ties by the least shift, and apply its updates.

For each affected pair, exactly $k_q$ of the $d$ shifts have $I_{qi}(s)=1$. Hence the average of the unrounded expression in~\eqref{eq:shiftupdate} is
\[
     \frac{2d\,h_{qi}}{2d-k_q}
         \left(1-\frac{k_q}{2d}\right)=h_{qi}.
\]
Rounding up costs at most one per affected pair. The chosen shift thus increases the total by at most the number of affected pairs. Throughout the algorithm
\[
             \sum_{q,i} h_{qi}\le dq_{\max}+d\sum_q |F_q|=O_m(p).
\]
On the other hand, if $X_{qi}=|F_q\cap A_i|$, then at termination
\[
 h_{qi}\ge 2^{-X_{qi}}\prod_{\text{blocks }B}
           \left(1-\frac{|B\cap F_q|}{2d}\right)^{-1}
        \ge 2^{-X_{qi}}\exp\left(\frac{Kq}{2d}\right).
\]
If $X_{qi}\le Kq/(2d)$, this is at least $\exp((1-\ln 2)Kq/(2d))$, exceeding the total bound for sufficiently large $B_m$. Thus $X_{qi}>Kq/(2d)$. Each of these jobs contributes at least $1/q$ for every reduced numerator, which proves~\eqref{eq:centralgroups}.

The histogram gives both sorted lists in $O(n+p)$ time. Attach each membership $j\in F_q$ to the block and position of $j$. Within each block, group the memberships by $q$ using an array indexed by $q$, resetting only the touched entries. Evaluating the $d$ shifts takes $O_m(1)$ time per block and per membership, and all counters and intermediate integers fit in $O_m(\log(2np))$ bits. Together with~\eqref{eq:witnesslists} and the scans this gives the claimed running time.
\end{proof}

\subsection{Completing an assignment from residues}

Process the jobs in $E$ one at a time in a Boolean table on $(\Z/Q\Z)^d$. An assignment to machine $i\le d$ adds $p_j e_i$ modulo $Q$, while an assignment to machine $m$ adds zero. Start at zero and store a predecessor for each reachable entry in each layer. Query the vector with every coordinate equal to $\bar C\bmod Q$. Its presence is necessary for feasibility, since every size in $A$ is a multiple of $Q$. The table and traceback take
\[
       O_m((1+|E|)Q^d)=O_m({K_Q}Q^{d+1})
          =\Ot_m(p^{m/2})\subseteq \Ot_m(p^{m-1})
\]
time, using $Q\le2p/z\le\sqrt p$.

If the entry is present, let $b_i$ be the loads of any realizing assignment of $E$. The last load also satisfies $b_m\equiv \bar C\pmod Q$ by~\eqref{eq:exceptionwork}. The remaining scaled targets are integers and satisfy
\[
       t_i=\frac{\bar C-b_i}{Q}
           =\frac \Sigma m+\frac{U/m-b_i}{Q},\qquad
       \left|t_i-\frac \Sigma m\right|\le U/Q\le\frac{\Sigma}{4m^2}.
\]

Apply Lemma~\ref{lem:splitgroups}. Since $K_Q/(2d)>C_{\beta_0}L_n^{17}$, the second inequality in~\eqref{eq:centralgroups} rules out every fraction that Lemma~\ref{lem:central} could give for a missing sum in any group. Thus every integer in $[\beta_0 \Sigma_i,(1-\beta_0)\Sigma_i]$ occurs as a subset sum of $A_i$. The first inequality in~\eqref{eq:centralgroups}, together with $d=m-1$ and $\beta_0=1/(4m)$, gives
\begin{equation}\label{eq:commoninterval}
 \left[\frac \Sigma m-\frac{\Sigma}{4m^2},\,\frac \Sigma m+\frac{\Sigma}{4m^2}\right]
       \subseteq [\beta_0 \Sigma_i,(1-\beta_0)\Sigma_i]\qquad (i\le d).
\end{equation}

The left side of~\eqref{eq:commoninterval} contains $t_i$ for \emph{every} assignment of $E$ realizing the queried entry. We can therefore choose a subset of $A_i$ of scaled size $t_i$ for each $i\le d$. These subsets are disjoint. Assign every remaining job of $A$ to machine $m$, whose load is then correct by conservation of total work.

\subsection{Recovering the subsets and bounding the running time}

Since $m\ge3$, a direct $\Ot(n+p^2)$ recovery procedure suffices for Theorem~\ref{th:special}\,\ref{part:P}. For Corollary~\ref{cor:denseP}, we will use a faster search algorithm for each of the $m-1$ subset sum queries.

\begin{lemma}[Recovering a single subset]\label{lem:recovergroup}
Given a list of at most $n$ positive integers bounded by $p$ and an integer $t$ between zero and their sum, one can find a subset of sum $t$ or certify that none exists in time $\Ot(n+p^2)$.
\end{lemma}
\begin{proof}
Pairing equal sizes keeps the work per level small. We then recover $t$ by computing only a short interval of sums per level.

Start with the histogram of the list. For each positive multiplicity $c$ of a size $a$, retain $r=1$ copy if $c$ is odd and $r=2$ copies otherwise. Pair the remaining copies, passing $(c-r)/2$ copies of size $a$ to the next level in units twice as large. Every integer in $[0,c]$ can be written as $u+2v$ with $0\le u\le r$ and $0\le v\le(c-r)/2$. Thus this operation preserves all subset sums, with recovery by counts. There are $O(\log(2n))$ levels.

Let $F_i$ be the subset sums of the retained copies at level $i$ in units of $2^i$, with $i=0$ at the root. Their total size in these units is at most $B'=2\sum_{a=1}^p a=p(p+1)$. Form $F_i$ by a balanced tree of Boolean convolutions in $\Ot(p^2)$ time, since the total lengths at each depth are $O(B')$.

Let $S_i$ denote the sums obtainable from levels $i$ and higher in units of $2^i$. Starting with $\{0\}$ above the last level, compute
\[
                   S_i=F_i+2S_{i+1}
\]
only in the interval $[t/2^i-B',t/2^i]$. For any $s$ in this interval and $f\in F_i$, the potential child $(s-f)/2$ lies in the next interval. Hence no necessary value is lost. Translating the intervals before convolution gives $\Ot(p^2)$ work per level.

If $t\in S_0$, scan for a complementary pair at each step and trace back through the product trees. The same length bounds pay for recovery. Finally choose the indicated numbers of copies from the original list.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:special}\,\ref{part:P}]
If~\eqref{eq:manyidentical} fails, use the deterministic algorithm of~\eqref{eq:few} with unit speeds. In this case $z=\Ot_m(\sqrt p)$, so the running time is $\Ot_{m,\eps}(n+p^{m-1+\eps}\min\{z,\sqrt p\})$.
Otherwise compute the residue table. If the queried entry is absent, the makespan bound is infeasible. If it is present, trace back any realizing assignment, construct the groups by Lemma~\ref{lem:splitgroups} and recover a subset of scaled sum $t_i$ from each $A_i$ using Lemma~\ref{lem:recovergroup}. The inclusion~\eqref{eq:commoninterval} guarantees that all searches succeed. Give the remaining jobs to machine $m$ and remove the auxiliary jobs.

The table costs $\Ot_m(p^{m/2})$ time, the partition costs $O_m(n+p\log(2p))$ time and the searches cost $\Ot_m(n+p^2)$ time in total. Since $m\ge3$, the entire test takes $\Ot_m(n+p^{m-1})$ time in this case. Both cases are deterministic. Binary search over the candidate makespans and the increase of $O_m(p)$ jobs and at most one distinct size from padding give the stated bound in the original parameters.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:denseP}]
Write $n_0,z_0$ for the original numbers of jobs and distinct sizes, so that $n=n_0+O_m(p)$ and $z_0\le z\le z_0+1$ after padding.

If $n_0\ge p^m$, Theorem~\ref{th:special}\,\ref{part:P} with $\eps=1/4$ already takes $\Ot_m(n_0)$ time. Otherwise $n=n_0+O_m(p)$ implies ${L_n}=10+\lceil\log_2(2np)\rceil=O_m(L_p)$. Since ${K_Q}=B_m{L_n}^{18}$, the threshold in~\eqref{eq:manyidentical} satisfies
\[
    1000m\sqrt{p{K_Q}}=1000m\sqrt{B_m p}\,{L_n}^9=O_m(\sqrt p\,L_p^9).
\]
Thus $z\ge z_0\ge C_m\sqrt p\,L_p^9$ ensures~\eqref{eq:manyidentical} for every candidate makespan tested if $C_m$ is sufficiently large.

The divisor search takes $O(n+p\log(2p))$ time. Keeping the dependence on $Q$ in the residue table gives
\[
    O_m\bigl((1+|E|)Q^{m-1}\bigr)
       =\Ot_m(Q^m)
       =\Ot_m\bigl((p/z_0)^m\bigr),
\]
since $|E|\le 2{K_Q}(Q-1)$ and $Q\le 2p/z$.

Whenever the queried entry is present, Lemma~\ref{lem:splitgroups} constructs all groups deterministically in $O_m(n+p\log(2p))$ time. By~\eqref{eq:commoninterval} each group $A_i$ has a subset of scaled sum $t_i$. To recover the actual jobs, we apply the deterministic search theorem of Jin and Mao~\cite[Problem~2 and Theorem~1.1]{jm} to the scaled sizes, with upper bound one on each variable. The coefficients are at most $p$ and $0\le t_i\le \Sigma_i\le |A_i|p$, so this takes $O(|A_i|+p^{1+o(1)})$ time. The groups are disjoint, so the $m-1$ searches together cost $O_m(n+p^{1+o(1)})$ time. Combining this with the residue table and the binary search over makespans gives the first bound.

\smallhead{A faster algorithm using only residues}
Suppose $z_0\ge p^{1-1/m}L_p^3$. Use Section~\ref{sec:related} with unit speeds. Every test that reaches the padded instance satisfies~\eqref{eq:densecase}. At least one machine is large, and all targets are equal, so every machine is large. The case $b=0$ of~\eqref{eq:mixedcost} applies. Since $q\le8\bar h$ and $\bar h\le p^{1/m}/L_p^2$, we have $q^m=O_m(p)$. Lemma~\ref{lem:dense} and the completion procedure are deterministic and together take $\Ot_m(n_0+p)$ time. The same bound holds for the entire makespan search. For bounded $p$ we use the deterministic enumeration described before~\eqref{eq:densecase}.

Finally, $z_0=\Theta(p)$ implies $p=O(n_0)$ and satisfies the second threshold for all sufficiently large $p$.
\end{proof}

\subsection{Proof of the central interval lemma}\label{sec:centralproof}

\begin{proof}[Proof of Lemma~\ref{lem:central}]
We lift the integers $x_j$ to lattice vectors $v_j$ with a common projection $gv_j=x_j$. The lift lets us use Fourier inversion to show that every lattice point in a central region is a subset sum of the vectors. A missing scalar sum $b$ then forces the section of this region by $gy=b$ to contain no lattice point. A bound on the width of that section will yield the desired fraction $u/q$. The proof has three parts: Claim~A constructs the lift, Claim~B shows that the central lattice points are attainable, and the last part derives the fraction from a missing sum.
The lift is used only in the proof. We may assume ${L_n}$ is sufficiently large in terms of $\beta_0$, since bounded ${L_n}$ means that $n$ and $p$ are bounded, so we can take $1/(2M)$, whose sum of distances is $\Sigma/(2M)\le n/2=O(1)$, and increase $C_{\beta_0}$.

Set $s_0={L_n}^4$, ${T_c}={L_n}^2$ and ${\tau_0}={L_n}^{-16}$.
On the surviving indices $J$, maintain columns $v_j$ in a basis of the lattice they generate, so they generate $\Z^{\bar r}$ at rank ${\bar r}$. An integral row $g$ satisfies $g v_j=x_j$.
Initially take the scalar sizes in a basis of their generated lattice. Recompute lattice coordinates after every change, preserving the implication
\begin{equation}\label{eq:centralrelations}
   \sum_{j\in J}c_j x_j=0,\quad c_j\in\Z,\quad
   \sum_{j\in J}|c_j|\le s_0
   \quad\Longrightarrow\quad \sum_{j\in J} c_j v_j=0.
\end{equation}
Write $G=\sum_{j\in J}v_jv_j^\top$ and $\Delta_G=\det G$, with determinant one at rank zero.

Stop if $J$ is empty. If some $v_j^\top G^{-1}v_j>{\tau_0}$, delete that column and restart. Otherwise check whether every real row $\theta$ satisfies
\begin{equation}\label{eq:centralphase}
  \sum_{j\in J}\norm{\theta v_j}_{\R/\Z}^2\le {T_c}
   \quad\Longrightarrow\quad
   \min_{z\in\Z^{\bar r}}(\theta-z)G(\theta-z)^\top\le {T_c} .
\end{equation}
This condition ensures that every frequency with a small sum of squared distances has a representative in the ellipsoid $\theta G\theta^\top\le {T_c}$. If it holds, stop.

For a violation choose nearest integers $w_j$ to $\theta v_j$ and delete the at most $16s_0^2{T_c}$ columns with error greater than $1/(4s_0)$.
Restart if the rank drops, the generated lattice shrinks strictly, or the remaining Gram matrix $G'$ in the old coordinates satisfies $\det G'\le\Delta_G/2$.

In all other cases append the row $w$ on the remaining columns and restart.
The row preserves~\eqref{eq:centralrelations} since the error on a short relation is at most $1/4$ and the sum of the corresponding $c_j w_j$ is integral.

To see that the new row increases the rank, first observe that $G'\succeq G/2$, since the eigenvalues of $G^{-1/2}G'G^{-1/2}$ are at most one and their product exceeds $1/2$.
If $w_j=zv_j$ on the survivors for some real row $z$, then $z$ is integral since those columns still generate $\Z^{\bar r}$. We would have $(\theta-z)G(\theta-z)^\top\le 2{T_c}$ and hence
\[
   |(\theta-z)v_j|\le \sqrt{2{T_c}{\tau_0}}<1/2
\]
on every column before deletion. Thus $zv_j$ was a nearest integer on the entire old list, contradicting the violation of~\eqref{eq:centralphase}. Each appended row therefore increases the rank.

\par\smallskip\noindent\textit{Claim A (lifting).} The procedure terminates after deleting $O({L_n}^{17})$ indices. At termination the surviving columns $v_j$, $j\in J$, generate $\Z^{\bar r}$ with ${\bar r}=O({L_n}/\log {L_n})$, they satisfy~\eqref{eq:centralrelations} and~\eqref{eq:centralphase}, every leverage satisfies $v_j^\top G^{-1}v_j\le{\tau_0}$, and $\log\Delta_G=O({L_n})$.

\smallhead{Proof of Claim A: rank and deletions}
We count the appended rows using the short relations preserved by~\eqref{eq:centralrelations}. We then use the determinant to bound the number of deletions between row additions.

At any finite stage, consider all previous rank drops. For each drop mark a tuple of deleted columns independent modulo the surviving span, one column per unit of rank lost. Also mark a basis among the current columns. The total number of marks is one plus the number of appended rows.
Distinct nonnegative integer combinations of the marked sizes with coefficient sum at most $s_0/2$ give distinct integers.
Indeed, cancel common terms and consider the first marked tuple where the coefficients differ. All later marks were still present immediately after that deletion. A scalar equality would give a relation by~\eqref{eq:centralrelations} immediately before deletion, contradicting independence modulo the surviving span. For the last tuple use independence of the current basis.

Already $3{L_n}$ marks are impossible, since their $2^{3{L_n}}$ subset sums would lie in $[0,3{L_n}M]$.
Allowing coefficients from zero to $\lfloor s_0/(6{L_n})\rfloor$ on every mark gives at most $1+s_0 M$ possible sums. Hence the number of marks, and in particular the rank, is $O({L_n}/\log {L_n})$.

By Cauchy--Binet, $\Delta_G\ge1$ and a deletion cannot increase $\Delta_G$ even at a rank drop.
Indeed, complete each surviving column basis by the same marked tuple from this drop. Its determinant in the old coordinates is the determinant of the surviving basis in the new lattice coordinates times a fixed nonzero integer, obtained by completing a basis of the surviving lattice by that tuple. Sum the squares over the surviving bases.

At unchanged rank, passing to coordinates of a sublattice of index $a$ divides the determinant by $a^2$.
Removing a single column with $v_j^\top G^{-1}v_j>{\tau_0}$ at unchanged rank decreases $\log\Delta_G$ by at least ${\tau_0}$ by the determinant lemma.
Appending a row multiplies the determinant by at most ${T_c}$, since the squared distance of $w$ from the old row space is at most ${T_c}$ before the change of lattice coordinates.

Initially $\Delta_G\le nM^2$, and all increases in $\log\Delta_G$ sum to $O(({L_n}/\log {L_n})\log {T_c})=O({L_n})$.
Thus $\log\Delta_G=O({L_n})$ throughout. There are $O({L_n}/{\tau_0})$ individual removals and $O({L_n})$ violations of~\eqref{eq:centralphase}, since each violation increases the rank, decreases it, or reduces the determinant by at least a factor of two.
This proves termination with $O({L_n}/{\tau_0}+{L_n}s_0^2{T_c})=O({L_n}^{17})$ deleted indices.

\par\smallskip\noindent\textit{Claim B (attainability).} Fix $\beta=\beta_0/4$. At termination every integral vector $y=\sum_{j\in J}\lambda_j v_j$ with $\beta\le\lambda_j\le1-\beta$ is a subset sum of the surviving columns.

\smallhead{Proof of Claim B}
The claim is immediate at rank zero. Otherwise take independent Bernoulli variables $X_j$ with means $\lambda_j$.
By Fourier inversion the probability of attaining $y$ is the integral over $\R^{\bar r}/\Z^{\bar r}$ of
\[
    F(\theta)=\prod_{j\in J}\mathbb E\exp\bigl(2\pi\mathrm i(X_j-\lambda_j)\theta v_j\bigr).
\]
The product is periodic since $y$ is integral. Its modulus is at most
$\exp(-c_\beta\sum_{j\in J}\norm{\theta v_j}_{\R/\Z}^2)$, by taking the squared modulus of each factor.
Outside the image of the ellipsoid $\theta G\theta^\top\le {T_c}$ this is at most $e^{-c_\beta {T_c}}$ by~\eqref{eq:centralphase}.

On the ellipsoid $|\theta v_j|\le\sqrt{{\tau_0} {T_c}}$ for every $j$. Thus it maps injectively to the torus, since two representatives differing by an integral row would differ by less than one on every generating column.
Taylor expansion on the ellipsoid gives
\[
 F(\theta)=\exp\left(
   -2\pi^2\sum_{j\in J}\lambda_j(1-\lambda_j)(\theta v_j)^2
   +O\bigl({T_c}\sqrt{{\tau_0} {T_c}}\bigr)\right).
\]
The error is $o(1)$, so the real part is positive throughout and bounded below by an absolute constant on $\theta G\theta^\top\le1$.
An inscribed cube in the Euclidean unit ball shows that this smaller ellipsoid contributes at least
$c\Delta_G^{-1/2}(2/\sqrt {\bar r})^{\bar r}\ge e^{-O({L_n})}$ to the real part of the integral. This dominates the contribution from outside the larger ellipsoid, proving the claim.

\smallhead{A rational approximation from a missing sum}
We now use Claims~A and~B.
If $\Sigma/M\le C'_{\beta_0}{L_n}^{17}$, the fraction $1/(2M)$ gives a sum of distances $\Sigma/(2M)$.
Otherwise choose $C'_{\beta_0}$ large enough that the deleted work is at most $\beta_0 \Sigma/4$. In particular the surviving index set $J$ is nonempty.
Write $\Sigma'=\sum_{j\in J}x_j$ and let $b$ be a missing integer in the stated interval. Then $\lambda=b/\Sigma'$ lies in $[2\beta,1-2\beta]$.
If $g\Z^{\bar r}=h\Z$ with $h>1$, take $1/h$. Here $h\le M$ and only deleted indices contribute.

We may therefore assume that $g$ is primitive.

Put $y_0=\lambda\sum_{j\in J}v_j$ and ${\mathcal Z}=\sum_{j\in J}[-v_j,v_j]$.
Then $g y_0=b$, and
\[
     y_0+\beta({\mathcal Z}\cap\ker g)
\]
contains no integral point, since any such point would be attainable by the preceding claim and would give the missing sum $b$.
The fiber $\{y:g y=b\}$ itself contains an integral point since $g$ is primitive. In rank one that point would be $y_0$, so ${\bar r}\ge2$.
Translate by the negative of such a point and apply the flatness bound of Kannan and Lov\'asz~\cite{kl} in the lattice $\Z^{\bar r}\cap\ker g$. We obtain a nonzero linear functional on $\ker g$, integral on this lattice, of width $O({\bar r}^2)$ on $\beta({\mathcal Z}\cap\ker g)$.

We compare two extensions of this functional. First extend it to an integral row $\psi$ using a lattice basis of the kernel completed by a vector on which $g$ takes value one.
Next apply Hahn--Banach in the norm with unit ball ${\mathcal Z}$ to obtain a real extension of the same dual norm as the original functional. The two extensions differ by a multiple of $g$, so for some real $\theta$,
\[
     \sum_{j\in J}|(\psi-\theta g)v_j|
        =\max_{v\in {\mathcal Z}}(\psi-\theta g)v
        \le C''_{\beta_0}{\bar r}^2 .
\]

By the termination condition, every surviving column satisfies $v_j^\top G^{-1}v_j\le{\tau_0}$. Hence, by Cauchy--Schwarz in the norm defined by $G$, each summand is at most $\sqrt{\tau_0}$ times the Euclidean norm of the list of evaluations, hence at most $C''_{\beta_0}\sqrt{\tau_0}\,{\bar r}^2<1/4$.
It follows that $\norm{\theta}_{\R/\Z}\ge1/(4M)$. Otherwise, for a nearest integer $a$ to $\theta$, the integral row $\psi-ag$ would vanish on all generating columns, contradicting its nonzero restriction to the kernel.

Dirichlet approximation gives a reduced fraction $u/q$ modulo one with $1\le q\le8M$ and $\norm{\theta-u/q}_{\R/\Z}\le1/(8Mq)$. The lower bound on $\norm{\theta}_{\R/\Z}$ rules out $q=1$.
Every nonzero distance $\norm{u x_j/q}_{\R/\Z}$ is at least $1/q$, so
\[
   \tfrac78\norm{u x_j/q}_{\R/\Z}\le\norm{\theta x_j}_{\R/\Z}
     \le |(\psi-\theta g)v_j| \qquad (j\in J).
\]
Summing over $J$ gives a bound of $O_{\beta_0}({\bar r}^2)$. Each deleted index contributes at most $1/2$. Since ${\bar r}=O({L_n}/\log {L_n})$ and we deleted $O({L_n}^{17})$ indices, we obtain
\[
   \sum_j \norm{u x_j/q}_{\R/\Z}
      \le O_{\beta_0}({\bar r}^2)+O({L_n}^{17})
      =O_{\beta_0}({L_n}^{17}).
\]
This proves the lemma.
\end{proof}

\clearpage
\appendix
\section{Arithmetic and precision}\label{app:arith}

The first three subsections prove Lemma~\ref{lem:arith}. The last one justifies the limited precision used in the two greedy selections by conditional expectations.

\subsection{Optimization and separation oracles}\label{app:oracles}

The dimension of the lifted space and the number of options per job are bounded in terms of the fixed parameters.
A support query on the Minkowski sum of the convex hulls of the expanded options reduces to independent maximizations over the jobs.
Each job has at most $(m+1)^2$ expanded options, whose horizontal and lifted vectors are constant on each profile.
Sections~\ref{sec:range} and~\ref{sec:seconddata} describe how to compute the maximizing options, costs and subset sums using the same lexicographic order on expanded options throughout.
The oracle returns a maximizing point of the sum, including the costs of its actual options.
Fixed assignments and the translations they induce are accounted for in the same scans.

For rational generators with a common denominator in fixed dimension, we compute a lattice basis incrementally using Hermite normal form.
At each step reduce the current basis together with the next generator.
The minors of the data after clearing denominators bound the sizes of the resulting entries.
Kernels, quotients and extensions from saturated sublattices use the same fixed-dimensional integer operations~\cite{kb}.
The work is polylogarithmic per generator for the bit lengths established below.

We use the equivalence of strong separation and optimization for well-described rational polyhedra~\cite{gls}.
In fixed dimension, if vertex coordinates have bit lengths polynomial in $L$, the same holds for inequalities defining the facets and affine hull, by determinant bounds.
Each vertex of a Minkowski sum considered here is a sum of one option per job with a common denominator of polylogarithmic bit length.
Thus membership, separation and optimization over affine slices require only polylogarithmically many support queries and polylogarithmic additional work per query.
For clarity, the required reductions are as follows.
\begin{itemize}
\item A separating inequality for a convex sum or its enlargement by a cube can be made tight by a support query. To test containment of a cube, test all its vertices.
\item To minimize a support function minus a linear form over a cell of directions, introduce an epigraph variable. Maximization in the proposed direction separates the epigraph inequalities.
\item To obtain supporting slopes at a fiber optimum under a cost constraint, impose the corresponding inequalities at all vertices of the expanded sum. For instance, a lower support of value $b$ at $v$ satisfies
\[
     \psi w\ge b+\lambda(Fw-v_x)-\xi(c-v_c),\qquad
            \xi\ge0,\qquad (w,c)\in\cP .
\]
A support query separates these inequalities. Writing unrestricted variables as differences of nonnegative variables gives a basic feasible solution of polylogarithmic bit length whenever the system is feasible.
\end{itemize}
Successive coordinate optimizations select a vertex when needed.
The number of nested oracle reductions is bounded by a constant.
Together these procedures implement all geometric tests, including the construction of supporting rows and lattice bases, with polylogarithmically many support queries per node.

For support rows and tolerances stored at geometric restrictions, use a common grid of spacing $2^{-L^2}$ and allow a fixed factor of slack.
At a horizontal restriction, first round both supporting rows and their multipliers, then cancel the cost coefficient exactly.
For example, preserve the last coefficient of $w_0=(g,-1)$, retain the sign of the rounded last coefficient $-\alpha$ of $w$, and use $w-\alpha w_0$.
At a cost restriction keep the last coefficient equal to $-1$.
The relevant sums of changes and losses of surrogate assignments are polynomially bounded in $p$.
So are the differences of original horizontal keys, by \eqref{eq:invariants} and the length of the job list.
The remaining horizontal key differences are bounded by $B$.
The scalar key is kept exact.
Thus rounding preserves the normalized score and horizontal diameter bounds up to constant factors.
It also preserves the volume estimates, since a perturbation of $o(1)$ on the cube in a width-normalized row changes the intersection of the strips with the cube by at most a dilation of $1+o(1)$ in either direction.
Choose a maximum-determinant basis after rounding and use the same rounded data in the stored records.

Use common denominators for the rows of each coordinate system and for the subset sums.
A geometric multiplication adds $L^{O(1)}$ bits to the numerators and denominators.
After a rank decrease, invert the map on the surviving span using a maximum nonzero minor.
The tuple coordinates constructed below have polynomially bounded common denominators.
When adding a coordinate, solving for the supporting slopes, computing the raw integer coordinates and updating the keys increase the bit bound to at most a fixed polynomial in the previous bound and $L$.
The same holds for the change of objective in \eqref{eq:restart}.
Section~\ref{sec:weight} bounds the number of rank changes and changes of objective by a constant.
Hence even the scalar keys, whose diameter need not be bounded, have polylogarithmic bit length.
Counts, common translations and recorded scores satisfy the same bound.
We account separately for the temporary higher precision used in the moment computations below.

\subsection{Short sums and reserves}\label{app:shortsums}

Recall the bound~\eqref{eq:msum} on $M_{\rm sum}$. Build the lists for all switches in a single scan of the profiles. First sum the signed counts with the exclusions removed, treating explicit jobs and dummy groups separately. In the second phase use the refined cells of Section~\ref{sec:seconddata}.
For each group of positive count, emit one record for every available pair $e$, keyed by $e$ and the original switch vector in its fixed orientation. Each group contributes $O_m(1)$ records. Sorting these records gives all the lists in time quasilinear in the representation length.

For each key maintain its total count and a list of its nonempty groups. To realize a chosen switch, take one such group and binary search on the job index using its prefix counts, subtracting temporary deletions. Deleting the selected job decrements the counts for all pairs offered by that job. Remove its group from the corresponding lists when the group becomes empty, and remove a vector from the available switches only when its total count reaches zero.

We use the deterministic algorithm for sparse nonnegative convolution of Bringmann, Fischer and Nakos~\cite{bfn}.
For polynomially bounded integer entries and a polynomial-size universe, its running time is linear in the output support size up to logarithmic factors.
Translate signed indices and use mixed-radix encoding with padding to prevent carries in fixed-dimensional boxes.
For computation modulo a polynomially bounded integer, convolve nonnegative representatives and then reduce the result.
Before reduction, the support lies in the sumset of the two index sets.
For signed entries with $O(sL^{O(1)})$ bits, separate the signs, decompose the entries into $O(sL^{O(1)})$ digits and convolve every pair of digits.
The factor $s^6$ allowed below covers this overhead and elementary bit operations up to logarithmic factors.

For the original sets $sA_e$, both before and after deletions, convolve with the indicator of the current switch set one step at a time and replace each positive coefficient by one.
This takes $\Ot_{m,\eps}(s M_{\rm sum})$ time for all pairs.
In the batch construction use the lifted switch vectors in the tuple coordinates of Lemma~\ref{lem:switches}, which have a polynomially bounded common denominator.
Every index needed for a batch sumset or its correlation is a sum of $O(sL)$ signed vectors of one pair.
The number of distinct indices is $\Ot_{m,\eps}(m_e)$ by iterating the doubling bound of Lemma~\ref{lem:switches}.
In particular, correlating the batch indicator with itself and scanning the available switches finds one maximizing the translation loss.
Update the batch sumset by taking its union with its translate by that switch.

Once the spaces for the pairs are available, the tests, temporary deletions, lattice checks and selection of jobs in Lemma~\ref{lem:core} therefore take
$\Ot_{m,\eps}((1+B)^2s^6 M_{\rm sum})$ time in addition to the profile scans.
This allows a scan of the temporary deletions at each selection.
After the initial grouping, only the $O(BL)$ selected jobs require index searches. Each search uses at most a polylogarithmic number of scans of the selected group's signed terms.
The procedure treats the pair sumsets separately throughout.

\subsection{Computing short relations by subdivision}\label{app:relations}

It remains to construct the spaces of Lemma~\ref{lem:switches} using only fixed-dimensional rational linear algebra. A direct enumeration of all relations among at most $2s$ switches would be too expensive. Instead we subdivide the switch vectors into boxes, construct the required coordinates inside each box, and combine two boxes at a time. At a merge it suffices to identify which linear functionals agree on all representations of the same sum.

For a fixed pair, map each switch vector in its chosen orientation to its current horizontal change in $\Gamma$.
These images are distinct because \eqref{eq:inverse} recovers the original vector.
By Lemma~\ref{lem:box} applied to $R\cube$ in $\Gamma$, there is an integer coordinate box containing these points with at most $C_kR^kW$ lattice points.
The spanning condition holds because the cube contains the changes for all pairs.
Bisect a longest integer interval to partition the box into two disjoint boxes and recurse on the occupied boxes, retaining just the lists of points present.
Stop when each list contains at most one switch vector.
There are $O_{m,\eps}(L)$ levels, since $W$ is polynomially bounded by Section~\ref{sec:weight} and a split reduces the larger child's cardinality to at most two thirds of the parent's.

For a nonempty box $Q_1$ in this subdivision, let $A_1$ consist of its original switch vectors, their negatives and zero.
Then
\begin{equation}\label{eq:subbox}
             |s A_1|\le (2s+1)^{k+1}|Q_1\cap\Z^k|.
\end{equation}
Indeed, write each oriented point as a common corner plus an offset in lattice coordinates.
A signed sum is specified by a signed count in $[-s,s]$ and an offset in the $s$-fold dilation of the difference box.
Projecting to the original coordinates can only reduce the number of sums.
At any one level, the right sides of \eqref{eq:subbox} sum to at most $C_k(2s+1)^{k+1}R^kW$.

For each box we compute a basis of the rational space of odd functions $b\mapsto c_b$ on $A_1$ that vanish at zero and preserve every relation of length at most $2s$.
The columns of their evaluations give the lifted vectors in dual coordinates.
A leaf with one oriented vector needs one coordinate.
At a merge, every admissible function restricts to an admissible function on each child.
Form the direct sum of their coordinate spaces and put the column $v_b$ for each vector in its own summand, with $v_{-b}=-v_b$ and $v_0=0$.
The dimension is bounded as in Lemma~\ref{lem:switches}, since each child has at most $(1+2sp)^2$ original short sums.
If only one child is occupied, retain its data.

For each original sum $t$, consider the family $\mathcal W_t$ of length-$s$ sequences $w$ of elements of $A_1$ summing to $t$.
Let $v(w)$ be the sum of the corresponding columns, and define
\[
 N_t=|\mathcal W_t|,\qquad
 P_t=\sum_{w\in\mathcal W_t}v(w),\qquad
 J_t=\sum_{w\in\mathcal W_t}v(w)v(w)^\top .
\]
Form the fixed-dimensional matrix
\begin{equation}\label{eq:gram}
                          G=\sum_t(N_t J_t-P_tP_t^\top).
\end{equation}
For any row $x$, the quadratic form $xGx^\top$ is a sum of nonnegative multiples of the variances of $xv(w)$ on the families $\mathcal W_t$.
Hence $x$ belongs to the kernel precisely when $xv(w)$ is constant on each such family.

Any signed relation of length at most $2s$ can be split into two equal sums of length at most $s$, by changing signs on one side and padding with zeros.
Conversely, equality of two such sums gives a relation of length at most $2s$.
Applying a basis of the kernel to the columns therefore imposes precisely the remaining relations.

Compute the moments for lengths $0,\ldots,s$ in order, starting with count one at zero and all other entries zero.
The contributions at $t+b$ from appending $b$ to sequences of sum $t$ are
\[
  N_t,\qquad P_t+N_t v_b,\qquad
  J_t+P_t v_b^\top+v_b P_t^\top+N_t v_bv_b^\top .
\]
Each step requires a bounded number of scalar convolutions.
All possible output indices belong to $sA_1$, and positive and negative coefficients are handled separately.

After each merge, express the columns in a tuple basis obtained by determinant doubling as in Lemma~\ref{lem:switches}.
This restores bounded coordinates and a common $O_{m,\eps}(L)$-bit denominator.
Before this change of basis, each moment uses $O_{m,\eps}(sL)$ bits, by the common denominators of the two children and the bound $|A_1|^s$ on the number of sequences.
The fixed-dimensional kernel and basis computations involve determinants of $O_{m,\eps}(sL)$ bits.
The ratio of two nonzero tuple determinants in absolute value is the ratio of their lattice indices.
The index argument of Lemma~\ref{lem:switches} applies to any independent tuple, so logarithmically many scans suffice for determinant doubling.
Even allowing $O_{m,\eps}(sL)$ scans from the intermediate bit bound, the time per merge is at most $\Ot_{m,\eps}(s^{10}|sA_1|)$, including digit operations and elementary arithmetic in fixed dimension.
The final columns generate the desired lattice.

Summing \eqref{eq:subbox} over all levels and the fixed number of pairs gives the deterministic running time
\[
                       \Ot_{m,\eps}\bigl(s^{k_*+11} R^{k_*} W\bigr).
\]
The exponent in \eqref{eq:subbox} depends on the current horizontal rank $k$.
The dimension of the direct sum affects only the hidden constants.
This proves the last part of Lemma~\ref{lem:arith}.

\subsection{Precision of the greedy choices}\label{app:precision}

\emph{Choosing the colors in Section~\ref{sec:detguard}.} The powers in the potential $(4/3)^{n_a}2^{-n_b}$ can be computed by repeated squaring with a binary exponent of $O(L)$ bits and a sufficiently large constant times $L$ bits of mantissa. The relative rounding error accumulates by a factor of at most $O(N)$ in a power, as follows by expanding the repeated squares into a product tree. Summing polynomially many positive terms still gives relative error below $1/(100m)$ with this precision. Choosing the smallest estimated sum therefore suffices by the strict slack in the average.

\emph{Balancing listed sets in Section~\ref{sec:rounding}.} Use positive floating-point mantissas with $C'L$ bits and a separate signed binary exponent. The rational bases are formed with polylogarithmic bit complexity. Repeated squaring, viewed as a product tree with polynomially many leaves, and positive summation over polynomially many terms give relative error at most $p^{-C''}$ for any fixed $C''$ by increasing $C'$. Exponents in absolute value are polynomially bounded. Choosing the least rounded incident sum increases the total by a factor at most $1+O(p^{-C''})$ per decision, so the final sum is below one. Recompute powers from the counts to avoid accumulated subtraction errors.

\end{document}